%% file: paper.tex
\ifdefined\pdftrailerid \pdftrailerid{} \fi
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,hmargin=28mm,vmargin=25mm]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmex.tex}
\fi
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage{xcolor,booktabs,tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{slowarc}{RGB}{0,111,164}
\definecolor{layer}{RGB}{184,76,12}
\definecolor{ink}{RGB}{20,75,112}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Mass thresholds and periodic fronts in a viscous conservation law with relaxation feedback},pdfauthor={Haibo Lu}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\eps}{\varepsilon}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,d}
\newcommand{\p}{\partial}

\newcommand{\cL}{\mathcal L}
\newcommand{\cP}{\mathcal P}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cO}{\mathcal O}
\newcommand{\cD}{\mathcal D}

\newcommand{\av}[1]{\langle #1\rangle}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\eL}{e_{\rm L}}
\newcommand{\eR}{e_{\rm R}}
\newcommand{\slo}{s_{\rm l}}
\newcommand{\shi}{s_{\rm h}}

\newcommand{\wgt}{\omega}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\secant}[1]{Section~\ref{#1}}
\newcommand{\step}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}

\title[Mass thresholds and periodic fronts]{Mass thresholds and periodic fronts in a viscous conservation law with relaxation feedback}
\author{Haibo Lu}
\address{Shanghai Institute of Technology, Shanghai, China}
\date{}
\begin{document}
% Initialize the math fonts for microtype before the contents are shipped out.
\begingroup
\setbox0=\hbox{\normalsize $1$\small $1$\footnotesize $1$}
\endgroup
\input{manuscript/introduction}
\input{manuscript/compact}
\input{manuscript/passages}
\input{manuscript/bounds}
\input{manuscript/limits}
\input{manuscript/comparison}
\input{manuscript/entropy}
\input{manuscript/return}
\input{manuscript/stability}
\input{manuscript/basin}
\appendix
\input{manuscript/shiftcheck}
\input{manuscript/references}

\end{document}

%% file: manuscript/introduction.tex
\begin{abstract}
We study a viscous conservation law on the line coupled to a
relaxation oscillator through the mass on a half-line. For the cubic
feedback of Barr\'e, Berglund and Horii, we prove a threshold theorem
at each fixed total excess, with independently small viscosity and
time-scale ratio. A nonconstant periodic front exists precisely when
the minimum admissible observation lies below the lower fold.
It is unique up to time translation, closes in one circuit and attracts
an open dense set of physical data with integrable tails. All other
solutions converge to equilibria. For small perturbations with
finite absolute moment of order $p\ge0$, we obtain the optimal
uniform bound of order $(1+t)^{-p}$ on distance to the orbit.
To exclude longer periods we compare entire sequences of returns.
Near the threshold this requires a dissipation estimate with a moving
observation point, proved in part by interval arithmetic.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A front can broaden and sharpen periodically under a reversing
transport velocity. When the velocity responds to the front itself,
can diffusion select a unique oscillation? Barr\'e, Berglund and
Horii \cite[v2, \S\S2--3]{bbh} posed this problem for a conservation law
with a fast scalar variable. In their inviscid system a family of
smooth symmetric fronts can return along characteristics with the
same period. With positive diffusion the derivative of the front at
the observation point enters the evolution of the observed mass.
A change of shape can therefore change the next return time.

We consider the following system on $\R$,
\begin{equation}\label{eq:system}
 \begin{aligned}
 n_t&=F(E)[n(1-n)]_x+\eps n_{xx},&
 s(t)&=4\int_{-\infty}^0 n(t,x)\dd x,\\
 \eta\dot E&=\beta(R(E)-s),&
 n(t,-\infty)&=0,\qquad n(t,+\infty)=1,
 \end{aligned}
\end{equation}
with the coefficients
\begin{equation}\label{eq:cubic}
 F(E)=7E,\qquad \beta=\tfrac15,\qquad
 R(E)=\tfrac{29}{10}+3(E+0.06)-10(E+0.06)^3 .
\end{equation}
We use the laws of \cite[v2, (3.3)--(3.7), Fig.~2]{bbh} on the
whole line. Writing $E_b$ for the field there, we put
$E=E_b-1.56$, $s=-4M$ and $F=-a$. In \cite[(2.12)--(2.13)]{bbh}
the sign of $\dot E_b$ is that of $M-h(E_b)$. The nonnegative range
printed for $h$ in Assumption~2.4 there would give $\dot E_b<0$
whenever $M<0$. The critical graph for the cubic is
$M=-R(E_b-1.56)/4$.

The folds of $s=R(E)$ and the intersection with $F=0$ have levels
\begin{equation}\label{eq:folds}
 \begin{gathered}
 \eL=-0.06-1/\sqrt{10},\qquad \eR=-0.06+1/\sqrt{10},\\
 \slo=R(\eL)=2.9-2/\sqrt{10},\qquad
 \shi=R(\eR)=2.9+2/\sqrt{10},\qquad s_0=R(0).
 \end{gathered}
\end{equation}
Write $E_-(s),E_m(s),E_+(s)$ for the three roots in increasing
order on $[\slo,\shi]$, including the double root at either end.
Figure~\ref{fig:circuit} shows the order of passage along the two
outside branches. A circuit runs from an upward crossing of $E=0$ to the
next, with a single downward crossing in between.

\input{figures/circuit}

\subsection{Which mass levels support an oscillation?}
Let $H_0=\mathbf1_{x>0}$. For $0\le n\le1$ with
$n-H_0\in L^1(\R)$ the conserved excess gives a lower bound on $s$,
\begin{equation}\label{eq:floor}
 -d=\int_\R (n-H_0)\dd x=\frac s4-\int_0^\infty (1-n)\dd x,
 \qquad s\ge S:=4(-d)_+ .
\end{equation}
Diffusion gives $0<n<1$ for $t>0$, hence $s>S$. If $S\ge\slo$,
then $\dot E<0$ at $\eL$.

If $n(b-x)=1-n(b+x)$, its excess over $\mathbf1_{x>b}$ vanishes
by symmetry, so $b=d$ by \eqref{eq:floor}. We use $N(x)=(1+\tanh x)/2$ as a smooth
reference for Sobolev regularity.

\begin{definition}\label{def:data}
Let $\cD_d$ consist of pairs $(n,E)$ with $E\in\R$ and $n$
measurable, $0\le n\le1$, $n-H_0\in L^1(\R)$ of integral $-d$.
Use $L^1\times\R$ for differences. In the subspace $\cX_d$
where $n-N\in H^2(\R)$, add the $H^2$ norm of the density
difference. A regular periodic solution is a classical solution
continuous and periodic in $\cX_d$.
\end{definition}
The next result also excludes nonconstant periodic solutions
confined to one side of $E=\eL$.

\begin{theorem}\label{thm:classification}
For each $d\in\R$ there exist $\eps_d,\eta_d>0$ such that for
\begin{equation}\label{eq:box}
        0<\eps<\eps_d,\qquad 0<\eta<\eta_d
\end{equation}
every datum in $\cD_d$ gives a unique global mild solution of
\eqref{eq:system}--\eqref{eq:cubic}, classical in $\cX_d$ for
positive time. The counts of equilibria and of nonconstant regular
periodic orbits up to time translation are
\[
\begin{array}{c|ccc}
 & S<\slo & \slo\le S<s_0 & S\ge s_0\\ \hline
 \text{equilibria} &1&3&1\\
 \text{periodic orbits} &1&0&0
\end{array}
\]
Every solution converges to an equilibrium in $\cX_d$ or
approaches the periodic orbit in the metric of $\cX_d$.
When the orbit exists, its basin is open and dense in both
$\cD_d$ and $\cX_d$. Its profiles
are strictly increasing and satisfy $n(t,d-x)=1-n(t,d+x)$.
Its least period consists of one circuit and has a finite,
strictly positive limit as $(\eps,\eta)\to(0,0)$.
\end{theorem}

In particular the answer depends on which side of the observation
point contains the centre. For every $d\ge0$ a circuit persists.
For centres to the left the critical value is $d=-\slo/4$.
At equality all solutions converge to equilibria.
For each fixed mass, \eqref{eq:box} allows every relative
size of the two positive parameters. The bounds give no uniform
range for masses tending to the threshold. The limiting period is given
in \eqref{eq:limitperiod}.

\subsection{Stability in physical space}
Let $\Phi(t)=(n_p(t),E_p(t))$ parametrize the periodic orbit $\cO$
with least period $T$. For a difference $H=(h,e)$ set
\begin{equation}\label{eq:norms}
 \|H\|_W=\|h\|_{H^2}+|e|+\int_\R W(x)|h(x)|\dd x,\qquad
 \|H\|_{[p]}=\|H\|_{(1+|x-d|)^p}\quad(p\ge0).
\end{equation}
Write $\dist_{[0]}$ for distance to the orbit minimized over time
shifts for $p=0$, and $\dist_{\mathcal H}$ for the corresponding
distance in $\mathcal H=H^2(\R)\times\R$.
A perturbation far to the left can change the observation
without changing the density near the front. Its distance from the
front determines how long the change can persist.

\begin{theorem}\label{thm:stability}
Let $S<\slo$ and assume \eqref{eq:box}, decreasing the bounds if
necessary. Fix the parameters. There are $C,\nu,\lambda,\delta_0>0$
such that for $Y(0)=\Phi(\theta_0)+H\in\cX_d$ with
$\|H\|_{[0]}\le\delta_0$, the solution $Y(t)=(n(t),E(t))$ satisfies
\begin{equation}\label{eq:envelope}
 \begin{aligned}
 \dist_{[0]}(Y(t),\cO)&\le C L(t;H),\\
 L(t;H)&=e^{-\lambda t}(\|h\|_{H^2}+|e|)
  +\int_\R\min\{1,e^{\nu|x-d|-\lambda t}\}|h(x)|\dd x .
 \end{aligned}
\end{equation}
If $\|H\|_{[1]}<\infty$, then for some $\theta_\infty\in\R$,
$\|Y(t)-\Phi(t+\theta_\infty)\|_{[0]}\to0$. For $W=e^{\nu|x-d|}$
and sufficiently small $\|H\|_W$ this convergence holds in
$\|\cdot\|_W$ with bound $Ce^{-\lambda t}\|H\|_W$.

For each $p\ge0$ there are $C_p,c_p>0$ such that
$L(t;H)\le C_p(1+t)^{-p}\|H\|_{[p]}$ and, for every
$0<\delta\le\delta_0$,
\begin{equation}\label{eq:sharp}
 \sup_{\substack{\|H\|_{[p]}\le\delta\\\Phi(0)+H\in\cX_d}}
 \dist_{\mathcal H}(Y(t),\cO)\ \ge\ c_p\delta(1+t)^{-p}
\end{equation}
for all sufficiently large $t$ depending on $\delta,p$.
For each fixed datum with $\|H\|_{[p]}<\infty$ we have $L(t;H)=o(t^{-p})$.
For every positive $\sigma(t)\to0$ there are arbitrarily
small perturbations in $\|\cdot\|_{[0]}$ for which
$\dist_{\mathcal H}(Y(t),\cO)$ is not $O(\sigma(t))$.
In $H^2\times\R$ alone the orbit is Lyapunov unstable even
relative to $\cX_d$.
\end{theorem}

\subsection{Relation to earlier work}
Barr\'e, Berglund and Horii
\cite[v2, Theorem~2.7, (2.37)--(2.40), \S\S4--6]{bbh}
study symmetric increasing profiles using an inverse equation,
an averaged stationary problem and a local return. Under a slope
cap and $0\le\eta<c/\log(\eps^{-1})$, they state isolation and
exponential bounds for the density and field. The bounds use a
common initial phase and each component's own initial error.
Their discussion in \S2.3 asks about longer periods and about
large slopes and nonmonotone data. Theorem~\ref{thm:classification}
answers these questions for \eqref{eq:cubic}. Even at $d=0$, a
bound on the initial $H^2$ distance alone does not control the
observation. We give the precise obstruction in
Section~\ref{sec:stability}.

Strict scalar $L^1$ comparison is familiar from viscous shock theory
\cite{fs,serre}. Bolley, Brenier and Loeper \cite[\S\S2, 4 and 6]{bolley}
express Wasserstein distance in terms of generalized inverses of
distribution functions and apply this identity to scalar conservation
laws, including the viscous case.
For time-periodic viscous shocks, Beck, Sandstede and Zumbrun
\cite[Theorems~2--3]{bsz} prove nonlinear stability with space and
time shifts under regularity and spectral hypotheses, for small
$\|(1+x^2)^{3/4}h\|_{H^3}$. In \eqref{eq:system} the observation
fixes the spatial origin. We prove the required contraction for
the coupled return and use the inward mean drift to separate
the part of a perturbation still in the tails from the part
already near the oscillating front.

\noindent\textbf{Organization.}
In Sections~\ref{sec:compact}--\ref{sec:bounds} we show that
every limit set either consists of an equilibrium or contains
a trajectory alternating between the two outer branches.
We construct a periodic solution and bound the inverse slopes
independently of the period.
Section~\ref{sec:limits} derives the evolution of the shape over
many passages. For $\delta=(\slo-S)/(\shi-\slo)\ge5/3$ we prove
by comparison in Section~\ref{sec:comparison} that every complete
limiting shape is stationary. For $0<\delta\le5/3$ the observed
density can be close to one. To control point evaluation there,
we prove stationarity in Section~\ref{sec:entropy} by estimating the
dissipation of an integral with a moving boundary. Appendix~\ref{sec:shiftcheck}
proves the numerical inequalities used in this estimate.
Section~\ref{sec:return} transfers the uniqueness and linear
estimates to the actual returns. Sections~\ref{sec:stability}
and~\ref{sec:basin} prove stability and identify the basins.

\noindent\textbf{Conventions and notation.}
Profiles are identified up to almost-everywhere equality.
We write $A(t)=-F(E(t))$, $\Delta s=\shi-\slo$ and
$\langle\cdot\rangle$ for time average over a period.
Constants in small-parameter estimates may depend on the fixed
$d$. Unless otherwise specified, $o(1)$ refers to
$(\eps,\eta)\to(0,0)$ in the positive quadrant, and $f\asymp g$
means $c g\le f\le Cg$ for positive constants $c,C$.

%% file: figures/circuit.tex
\begin{figure}
\centering
% Drawing coordinates u = sqrt(10)(E+0.06), t = (s-s_l)/(s_h-s_l).
% The graph t = (2+3u-u^3)/4 is in cubic Bezier form on each arc.
\begin{tikzpicture}[x=26mm,y=34mm,>=Stealth,
  through/.style={postaction={decorate},
    decoration={markings,mark=at position .53 with {\arrow{Stealth[length=2.5mm,width=1.85mm]}}}},
  branch/.style={draw=slowarc,line width=1.4pt,through},
  jump/.style={draw=layer,line width=.95pt,dash pattern=on 4pt off 2.5pt,through},
  guide/.style={draw=black!45,line width=.45pt,densely dotted}]
  \draw[->] (-2.37,-.30) -- (2.32,-.30) node[right] {$E$};
  \draw[->] (-2.37,-.30) -- (-2.37,1.27) node[above] {$s$};
  \draw[guide] (-2.37,0) -- (-1,0);
  \draw[guide] (-2.37,1) -- (-2,1);
  \draw[guide] (-1,-.30) -- (-1,0);
  \draw[guide] (1,-.30) -- (1,1);
  \draw[densely dotted,line width=.7pt] ({.06*sqrt(10)},-.30)
       -- ({.06*sqrt(10)},1.19);
  \draw (-2.41,0) node[left] {$\slo$} -- (-2.34,0);
  \draw (-2.41,1) node[left] {$\shi$} -- (-2.34,1);
  \draw (-1,-.28) -- (-1,-.32) node[below] {$\eL$};
  \draw (1,-.28) -- (1,-.32) node[below] {$\eR$};
  \draw ({.06*sqrt(10)},-.28) -- ({.06*sqrt(10)},-.32) node[below] {$0$};
  \draw[slowarc,line width=.7pt] (-2,1) .. controls
       ({-2-.08/3},1.06) and ({-2-.16/3},1.1232) .. (-2.08,1.189728);
  \draw[slowarc,line width=.7pt] (2,0) .. controls
       ({2+.08/3},-.06) and ({2+.16/3},-.1232) .. (2.08,-.189728);
  \draw[line width=.65pt] (-1,0) .. controls
       ({-1/3},0) and ({1/3},1) .. (1,1);
  \draw[branch] (-2,1) .. controls ({-5/3},.25) and ({-4/3},0) .. (-1,0);
  \draw[branch] (2,0) .. controls ({5/3},.75) and ({4/3},1) .. (1,1);
  \draw[jump] (-1,0) -- (2,0);
  \draw[jump] (1,1) -- (-2,1);
  \fill (-1,0) circle[radius=1.8pt] (1,1) circle[radius=1.8pt];
  \fill ({.06*sqrt(10)},{.5+.75*.06*sqrt(10)-.25*(.06*sqrt(10))^3})
       circle[radius=1.5pt] node[below right] {$(0,s_0)$};
  \node[above right] at (-1.63,.55) {$E_-(s)$};
  \node[below left] at (1.63,.45) {$E_+(s)$};
\end{tikzpicture}
\caption{The singular circuit on the cubic. Bold arcs show slow motion and dashed lines show the fast transitions.}
\label{fig:circuit}
\end{figure}

%% file: manuscript/compact.tex
\section{Complete trajectories in the limit set}\label{sec:compact}

Our first reduction concerns data with no initial shape constraint.
We compare a solution with a monotone front transported by the same
time-dependent drift $A(t)$. The comparison front supplies bounds
on the observation and tightness of the tails. Strict $L^1$
contraction will then identify the two profiles on the limit set.

\subsection{Evolution in the physical variables}\label{sub:evolution}
A mild solution is one satisfying the heat integral equation for
$n-N$ and the integral equation for $E$, continuously in the metric
of $\cD_d$. For $h=n-N$ the flux is
\[
 N(1-N)+(1-2N)h-h^2.
\]
For data in $\cX_d$ this is a smooth map from $H^2\cap L^1$ to itself. The derivative of the
heat semigroup has operator norm at most $C(\eps t)^{-1/2}$ there.
Writing the heat integral equation, with the additional source $\eps N''$,
and the integral equation for $E$ gives a contraction on a sufficiently
short interval. This proof also gives smooth dependence on initial data
using the polynomial flux in an open neighbourhood.
The maximum principle gives $0<n<1$ for positive times for physical data.
The $L^1$ bound on finite intervals follows by convolution with
$C(1+t^{-1/2})$, using boundedness of $h$. The same argument in $H^2$
uses $\|h^2\|_{H^2}\le C\|h\|_\infty\|h\|_{H^2}$.
Consequently bounded $E,s$ suffice for continuation. The mild formula
gives conservation of $\int h$. Sobolev embedding gives the limits $0,1$
of $n$ and zero limits of $n_x$.
For $t>0$, integration over the left half-line gives
\begin{equation}\label{eq:sphysical}
 \dot s=4F(E)n(t,0)(1-n(t,0))+4\eps n_x(t,0).
\end{equation}

On intervals of fixed positive length with bounded $F$ and $n$, all spatial derivatives
of $n$ are bounded away from the initial time, with constants depending
on $\eps$. Indeed, differentiating the equation in nondivergence form
once under the heat integral gives a convolution with
$C(t-s)^{-1/2}$ against $\|n_x(s)\|_\infty$, with initial contribution
$Ct^{-1/2}$. Iteration on successive shorter intervals gives the assertion
for higher derivatives. The same proofs work for differences in $L^1$
or $H^j$, including weights $W$ with
$W(x)/W(y)\le C\exp(C|x-y|)$, by integrating the absolute Gaussian
derivative against this exponential. For
$h_t=\eps h_{xx}-(ch)_x+f$ with bounded spatial derivatives of $c$,
the homogeneous propagator on $0<t-s\le L$ satisfies
\begin{equation}\label{eq:smooth}
 \|W h(t)\|_p\le C_L(t-s)^{-(1/q-1/p)/2}\|W h(s)\|_q,
 \qquad 1\le q\le p\le\infty .
\end{equation}
The heat kernel gives the indicated power, and the divergence term adds
an integrable convolution in the target norm. On a subinterval the same
argument in nondivergence form gains one spatial derivative at cost
$C_L(t-s)^{-1/2}$, by placing one derivative on the heat kernel.
Iteration gives any fixed number of derivatives away from $s$.
Localized smooth sources are included by variation of constants.
For bounded drift and $n$, the $L^1$ to $L^\infty$ estimate
requires only bounded $c$, by the same first convolution argument.

For $\cD_d$ data approximate in $L^1$ by smooth physical data.
One may use convolution by even mollifiers, which preserves
the excess. The flux difference has the form
\[
 F(E_1)(1-n_1-n_2)(n_1-n_2)+7(E_1-E_2)n_2(1-n_2),
 \qquad \|n_2(1-n_2)\|_1\le\|n_2-H_0\|_1.
\]
Hence on bounded intervals with bounded $E,s$, the preceding
$L^1$ estimate and $|s_1-s_2|\le4\|n_1-n_2\|_1$ give a
Lipschitz estimate for the coupled flow in $L^1\times\R$.
The bounds hold first on a common short interval by the same
integral inequalities with $|E|+\|n-H_0\|_1$ stopped at twice
its initial bound plus one. They give a unique limit, and
\eqref{eq:smooth} followed by spatial differentiation gives
continuous dependence into $\cX_d$ at every positive time.
Indeed $n-N$ is then in $L^2$ by boundedness and integrability,
and one gains successive derivatives on shorter subintervals.
These arguments apply up to any time with bounded $E,s$.

When we prescribe the same continuous drift for both densities,
their difference $w$ satisfies
\begin{equation}\label{eq:positive}
 w_t=\eps w_{xx}-\p_x\big[A(t)(1-n_1-n_2)w\big].
\end{equation}
The kernel is positive for positive elapsed time and preserves the integral
in the terminal variable. These properties follow from the strong maximum
principle and integration of the mild equation, or from the Gaussian
bounds for divergence form equations
\cite[Theorems~7 and 10(ii)]{aronsonoriginal},
\cite[(1)--(2)]{aronson}. If the positive
and negative parts of $w$ both have positive mass, their evolutions
overlap and the $L^1$ norm strictly decreases.
This strict form of scalar comparison will be used even when
the drift is taken from only one of the two solutions.

\subsection{The inverse equation and comparison bounds}
Let $n_c$ solve the scalar equation with the drift of $n$,
starting from $N(x-d)$. For $n_c$ and, more generally, for
smooth increasing data with the properties
\begin{equation}\label{eq:rigid}
 n(t,d-x)=1-n(t,d+x),\qquad n_x(t,x)>0,\qquad
 n_{xx}(t,d+x)\le0\quad(x>0),
\end{equation}
these properties persist. Indeed the reflected complement solves
the same equation, and \eqref{eq:positive} with $n_1=n_2$ applies
to the derivative. On $x>0$, $m(t,x)=2n(t,d+x)-1$ satisfies
$m_t=\eps m_{xx}+A m m_x$ and
\[
 (m_{xx})_t=\eps (m_{xx})_{xx}+A m(m_{xx})_x+3A m_x m_{xx},
 \qquad m_{xx}(t,0)=0,
\]
so the maximum principle preserves concavity.

In the rest of this subsection use $s,r$ for the integrals of
whichever profile satisfies \eqref{eq:rigid}. Let $X(t,y)$ solve
$m(t,X(t,y))=y$, $0\le y<1$, and put
\begin{equation}\label{eq:coordinates}
 \begin{gathered}
 B=1-y^2,\qquad\omega=1-y,\qquad v=X_y,\qquad p=1/v,\\
 r=4\int_0^\infty(1-n(t,d+x))\dd x
   =2\int_0^1 X\dd y=2\int_0^1\omega v\dd y .
 \end{gathered}
\end{equation}
In particular $v$ is nondecreasing. At $z=m(t,|d|)$, Fubini's
theorem gives
\begin{equation}\label{eq:observe}
 \begin{aligned}
 s-S&=2\int_0^1(X-|d|)_+\dd y=2\int_z^1\omega v\dd y,
      & X(t,z)&=|d|,\\
 s-S&\le r\le s-S+2|d|. &&
 \end{aligned}
\end{equation}
Differentiating the inverse relation as in
\cite[Proposition~4.1]{bbh} and using \eqref{eq:sphysical} yields
\begin{equation}\label{eq:inverse}
 \begin{aligned}
 X_t&=yF-\eps p_y,& v_t&=F-\eps p_{yy},\\
 \dot r&=F+2\eps p(t,0),&
 \dot s&=B(z)F+2\eps p(t,z).
 \end{aligned}
\end{equation}
Here $X(t,0)=p_y(t,0)=0$ and $p(t,1)=0$ by the decay of $n_x$.
Transport disappears from the equation for $u=v-r$,
\begin{equation}\label{eq:shape}
 \int_0^1\omega u\dd y=0,\quad
 u_t=\eps\cL_r(u),\qquad
 \cL_r(u)=-\p_{yy}\frac1{u+r}-\frac2{u(0)+r}.
\end{equation}

We need estimates that do not require an upper bound on $p(t,0)$.
For $L=t_2-t_1$,
\begin{align}
 F\le K,\quad K\ge0
 &\quad\Longrightarrow\quad
 s(t_2)-s(t_1)\le 2KL+C\sqrt{\eps L},\label{eq:heat}\\
 F\le-k<0
 &\quad\Longrightarrow\quad
 s(t_2)-s(t_1)\le 4\eps(\log 2)/k .\label{eq:compress}
\end{align}
For $x\ge0$ let $q(t,x)=1-n(t,d+|d|+x)$. Then
$0\le q\le1/2$, $q_x\le0$ and
\[
 s=S+4\int_0^\infty q\dd x,\qquad
 q_t=\eps q_{xx}-F(1-2q)q_x .
\]
Under the first hypothesis $q_t\le\eps q_{xx}-Kq_x$.
On $x>K(t-t_1)$ use the moving coordinate $x-K(t-t_1)$. The heat
evolution of the initial data extended by zero plus
$\tfrac12\operatorname{erfc}((x-K(t-t_1))/\sqrt{4\eps(t-t_1)})$
dominates the solution in this coordinate. The omitted interval
contributes at most $KL/2$ to the integral.

Under the second hypothesis $q_t\le\eps q_{xx}+k(q-q^2)_x$.
The stationary solution $q_k=(1+\exp(kx/\eps))^{-1}$ has boundary
value $1/2$. The integral of $(q-q_k)_+$ cannot increase, by positive
part comparison with zero incoming boundary difference. Indeed this
positive part is dominated by the solution of the linear divergence
equation for the difference with absorbing boundary and initial value
$(q(t_1)-q_k)_+$. Its integral strictly decreases over every positive
time if initially positive, by positivity and the boundary point lemma.
Integrating $q_k$ gives \eqref{eq:compress}.

If $r\le r^*$, then for $C>4r^*$ we also have
\begin{equation}\label{eq:upper}
                      v(t,y)\le r(t)+C/B(y)
\end{equation}
provided the bound holds initially. Indeed, on $0\le y<l<1$
compare with $\bar v=r+C/(l^2-y^2)$. For $\bar p=1/\bar v$,
$\bar p_{yy}\ge-2/C-8r^*/C^2$ and $p(t,0)\ge1/r^*$.
Thus $\bar v_t>F-\eps\bar p_{yy}$. At a first contact
$p_{yy}\ge\bar p_{yy}$, which is impossible by \eqref{eq:inverse}.
Even reflection covers $y=0$. We let $l\uparrow1$.
The same bound holds without initial conditions on a compact
invariant set with \eqref{eq:rigid}. In this case one decreases
$C$ from a large value at fixed $l$ and takes the time derivative
at contact on a complete trajectory. Uniform bounds on compact
$y$ intervals follow from compactness, strict positivity of $n_x$
and smoothing from one unit earlier.

\subsection{Tightness and asymptotic symmetry}
To bound $s$ for general data we apply
\eqref{eq:heat}--\eqref{eq:compress} to $s_c$, the observation of
$n_c$. Fix intermediate levels
\begin{equation}\label{eq:cross}
       \eL<a_-<0<a_+<\eR,\qquad
       k_0=\min\{-7a_-,7a_+\}>0 .
\end{equation}

\begin{lemma}\label{lem:compact}
Every solution from $\cD_d$ is global, and the orbit after time
one is precompact in $\cX_d$. Its limit set $\Lambda$ is compact
and connected. Each of its points lies on a complete trajectory
in $\Lambda$ satisfying \eqref{eq:rigid}.
\end{lemma}
\begin{proof}
By \eqref{eq:positive},
\[
 |s(t)-s_c(t)|\le4\|n(t)-n_c(t)\|_1
             \le4\|n(0)-N(\cdot-d)\|_1=:D .
\]
Since $s\ge0$, the field is bounded above. On any excursion
$s>\shi+1$ we have $\dot E\le-\beta/\eta$ until $E\le a_-$,
and it cannot cross back. In the first part of length at most
$C\eta$, \eqref{eq:heat} bounds the increase of $s_c$.
In the remaining part use \eqref{eq:compress} with $k=k_0$.
This bounds $s$ even on an initial excursion. The field is now
bounded below by its equation, giving global existence.

By \eqref{eq:observe} the corresponding $r_c$ is bounded.
Since initially $v_c=1/B$, \eqref{eq:upper} gives
$X_c\le C\operatorname{arctanh}y$ and hence uniform exponential
tails for $n_c$.
To obtain tightness for $n$, approximate
its initial datum in $L^1$ by functions agreeing with $N(x-d)$
outside a compact interval and bounded away from $0,1$ inside it.
Use the actual drift for all these evolutions. They are trapped
between two spatial translates of $n_c$ depending on the approximation.
The $L^1$ comparison gives uniform tightness for $n-H_0$.
Local compactness and the uniform spatial derivative bounds after
positive time now give precompactness in $\cX_d$. For example,
tightness in $H^2$ for $n-N$ follows by integration by parts with
a smooth cutoff on a tail, using bounded derivatives through order
four and the small $L^1$ tail, also on the cutoff strip.
The same proof applies to $n_c$.

The nonincreasing distance $\|n-n_c\|_1$ must tend to zero.
Otherwise a limit pair along a sequence of late times has a nonzero
zero-mass difference. The two evolutions over the next unit of time
converge to solutions with the same prescribed drift by continuous
dependence of the coupled solution and its scalar companion.
Strict decrease in \eqref{eq:positive} contradicts convergence of the
distance. Precompactness gives convergence in $H^2$ as well.
The intersection of the nested compact connected closures of
the orbits after times $j\ge1$ is $\Lambda$.
Every point of $\Lambda$ lies on a complete
trajectory in $\Lambda$, by taking limits from successively earlier
integer times and using a diagonal subsequence. The density on each
such trajectory has \eqref{eq:rigid}, by the convergence to $n_c$
and strict positivity applied to the derivative equation over the
preceding unit of time.
\end{proof}

%% file: manuscript/passages.tex
\section{Equilibria and passages through the folds}\label{sec:passages}
Every periodic orbit is its own limit set, so
\lem{lem:compact} permits a common analysis of periodic solutions
and late visits of general solutions. The first distinction is
whether the observation can pass below $\slo$. We also need to
distinguish two stationary profiles whose observations can be
exponentially close to that level.

\subsection{Stationary profiles and comparison under compression}
At equilibrium the flux is constant, hence zero by the end limits.
Integration and the mass condition give all the possibilities,
\begin{equation}\label{eq:steady}
 \begin{gathered}
 n(x)=(1+e^{-k(x-d)})^{-1},\qquad
 k=A/\eps>0,\qquad E=-A/7,\\
 s=R(E)=S+Q_\eps(A),\qquad
 Q_\eps(A)=\frac{4\eps}{A}\log(1+e^{-A|d|/\eps}).
 \end{gathered}
\end{equation}
The function $S+Q_\eps(\eps k)$ decreases smoothly with strictly
negative derivative from infinity to $S$. Denote its inverse by
$k(s)$. When $S<s_0$ the equation
\begin{equation}\label{eq:stroots}
         7E_m(s)+\eps k(s)=0
\end{equation}
has a unique root near $s_0$ by the implicit function theorem.
Write $s_e,E_e$ for the corresponding scalars.

Consider a compact invariant set of complete trajectories with \eqref{eq:rigid},
for example a periodic orbit or a bounded trajectory's limit set
as in \lem{lem:compact}. If $0<A_-\le A(t)\le A_+$ on this set,
then
\begin{equation}\label{eq:twosig}
 S+Q_\eps(A_+)\le s(t)\le S+Q_\eps(A_-) .
\end{equation}
Indeed on the centred right half-line the deficit $q=1-n(t,d+x)$
has $q(0)=1/2$ in space, $q_x\le0$ and
$q_t=\eps q_{xx}+A(q-q^2)_x$. It is a subsolution for $A_-$
and a supersolution for $A_+$. The positive part argument for
\eqref{eq:compress} applies in each order. Neither $\int(q-q_{A_-})_+$ nor $\int(q_{A_+}-q)_+$
can have a positive maximum over the invariant set. Such a
maximum would be strictly smaller than the same integral
one time unit earlier.
Integration from $|d|$ to infinity gives \eqref{eq:twosig}.

Assume $d\ne0$. On compact subintervals of $A>0$ we have
\begin{equation}\label{eq:qsmall}
 Q_\eps(A)\asymp\eps e^{-A|d|/\eps},\qquad
 |Q_\eps'(A)|\le C e^{-A|d|/\eps}.
\end{equation}
Suppose the set lies near a fixed point $(E_*,S)$ with $R(E_*)=S$
and $A_*=-F(E_*)>0$. Take $A_-,A_+$ to be the extreme drifts,
with the neighbourhood small enough that $A_+-A_-$ is
less than $A_-/2$. By \eqref{eq:twosig} and \eqref{eq:qsmall},
\begin{equation}\label{eq:tinyosc}
 \osc s\le C e^{-A_-|d|/\eps}\osc E.
\end{equation}
At the extrema of $E$ on complete trajectories $s=R(E)$.
If $R'(E_*)\ne0$ this gives $\osc s\ge c\osc E$.
If $E_*=\eL$ and $S=\slo$, assume the set lies entirely on
one side of that fold. At both extrema $R(E)-\slo\ge Q_\eps(A_+)$,
so $|R'(E)|\ge c\sqrt{Q_\eps(A_+)}$ throughout the interval
between the extrema, by quadratic contact. Consequently
$\osc s\ge c\sqrt{Q_\eps(A_+)}\osc E$. Since $2A_->A_+$ with
a fixed margin, this lower bound also contradicts
\eqref{eq:tinyosc} unless both scalars are constant.
In that event the two sigmoid comparisons coincide and determine
the whole stationary state. This argument applies to a union of
stationary states as well, giving uniqueness on each specified side.

\subsection{Excursions and arrival sections}
We now derive bounds independent of the initial data. We work
at fixed $d$ throughout. To obtain a conclusion for all
sufficiently small positive parameters, it suffices to exclude
a sequence of exceptions with $\eps,\eta\to0$. We claim that on $\Lambda$,
uniformly over the choice of limit set,
\begin{equation}\label{eq:slab}
 |E|\le C,\qquad \slo-o(1)\le s\le\max(\shi,S)+o(1),
 \qquad r\le C,\qquad v\le C/B .
\end{equation}
Indeed, at the maximum of $E$ we have $R(E)=s\ge S$, giving an
upper bound. For fixed $\rho>0$, during an excursion above
$\max(\shi,S)+\rho$, the field drops at speed at least
$\beta\rho/\eta$ while $E\ge a_-$. Thus $s$ can increase by at
most $O_\rho(\eta+\sqrt{\eps\eta})+O(\eps)$, first by
\eqref{eq:heat}, then by \eqref{eq:compress}. If there is no
beginning in the past then $E\le a_-$ throughout that past, by
boundedness backwards. Comparison with the stationary deficit
$q_{k_0}$ gives $s\le S+4\eps(\log 2)/k_0$. Indeed the integral
of the positive part in the proof of \eqref{eq:compress} would
otherwise have a positive limit backwards. Compactness of time
translates would give a complete trajectory with this constant
positive value, contrary to strict decrease. Now the minimum of
$E$ is bounded below. Below $\slo-\rho$ we have $\dot s\ge-C$
and the field rises at speed at least $\beta\rho/\eta$ while
$E\le a_+$. Thereafter $\dot s>0$. A past half-line in this
region would have $E\ge a_+$ and $\inf\dot s>0$ by compactness
at fixed parameters. This proves the scalar bounds.
The last two follow from \eqref{eq:observe} and \eqref{eq:upper}.

Whenever $s-S\ge c>0$, \eqref{eq:observe} gives
\begin{equation}\label{eq:sep}
 r\ge c,\qquad c\le 2\int_z^1\omega v\dd y\le C(1-z),
 \qquad p(t,z)\le z/|d|\quad(d\ne0),
\end{equation}
where the last bound follows from $|d|\le z v(t,z)$.
In particular $B(z)\ge b_*>0$ if $S<\slo$.
For an interval $J=[t_1,t_2]$ integrate \eqref{eq:inverse} to get
\begin{equation}\label{eq:longaverage}
 \int_J \big(p(t,y)-B(y)p(t,0)\big)\dd t
 =\frac1\eps
 \left[\frac{y^2}2r(t)-\int_0^y X(t,l)\dd l\right]_{t_1}^{t_2}.
\end{equation}
If $r\ge c$ on $J$, choose $y_0<1$ so close to one that
$2\int_{y_0}^1\omega v\le c/2$. Then $v(t,y_0)\ge c/2$ by
monotonicity. At this $y_0$, \eqref{eq:longaverage} yields
\begin{equation}\label{eq:avgforward}
      P_0(t):=2\eps p(t,0),\qquad
      \int_J P_0(t)\dd t\le C(1+\eps |J|).
\end{equation}
These estimates also apply on forward intervals with the same
bounds on $r,v$.

Choose $E_-(\shi)<j_-<\eL$ and $\eR<j_+<E_+(\slo)$.
An arrival at $j_-$ is the first downward crossing from the
opposite fold, and at $j_+$ the first upward crossing from the
left fold. A passage runs from one such arrival to the next.

\begin{lemma}\label{lem:itinerary}
Suppose $S<\slo$. Either $|E|+|s-s_0|=o(1)$ uniformly on
$\Lambda$, or $\Lambda$ contains a complete trajectory making
alternating passages in both time directions. On the latter
trajectory the observations at $j_-,j_+$ are respectively
$\shi+o(1),\slo+o(1)$, and passage lengths are bounded above and
away from zero. The same properties hold on its invariant closure.
\end{lemma}
\begin{proof}
On $E\le a_-$ we have $\dot s\le-c+P_0$. Hence
\eqref{eq:avgforward} bounds the length of any such interval.
On $E\ge a_+$ we have $\dot s\ge c$. A visit to $E\le\eL$
must therefore lead to an upward exit through $\eL$, with
$s\le\slo$ there. Until the first subsequent visit to $a_-$,
\eqref{eq:compress} gives $s\le\slo+O(\eps)$.
On $[a_-,j_+]$ the minimum of $R-\slo$ is positive, so the
field reaches $j_+$ within $O(\eta)$ by \eqref{eq:heat}.
From $E\ge\eR$ the exit has $s\ge\shi$, and this persists
until $a_+$ is reached. Since $R<\shi$ on $[j_-,a_+]$,
the field reaches $j_-$ within $O(\eta)$ by $\dot s\ge-C$.
The crossings are transverse. By \eqref{eq:slab} their
observations differ by $\Delta s+o(1)$, giving the lower time
bound by \eqref{eq:heat} and $\dot s\ge-C$. Taking time translates
at successive arrivals and extracting limits of any finite number
of adjacent passages proves the assertion in both directions.
The same argument applies on the closure.

If the entire set stays between the folds, follow a trajectory
through its minimum $m$ of $E$, where $s=R(m)$. If $m\le-a$ for
fixed small $a>0$, it reaches $m+a/2$ in bounded time since
$\dot s\le-c_a+P_0$ up to that point. The observation is then
at most $R(m)+O_a(\eps)$ by \eqref{eq:compress}. On
$[m+a/2,\eR]$ the difference $R(E)-R(m)$ has a uniform positive
lower bound. This gives a fast crossing of $\eR$, a contradiction.
At a maximum $M\ge a$ use $\dot s\ge c_a$ up to $M-a/2$ and
$R(E)<R(M)$ on $[\eL,M-a/2]$ to obtain a crossing of $\eL$.
Thus $E=o(1)$. If $s$ were separated from $s_0$ by a fixed
amount, $\dot s\ge-C$ would give a fixed interval of separation
forward for large $s$ or backward for small $s$, contrary to the
field equation.
\end{proof}

\subsection{Mass levels at and above the lower fold}
When $S\ge\slo$, the derivative $\dot E$ at $\eL$ is strictly
negative for $t>0$. The original trajectory eventually stays on
one side, so $\Lambda$ lies strictly on that side by completeness.
On the left, \eqref{eq:twosig} gives $s=S+o(1)$ uniformly.
At both extrema $R(E)=s$, hence the entire set is near the left
root at $S$. By \eqref{eq:tinyosc} it is a single equilibrium.

On the right of $\eL$ the minimum of $E$ must be negative.
Indeed there $\eta\ddot E=-\beta\dot s$, and $\dot s>0$ if
$E\ge0$. Thus $S\ge s_0$ is impossible. For
$\slo\le S<s_0$ a visit to $E\ge\eR$ would still yield a
downward crossing of $\eL$ as in \lem{lem:itinerary}.
Here $\dot s$ has a positive minimum on the part with
$E\ge a_+$ by compactness at fixed parameters.
On a set strictly between the folds, $s-R(E)=o(1)$ uniformly.
In fact a gap of fixed magnitude would retain its sign and at
least half that magnitude up to a fold in time $O(\eta)$, by
monotonicity of $R$, \eqref{eq:heat} and $\dot s\ge-C$.

At any observation value on $\Lambda$ there are points of both
weak signs of $\dot s$. For an interior value take limits of
upward and downward crossings of the original trajectory at
arbitrarily late times, using \eqref{eq:sphysical}. At either
extreme use completeness. At levels a fixed distance above $s_0$
we would have $F>0$. At levels below $s_0$ separated from both
$s_0$ and $S$, we have $F\le-c$ and \eqref{eq:sep} gives
$\dot s<0$ since $d\ne0$. By connectedness, along any sequence
of parameters tending to zero one can thus extract a subsequence
on which the middle set approaches either the root at $S$ or
$(0,s_0)$. At the root at $S$, \eqref{eq:tinyosc} again gives
stationarity. We treat the neighbourhood of $(0,s_0)$ in
Section~\ref{sec:bounds}.

This also proves the equilibrium count in
\thm{thm:classification}. Indeed for $S\ge\slo$ there is a
root of $s-S-Q_\eps(-7E_-(s))=0$ between $S$ and $S+\rho$
for every sufficiently small fixed $\rho>0$ and then small
$\eps$. Here $E_-$ continues on $[\slo,\infty)$. The same
holds on the middle branch if $S<s_0$. Both one-sided roots
exist at $S=\slo$, and \eqref{eq:tinyosc} gives uniqueness
on each side. The root of \eqref{eq:stroots} near $s_0$
exists exactly in the range $S<s_0$. When $S<\slo$ the latter
is the only possibility by \lem{lem:itinerary}.

\subsection{Existence by a return on a convex set}\label{sub:exist}
To obtain an actual circuit, we first allow nonsmooth initial
profiles on a section. This avoids a lower bound on the inverse
slope in the fixed point construction. In particular the estimate
\eqref{eq:avgforward} suffices even when the centre is observed.

\begin{proposition}\label{prop:exist}
For $S<\slo$ and sufficiently small $\eps,\eta>0$, a regular
periodic solution exists with one circuit per least period.
\end{proposition}
\begin{proof}
We construct a compact convex set of data at the left arrival,
then verify that one circuit gives a continuous self-map.

\step{1}{Data at the section}
Use $E=j_-$ and $s\in[\shi-\rho,\shi+\rho]$ with fixed small
$\rho>0$ such that $\slo-2\rho>S$. For
$u\in L^1((0,1),\wgt\dd y)$ with zero $\wgt$ moment put
\[
 X_{u,r}(y)=\int_0^y u(v)\dd v+ry,\qquad
 H(u,r)=S+2\int_0^1(X_{u,r}(y)-|d|)_+\dd y.
\]
There is a unique real $r=r(u,s)$ with $H(u,r)=s$.
Indeed $H$ is continuous, tends to $S$ at $-\infty$, tends
to infinity at $+\infty$ and increases strictly once above $S$.
These facts follow from the $L^1(\dd y)$ bound on the primitive
by $\int\wgt|u|$ and from positivity of $y$ on $(0,1)$.
In particular $r$ is continuous by bracketing. It is concave
in $(u,s)$ since its hypograph is $H(u,r)\le s$ and $H$ is
jointly convex.

Let $\mathcal K$ consist of the specified $(u,s)$ with
\[
 u\ \text{nondecreasing},\qquad
 u+r(u,s)\ge0,\qquad u\le C/B
 \quad\text{almost everywhere}.
\]
This set is convex by concavity of $r$ and contains the data
with $u=0$. For $v=u+r\ge0$, $X_{u,r}\ge0$ and
$2\int_0^1 X_{u,r}=r$. Thus
\[
 s-S\le r\le s-S+2|d|.
\]
Consequently $u$ is uniformly bounded below. Monotone subsequence
selection on compact intervals and domination by $C/B+C'$ in the
weighted integral give compactness, using continuity of $r$ to
pass to the constraints. Take $C$ large enough for the forward
comparison in \eqref{eq:upper} on a slightly larger
strip than $\slo-2\rho\le s\le\shi+2\rho$.
The nondecreasing $X_{u,r}$ determines the initial centred $m$
on $x>0$ as the length of $\{y\in(0,1): X_{u,r}(y)\le x\}$.
Extend by oddness and use $n(d+x)=(1+m(x))/2$. This gives a
physical density of mass $-d$ relative to the step, with
observation $s$ by integration in the opposite order. It is
continuous as a function of $(u,s)$ in the $L^1$ metric. In fact
the distance between two such densities equals
$\int_0^1|X_1-X_2|\dd y$ by measuring the area between the graphs.

\step{2}{Bounds up to return}
For positive time the solution has \eqref{eq:rigid}, and
$v(t,y)\le r(t)+C/B(y)$ as long as the observation stays in
the indicated strip. To justify this also for the limiting data,
extend the initial $v$ to the left of zero by its right limit
there. Average $v(y-l)$ with a smooth nonnegative kernel of integral
one supported in $1/(2j)<l<1/j$ and add $1/(jB(y))$.
The resulting $v_j$ are positive, smooth, even on reflection,
nondecreasing and bounded by $v+1/(jB)$ almost everywhere.
The corresponding $r_j=2\int\wgt v_j$ tend to $r$ by dominated
convergence. These smooth inverse profiles give smooth physical
data with exponential tails, concave on the right, and initial
bound $v_j\le r_j+(C+o(1))/B$. The forward comparison applies
with that constant, taking a slightly enlarged strip for the
approximation. The physical solutions converge by the finite-time
$L^1$ estimates of Section~\ref{sub:evolution}, with spatial
derivatives on every compact positive-time subinterval.
Monotonicity and concavity pass to the limit, and strict positivity
of the derivative follows from the positive kernel over any
preceding positive interval. Thus the inverse bounds pass locally
on $[0,1)$ as well.
For these initial data the solution stays in the strip. Indeed, the excursion argument
for \eqref{eq:slab} applies starting at the levels
$\shi+\rho,\slo-\rho$. The field is bounded there by its equation
and the initial value. Hence \eqref{eq:sep} and \eqref{eq:avgforward}
hold up to every arrival, the latter by passage to the initial
time from positive times. The proof of \lem{lem:itinerary} now
gives a passage from $j_-$ to $j_+$ and back, both of bounded
duration. At the two arrivals $s$ is respectively
$\slo+o(1)$ and $\shi+o(1)$. For example, the upper bound on
the first arrival follows from the exit through $\eL$ and
\eqref{eq:compress}. For the lower bound use the forward
excursion estimate below $\slo-\rho'$ for every fixed
$\rho'>0$. The upper excursion estimate with $\rho'$ applies
after this first arrival. In particular both passages take a
positive minimum time.

\step{3}{The fixed point}
The new observation lies in the initial interval and
\eqref{eq:upper} gives the same shape constraint. Hence the
return maps $\mathcal K$ to itself. It is continuous since the
first hits of the opposite sections are transverse with the
specified orientations. Smoothing gives local convergence of the
inverse derivatives on $[0,1)$ and the common bound on
$\omega|u|$ gives convergence in the shape norm. By the Schauder
fixed point theorem there is a fixed point, regular by smoothing.
Each crossing of $E=0$ occurs during a fast passage from $a_-$
to $j_+$ or $a_+$ to $j_-$. The field is strictly monotone
during either passage. Thus the period is least.
\end{proof}

%% file: manuscript/bounds.tex
\section{Bounds on the inverse slope and exclusion of middle oscillations}
\label{sec:bounds}
Two types of complete trajectories remain. On an alternating
trajectory the field reverses the transport twice on each turn.
Near $(0,s_0)$ the drift can be much smaller. We need a common
spatial estimate in the two cases,
\begin{equation}\label{eq:both}
                        c/B\le v\le C/B .
\end{equation}
By a complete alternating trajectory we mean one as in
\lem{lem:itinerary}, on its compact invariant closure.
This includes the orbit of \prop{prop:exist}.
In the middle case we work on compact invariant sets as in
Section~\ref{sec:passages} with $S<s_0$
and $|E|+|s-s_0|=o(1)$ uniformly along a sequence
$\eps,\eta\to0$. The constants in \eqref{eq:both} will be uniform
along the sequence. The upper bound follows from \eqref{eq:slab}.
The lower bound requires separate arguments according to whether
$p(t,z)$ observes the largest slope.

\subsection{Time spent on the two branches}
Extend $E_i$ by its endpoint values outside $[\slo,\shi]$,
using $i=-,+$ on the passages starting at $j_-,j_+$, respectively.
For any subinterval $J$ of a complete alternating trajectory,
\begin{equation}\label{eq:badtime}
 \int_J |E(t)-E_i(s(t))|\dd t
 \le o(1)(1+|J|)+C\int_J P_0(t)\dd t .
\end{equation}
Indeed on a single passage $\int|\dot s|\le C$ by
\eqref{eq:avgforward} and \eqref{eq:inverse}. Multiplying the
field equation by $\dot E$ and integrating $s\dot E$ by parts
gives $\eta\int\dot E^2\le C$. Thus $\int |R(E)-s|^2\le C\eta$.
Up to the first visit to the fold, uniform continuity of the
inverse on the outside branch gives an $o(1)$ integral error.
On the left, from the fold to $a_-$ we have
$s\in[\slo-o(1),\slo+O(\eps)]$ by \eqref{eq:compress} and
$\dot s\le-c+P_0$. The length of any subinterval here is at
most $o(1)+C\int P_0$ on that subinterval. On the right we
use $\dot s\ge c$ until $a_+$. The remaining jumps take
$O(\eta)$ time, and $J$ meets at most $C(1+|J|)$ passages.
The two outside speeds enter through
\begin{equation}\label{eq:wbranch}
 w(s)=\frac1{|F(E_-(s))|}+\frac1{F(E_+(s))},\qquad
 \slo\le s\le\shi .
\end{equation}

\subsection{Observation at the centre}\label{sub:centre}
Here $d=0$ and $r=s$. We first estimate $u$ in a weighted
integral and then compare near $y=0$. For the alternating
itinerary let $\mu$ be the probability proportional to
$w(s)\dd s$ on $[\slo,\shi]$. For the middle case let
$\mu$ be unit mass at $s_0$. Write $s_*$ for the least point of
the support. As in the stationary construction in
\cite[Proposition~5.3]{bbh}, there is a unique $c_*>0$ and
a unique increasing function $U$ satisfying
\begin{equation}\label{eq:average}
 \int\frac{\dd\mu(s)}{U(y)+s}=c_* B(y),\qquad
 U(0)+s_*>0,\qquad \int_0^1\omega U\dd y=0 .
\end{equation}
In fact $D(q)=\int(q+s)^{-1}\dd\mu(s)$ decreases from infinity
to zero on $q>-s_*$. Divergence at the endpoint follows from
the atom or the positive density there. Put $U=D^{-1}(c_*B)$.
Then $U-1/(c_*B)$ is smooth up to $1$ since
$D(1/t)=t+O(t^2)$ is analytic near zero. The moment decreases
continuously from infinity to $-s_*/2$ as $c_*$ increases,
by domination starting at any positive $c_*$.

On a passage, using the constant extensions of $E_i$
for the small excursions past the endpoints, put
\begin{equation}\label{eq:correct}
 V=U+\eps H_i(s,y),\qquad
 H_i(s,y)=\int_{\slo}^s
 \frac{\cL_{\sigma}(U)(y)}{F(E_i(\sigma))}\dd\sigma .
\end{equation}
By \eqref{eq:average}, $\int\cL_s(U)\dd\mu=0$. Thus $H_-,H_+$
agree at both endpoints. They have zero $\omega$ moment by
integration by parts, and all spatial derivatives are bounded.
On the middle set take $V=U$. In both cases $V+s\asymp1/B$
and on any time interval $J$,
\begin{equation}\label{eq:defect}
 \int_J\|V_t-\eps\cL_s(V)\|_\infty\dd t+
     \sum_{J}\|\Delta V\|_\infty
 \le\eps\left[o(1)(1+|J|)+C\int_J P_0\dd t\right].
\end{equation}
Indeed, use \eqref{eq:badtime}, $\dot s=F(E)+P_0$ and
$\|\cL_s(V)-\cL_s(U)\|_\infty=O(\eps)$ between arrivals.
Each jump of $V$ is $\eps o(1)$ by the endpoint agreement.
In the middle case $\cL_{s_0}(U)=0$.

For $0<\alpha\le1$ write $N_\alpha(w)=\int_0^1\omega^\alpha |w|$.
We claim that
\begin{equation}\label{eq:close}
                   \sup_t N_1(u(t)-U)=o(1).
\end{equation}
Put $w=u-V$, $D=1/[v(V+r)]$, $Q=Dw=1/(V+r)-p$.
Between arrivals,
\begin{equation}\label{eq:dw}
 w_t=\eps[Q_{yy}+2Q(0)]+f_1,\qquad
 f_1=\eps\cL_r(V)-V_t,\qquad \int_0^1\wgt w=0 .
\end{equation}
We have $D\ge c\wgt^2$ and $\wgt|w|\le C$.
The convex absolute value inequality for $Q_{yy}$ gives
\begin{equation}\label{eq:kato}
 \begin{split}
 \frac{\dd}{\dd t}N_\alpha(w)\le{}&
 -c\eps\alpha(1-\alpha)N_\alpha(w)+\|f_1\|_\infty\\
 &+\eps |Q(0)|\left[
   -\alpha+2\int_0^1\wgt^\alpha\sgn(w(y))\sgn(w(0))\dd y\right].
 \end{split}
\end{equation}
The derivative is understood after integration in time. Indeed
$\sgn w=\sgn Q$ and $Q_y(0)=0$. One can regularize $|Q|$ in the
spatial inequality and use the chain rule for $|w|$ in time, with
$\sgn(0)=0$. To justify the endpoint, test first with
$(\wgt^\alpha-(1-l)^\alpha)_+$ for $l<1$. The extra term is bounded
in time integral by $\alpha(1-l)^{\alpha-1}\int_J |Q(t,l)|\dd t$.
For a fixed finite interval $X_t=yF-\eps p_y$ and \eqref{eq:upper}
give
\[
 \left|\p_y\int_J p(t,y)\dd t\right|
 \le C_J(1+|\log(1-y)|).
\]
The time integral vanishes at $1$ by dominated convergence, since
$p\le p(t,0)$ is bounded on the interval. Thus the extra term tends
to zero, including for an initially large slope. Fatou's lemma suffices
for the dissipative term.

Fix $\rho>0$. Whenever $N_1(w)\ge\rho$, each sign carries at least
$\rho/2$ in this norm. Since $\wgt|w|\le C$, the set of each sign
has length at least $\rho/(2C)$. Its integral of $\wgt^\alpha$ is
bounded below by a positive constant depending only on $\rho$ and $C$.
Consequently for $\alpha<1$ sufficiently close to one the bracket in
\eqref{eq:kato} is at most $-c_\rho$ when $Q(0)\ne0$.
Also $0\le N_\alpha-N_1\le C(1/\alpha-1)$ on these functions, so
we can ensure $N_\alpha\ge2\rho$ implies $N_1\ge\rho$.
Since $p(t,0)\le C+|Q(0)|$, integration using \eqref{eq:defect}
now gives, on any interval $[t_1,t_2]$ where $N_\alpha\ge2\rho$,
\begin{equation}\label{eq:fall}
 N_\alpha(w(t_2))-N_\alpha(w(t_1))
 \le \eps\delta-C_\rho\eps(t_2-t_1)
\end{equation}
with $C_\rho>0$. We choose $\delta$ sufficiently small after fixing
$\rho,\alpha$, then $\eps,\eta$ sufficiently small. The coefficient
of $\int |Q(0)|$ on the right is absorbed by its negative term.
The uniform bound on $N_\alpha$ excludes staying above $2\rho$
throughout the past. After any upward crossing of $2\rho$,
including a jump of size $\eps o(1)$, \eqref{eq:fall} precludes
reaching $3\rho$. This proves \eqref{eq:close}.

On compact subintervals of $(0,1)$, monotonicity of $v$ upgrades
\eqref{eq:close} to uniform convergence of $u$ to $U$ there.
Indeed a discrepancy of fixed size gives one of half that size on a
one-sided interval of fixed length, by the common modulus of continuity
of $U$. This observation alone would not control $v(t,0)$.
Fix small $\rho>0$. There are arbitrarily early times with
$u(t,0)\ge U(0)-\rho/2$. Otherwise, for small fixed $h>0$
the difference $p(t,0)-p(t,h)$ would be at least $c\rho$
throughout a past half-line by the interior estimate. Its upper
long-time average is at most $Ch^2$ by \eqref{eq:longaverage}
and \eqref{eq:avgforward}.
On $[0,h]$ compare $u$ from below with
$L(y)=U(0)-\rho+K y^2$. For all the relevant $r$, $L(0)+r$ is
bounded below by a fixed positive constant. Choose $K$ large and then
$h$ so small that $Kh^2<\rho/4$ and
\[
 -\p_{yy}(L+r)^{-1}=
 \frac{2K}{(L+r)^2}-\frac{8K^2y^2}{(L+r)^3}
 >\frac{2}{L(0)+r}.
\]
The comparison holds initially by monotonicity and at $h$ by interior
closeness. At first contact $p(t,0)\le1/(L(0)+r)$ and
$p_{yy}\le\p_{yy}(L+r)^{-1}$ at the contact point.
Thus $u_t>0$, a contradiction. Even reflection again covers zero.
We conclude that $v(t,0)\ge c>0$ uniformly.
The estimate at the other endpoint will be common to both
observation positions.

\subsection{A displaced observation on an alternating trajectory}
For $d\ne0$ we already have $p(t,z)\le1/|d|$. The central
slope may be larger. We measure the inverse derivative relative
to a shift corresponding to $\slo$ and use the time spent near
that level to construct a lower barrier.

At each time choose $r_l=r(u,\slo)$ as in the proof of \prop{prop:exist},
and put
\[
 R_1=r-r_l,\quad v_l=v-R_1,\quad X_l=X-yR_1,\qquad
 X_l(z_l)=|d|.
\]
For bounded $s$ in a fixed compact interval above $S$, the
shifts $r(u,s)$ are bounded uniformly. Indeed $u\ge-C$ and
$u\le C/B$ by the upper inverse estimate. For large negative
trial shifts the positive part in $H$ tends to zero in integral
uniformly by domination with the primitive of $C/B$. For large
positive shifts the lower bound on $u$ suffices. Even if $v_l$
is initially known only to be bounded below by $-C$, the function
$X_l$ is convex with $X_l(0)=0$. Since
\[
 2\int_0^1(X_l-|d|)_+\dd y=\slo-S>0
\]
there is a unique $z_l$, with $v_l(z_l)\ge |d|/z_l$.
The bound $v_l\le C/B$ and integration by parts give
$\slo-S\le C(1-z_l)$. The same estimates apply to the shift
for any of the indicated levels. Thus the derivative of $H$
in the shift is $B(z_l)$ at $\slo$, uniformly positive,
and likewise at the other levels. Consequently
\begin{equation}\label{eq:anchored}
 -o(1)\le R_1\le C,\qquad
 |s-\slo|\le |R_1|\le C|s-\slo| .
\end{equation}
Thus $R_1\ge c$ at the high arrival, and $v(z_l)\ge |d|/2$
throughout. Write $P(t,y)=p(t,y)/B(y)$.
Differentiating the integral of $(X_l-|d|)_+$ by
\eqref{eq:inverse} gives the exact equations
\begin{equation}\label{eq:velocityR}
 \dot R_1=F+2\eps P(t,z_l),\qquad
 (v_l)_t=-\eps\big(p_{yy}+2P(t,z_l)\big),\qquad P(t,z_l)\le C .
\end{equation}
The endpoint integration can be justified first up to $y<1$,
then by $p(t,1)=0$ and the bound on the integral of $X$ as in
\eqref{eq:longaverage}. Equivalently one can differentiate the
formula for $H$ in \eqref{eq:observe} involving $r$ and only the
compact interval $[0,z_l]$. Choose $h<1$ larger than all $z_l$.
Then $v_l(t,h)\ge|d|$ by monotonicity.

To average over a turn, let $R_0>0$ be fixed and small. For
continuous $\psi$ on a neighbourhood of $[0,R_0]$,
\begin{equation}\label{eq:lowhist}
 \int_{R_1\le R_0}\psi(R_1(t))\dd t
 = w(\slo)\int_0^{R_0}\psi(u)\dd u
       +O\left(\int_0^{R_0}\sqrt u\,|\psi(u)|\dd u\right)+o(1).
\end{equation}
Here $o(1)$ is uniform on compact families of tests. Indeed on
the arcs up to $a_-,a_+$ the derivative in \eqref{eq:velocityR}
has fixed sign with magnitude bounded above and below.
The jumps take $O(\eta)$ and the low ends of the arcs have
$R_1=o(1)$. On each arc the integral error in replacing $E$ by
$E_i(s)$ is $o(1)$, by the proof of \eqref{eq:badtime} with
$p(t,z)$ bounded in the estimate from the fold to $a_i$.
Changing variables to $R_1$ now gives \eqref{eq:lowhist} since
$F(E_i(s))=F(E_i(\slo))+O(\sqrt{|R_1|})$ by \eqref{eq:anchored}.

There is a fixed $c_0>0$ such that times with $v_l(t,0)\ge c_0$
occur arbitrarily far in the past. Otherwise throughout a past
half-line we would have $p(t,0)\ge(c_0+R_1(t))^{-1}$.
By \eqref{eq:lowhist} its integral on each turn would then be
at least $w(\slo)\log(1+R_0/c_0)-C-o(1)$, with $C$ independent
of small $c_0$. Choose $c_0$ small and then the parameters small.
The resulting lower bound contradicts the upper bound on the
long-time average in \eqref{eq:avgforward}. That bound uses only
the upper inverse estimate, $r\ge c$ and \eqref{eq:longaverage}.

\paragraph{Averaging the lower barrier.}
On $0\le y\le h$ take $g(y)=\lambda e^{K y^2}$, choosing
$K$ large and then $\lambda>0$ small. At $v_l=g$ we have
\[
 -\p_{yy}\frac1{g+R_1}
   =2K\frac{g}{(g+R_1)^2}
      +4K^2y^2\frac{g(R_1-g)}{(g+R_1)^3}.
\]
For fixed $K,\lambda$ and small parameters the denominators are
positive. The integral of the first fraction over a turn is
bounded below by a fixed positive constant for all sufficiently
small $\max g$, and that of the second fraction is
$O(\sqrt g)+o(1)$. Indeed use \eqref{eq:lowhist} and
\[
 \int_0^\infty\frac{g}{(g+u)^2}\dd u=1,\qquad
 \int_0^\infty\frac{g(u-g)}{(g+u)^3}\dd u=0.
\]
Both errors with weight $\sqrt u$ are $O(\sqrt g)$ by scaling,
and both contributions beyond $R_0$ cost $O(g)$ by bounded
turn length. Thus we may take $K$ large and then $\max g$
so small that $\max g<\min(c_0,|d|)/2$ and
\[
 f_0(t,y)=-\p_{yy}\frac1{g+R_1(t)}-2P(t,z_l(t))
\]
has mean at least two over every turn. This choice is followed
by the parameter smallness in \eqref{eq:lowhist}.

The functions $f_0$ are now uniformly bounded with two spatial
derivatives. Some fixed $T_1$ gives mean at least one on every
interval of length $T_1$, since there are only two incomplete
turns. Put
\[
 J(t,y)=\int_{t-T_1}^t\left(1-\frac{t-u}{T_1}\right)f_0(u,y)\dd u .
\]
Then $J_t\le f_0-1$ and $g+\eps J$ is a strict subsolution
of the $v_l$ equation with $R_1,P(t,z_l)$ prescribed. Indeed
the change in the production term inside the factor $\eps$
is $O(\eps)$ by the spatial bounds and $\min g>0$. The
comparison holds at $h$ and at each of the starting times
with $v_l(t,0)\ge c_0$ by monotonicity of $v_l$. The first contact argument
of Section~\ref{sub:centre}, with reflection at zero, gives
$v_l\ge c_1>0$ for all times and positions.

\paragraph{The endpoint for both observation positions.}
For $d=0$ the same conclusion $v_l\ge c_1$ holds with
$R_1=s-s_*$, $v_l=u+s_*$ and $z_l=0$ by
Section~\ref{sub:centre}, since $U(0)+s_*>0$. In this case
\eqref{eq:velocityR} follows directly from \eqref{eq:inverse},
with $-o(1)\le R_1\le C$ also for the middle case.
For $l<1$ close to one let $\gamma=c_1 B(l)/2$ and compare $v_l$
on $[l,1)$ with $\gamma/(L-y^2)$, decreasing $L$ from
$1+B(l)$ to $1$. For this comparison function the production is
\[
 \frac{2\gamma}{(\gamma+R_1(L-y^2))^2}
 \left(1+\frac{4 R_1 y^2}{\gamma+R_1(L-y^2)}\right).
\]
It exceeds $2P(t,z_l)$ uniformly for $l$ sufficiently close to
one and then $\eps,\eta$ sufficiently small. In fact $R_1$
is bounded above and $R_1\ge-o(1)$, so the parentheses are
at least $1/2$ and the first factor is bounded below by
$c/B(l)$. At $l$ and at the starting $L$ the comparison holds
by the lower bound on $v_l$. For $L>1$ the inverse slope diverges uniformly at
the endpoint on the compact invariant closure at fixed parameters.
Thus the first contact argument on this closure gives
$v_l\ge c/B$. This proves \eqref{eq:both} since $R_1\ge-o(1)$.

\subsection{Spatial estimates and contraction modulo constants}
We record the regularity consequence of \eqref{eq:both} and
a contraction argument used both near $s_0$ and after averaging.
Put $\xi=\operatorname{arctanh}y$, so $\dd y=B\dd\xi$, and use
$\tau=\eps t$. The function $U_1=B u$, extended evenly to the line,
satisfies the exact equation
\begin{equation}\label{eq:W}
 (U_1)_\tau=\p_\xi\left(\frac{(U_1)_\xi+2y U_1}{(U_1+B r)^2}\right)
             -2B p(0).
\end{equation}
By \eqref{eq:both}, $U_1$ is bounded and $U_1+B r$ is bounded above
and away from zero. The time derivatives of $r$ in this equation need
not be bounded uniformly.

\begin{lemma}\label{lem:spatial}
On the compact invariant sets satisfying \eqref{eq:both}
with common constants, all
fixed-order $\xi$ derivatives of $U_1$ and $(U_1)_\tau$ are
bounded uniformly in $\eps,\eta$ and time.
\end{lemma}
\begin{proof}
We use a one-dimensional modulus estimate. Suppose $w$ on
each complete trajectory is smooth, uniformly bounded and satisfies
\[
 w_\tau=a w_{\xi\xi}+j,\qquad
 a_0\le a\le a_1,\qquad |j|\le C(1+|w_\xi|^2).
\]
We compare $w(\xi)-w(\zeta)$ with
$\Omega(|\xi-\zeta|)$, where $\Omega(l)=K^{-1}\log(1+L l)$.
Choose $K$ large, then $L$ so large that $\Omega'\ge1$ whenever
$\Omega\le 2\|w\|_\infty$. 
At a positive maximum of the difference minus the modulus, the two
first derivatives have magnitude $\Omega'$ and the second derivatives
are respectively at most $\Omega''$ and at least $-\Omega''$.
Taking the maximum over the compact invariant set yields
\[
 0\le 2a_0\Omega''+2C(1+(\Omega')^2)<0,
 \qquad \Omega''=-K(\Omega')^2 .
\]
On the line one subtracts
$\sigma(\sqrt{1+\xi^2}+\sqrt{1+\zeta^2})$ before taking the maximum.
This adds errors $O(\sigma)(1+\Omega')$ to the inequality, and
$\sigma\downarrow0$ is permissible. Thus $|w_\xi|\le L/K$.

Equation \eqref{eq:W} in nondivergence form satisfies these bounds.
After $j_0$ spatial differentiations, provided all derivatives through
order $j_0$ are bounded, the highest term for $w=\p_\xi^{j_0} U_1$ is
$(U_1+Br)^{-2}w_{\xi\xi}$ and the remaining terms have the indicated
bound in $w_\xi$. This uses only the spatial derivatives of the
coefficients in \eqref{eq:W}. With the penalty, maxima require only continuity on compact
spatial intervals, which follows from smoothing at fixed parameters. Induction proves the result. For the
last assertion use \eqref{eq:W} again.
\end{proof}
A related estimate for a linear equation will be useful. For
$h_\tau=a h_{\xi\xi}+b h_\xi+c h+f$ with $a\ge a_*>0$ and
uniformly bounded coefficients with all fixed spatial derivatives,
let $R_k=\exp(-4\sqrt{1+(\xi-k)^2})$. On the preceding unit
interval $J$,
\begin{equation}\label{eq:cell}
 \|h(\sup J)\|_{H^m(k-1,k+1)}\le C_m
 \sup_{J}\big(\|R_k h\|_2+\|R_k f\|_{H^m}\big).
\end{equation}
Indeed the equation for $v=R_k h$ has coefficients of the same
class, uniformly in $k$. Integration by parts gives
\[
 \frac{\dd}{\dd\tau}\|v\|_{H^j}^2+c_0\|v_\xi\|_{H^j}^2
 \le C_j(\|v\|_{H^j}^2+\|R_k f\|_{H^j}^2).
\]
Multiply by $(\tau-\inf J)^j$ and integrate successively for
$j=0,\ldots,m$. Cutoffs, or smooth approximation in the weighted
$L^2$ space, give the same estimate for solutions of at most
exponential growth strictly below the weight. No time derivatives
of the coefficients enter.

We use the following elementary form of the weighted variation
argument of Hairer and Mattingly \cite[Theorem~1.3]{harris}.
Consider positive evolutions $U(t,l)$ on functions on $\R^j$
that preserve constants. Suppose $V\ge1$ tends to infinity,
$UV\le C V$ for intervals of length at most one, and on every
unit interval
\begin{equation}\label{eq:minor}
             UV\le q V+C,\qquad q<1 .
\end{equation}
Suppose the transition measures from each compact set dominate a
common nonzero measure of uniformly positive mass on unit intervals.
For $|\mu|_V=\int V\dd|\mu|$ the conclusion is
\begin{equation}\label{eq:harris}
 |U(t,l)^*\mu|_V\le C' e^{-\gamma(t-l)}|\mu|_V,\qquad
                  \mu(\R^j)=0 .
\end{equation}
Indeed $|U^*\mu|_1\le|\mu|_1$ and
$|U^*\mu|_V\le q|\mu|_V+C|\mu|_1$ on one unit. Choose
$K>2C/(1-q)+2$. If $|\mu|_V>K|\mu|_1$, the second norm
decreases by a fixed fraction. Otherwise each sign has at least
$|\mu|_1/4$ on $\{V\le4K\}$, giving a fixed fractional decrease
in $|\mu|_1$ by the common measure. Thus $|\mu|_1+\lambda|\mu|_V$
contracts strictly for sufficiently small $\lambda>0$ in both cases.

In the applications the local part is a uniformly elliptic diffusion
with bounded drift and potential and bounded first spatial derivatives
of the leading coefficient. After rewriting in divergence form we have bounded measurable
coefficients. The lower order coefficients satisfy the integrability
conditions with both exponents infinite. On intervals $0<l\le2$
the fundamental solution has Gaussian bounds,
between $c l^{-j/2}e^{-C|x-z|^2/l}$ and
$C l^{-j/2}e^{-c|x-z|^2/l}$ \cite[Theorems~7 and 10(ii)]{aronsonoriginal},
\cite[(1)--(2), (H.1)--(H.3)]{aronson}.
We add a positive integral operator bounded in the supremum norm
divided by $V$. For our weights with $V(x)/V(z)\le C e^{C|x-z|}$
the integral iteration converges on bounded intervals and dominates
the local kernel. Thus the common measure exists. A generator
inequality $L(t)V\le-cV+C$ with $L(t)1=0$ gives
\eqref{eq:minor} by comparison, using
$e^{-c(t-l)}V+(C/c)(1-e^{-c(t-l)})$.

\subsection{Complete trajectories near the middle intersection}
We now resolve the remaining possibility in
Section~\ref{sec:passages}. The field follows a repelling branch.
Its boundedness in the future controls the speed of the observation,
while contraction from the past controls the spatial oscillation.

\begin{lemma}\label{lem:middlefixed}
For $S<s_0$ any sequence of the middle sets specified at the
beginning of this section eventually consists only of the
equilibrium near $(0,s_0)$.
\end{lemma}

\begin{proof}
We first establish the drift bounds, then estimate the observation
velocity and finally use \eqref{eq:harris}.

\step{1}{Drift and spatial bounds}
By \eqref{eq:sep}, $B(z)\ge c$ and $c\le p(t,z)\le C$, using
Section~\ref{sub:centre} for the last inequality when $d=0$.
Let $\zeta=E-E_m(s)$ and $\mathcal F(s)=7E_m(s)$ near $s_0$.
Then for some $a(t)\ge c>0$,
\begin{equation}\label{eq:repel}
 \dot\zeta=\frac{a(t)}{\eta}\zeta-E_m'(s)\dot s,\qquad
 \|\zeta\|_\infty\le C\eta\|\dot s\|_\infty .
\end{equation}
The estimate follows by integration from the future.
Here and below suprema include all complete
trajectories of the set. Writing
$\mathcal F(s)=l(s)(s-s_0)$ with $l\ge c>0$ gives
\[
 \dot s=B(z)l(s)(s-s_0)+2\eps p(t,z)+O(|\zeta|).
\]
Integrating from the future once more yields
$\|s-s_0\|_\infty\le C(\eps+\|\zeta\|_\infty)$, whence
$\|\dot s\|_\infty\le C\eps$ by absorption.
Now $2\eps p(t,z)+O(|\zeta|)\ge c\eps$. The same integral
gives $s-s_0\le-c'\eps$ and hence
$c_2\eps\le -F\le C_2\eps$.
The lower bound $v\ge c_3/B$ follows directly by sliding
$\gamma/(L-y^2)$ from large $L>1$ down to one.
It is a strict subsolution for $2/\gamma>C_2$ by
\eqref{eq:inverse}. At fixed parameters $v$ has a positive
minimum on the set and tends uniformly to infinity at $1$.
Thus \eqref{eq:both} and \lem{lem:spatial} hold on these sets.

\step{2}{A relative velocity estimate}
Use $\tau=\eps t$, $\xi=\operatorname{arctanh}y$ and
$P(\tau,\xi)=p/B$ on the full line by even reflection.
Let $\xi_z=\operatorname{arctanh}z$, $c_e=k(s_e)/2$ and put
\[
 q=\frac{s_\tau}{B(z)}=\frac{F}{\eps}+2P(\tau,\xi_z),
 \qquad D=\sup_{\tau,\xi}\frac{|P(\tau,\xi)-c_e|}{\cosh\xi}.
\]
The supremum also ranges over the trajectories. From
$\mathcal F(s_e)=-2\eps c_e$ and \eqref{eq:repel},
\begin{equation}\label{eq:qvelocity}
 q=l_e(s)\frac{s-s_e}{\eps}+2(P(\tau,\xi_z)-c_e)
                            +O(\eta\|q\|_\infty),
\end{equation}
where $l_e$ is the divided difference of $\mathcal F$ at $s,s_e$,
uniformly positive with bounded derivative.
Integrating the equation for $s-s_e$ from the future with
coefficient $B(z)l_e(s)/\eps$ gives
\begin{equation}\label{eq:scontrol}
 \|s-s_e\|_\infty/\eps+\|q\|_\infty\le C D
\end{equation}
after absorbing the term with $\eta$.

By \eqref{eq:inverse} the equation for $P$ is
\begin{equation}\label{eq:consen}
 P_\tau=P^2\big[P_{\xi\xi}-2yP_\xi+
            2B(P(\tau,\xi_z)-P)-B q\big].
\end{equation}
On fixed compact $\xi$ intervals $P-c_e$ has $C^2$ norm bounded
by $C D$, and $|P_\tau|\le C D$ there. To justify the first estimate,
regard $P^2$ as a given uniformly elliptic coefficient with bounded
spatial derivatives. Multiply the equation for $P-c_e$ by
$e^{-4\sqrt{1+\xi^2}}$. The new unknown is bounded in $L^2$ by
$C D$. The source containing $P(\tau,\xi_z)-c_e$ and $q$ has
$H^3$ norm at most $C D$ by \eqref{eq:scontrol} and the compact
range of $\xi_z$. Applying the energy estimates of
\eqref{eq:cell} on the preceding time unit gives an $H^3$ bound
$C D$ at its end. This proves the local estimates by embedding
and \eqref{eq:consen}. Also
$X_\tau=y(q-2P(\tau,\xi_z))-p_y$ is $O(D)$ on compact intervals
by cancellation of the terms from $c_e$. Differentiation of
$X(t,z)=|d|$ therefore gives $|(\xi_z)_\tau|\le C D$.

Put $H=2(P(\tau,\xi_z)-c_e)/l_e(s)$, so $|H_\tau|\le C D$.
By \eqref{eq:qvelocity}, $s-s_e+\eps H$ has derivative equal to
$B(z)l_e(s)/\eps$ times itself plus $O((\eps+\eta)D)$.
Integration from the future and substitution into
\eqref{eq:qvelocity} improve \eqref{eq:scontrol} to
\begin{equation}\label{eq:qsmallfixed}
 \|q\|_\infty\le C(\eps+\eta)D .
\end{equation}

\step{3}{Spatial oscillation}
Consider the linear evolution obtained by fixing the coefficients
$P^2,\xi_z$ in \eqref{eq:consen}, dropping $-B q$ and replacing
$P$ inside the brackets by an unknown function. It is positive and
preserves constants. Indeed its local part with potential $-2BP^2$
is positive and the other term $2BP^2 h(\tau,\xi_z)$ gives a positive
integral iteration on each bounded time interval. Evaluation at
$\xi_z$ is bounded on the space with supremum norm divided by
$V=\cosh\xi$, since $\xi_z$ stays in a fixed compact set.
The generator applied to $V$ is
\[
 P^2\big[-V+2B V(\xi_z)\big]\le-c_4 V+C_4 .
\]
Thus \eqref{eq:harris} applies with $j=1$.
Apply the resulting exponential bound to a difference of point
masses at $\xi$ and $0$. Variation of constants in \eqref{eq:consen}
from the infinite past gives
\begin{equation}\label{eq:oscP}
 |P(\tau,\xi)-P(\tau,0)|\le C\|q\|_\infty\cosh\xi .
\end{equation}
Indeed the homogeneous contribution vanishes by boundedness of $P$
and the remaining source has supremum at most $C\|q\|_\infty$.

For the logistic front with $P$ constant equal to $P(\tau,0)$,
denote the observation by $s_L$. The identity
$s-S=2\int_0^1(X(y)-|d|)_+\dd y$ and \eqref{eq:oscP} give
\[
 |s-s_L|\le
 2\int_0^1(1-y)\left|v-\frac1{B P(\tau,0)}\right|\dd y
 \le C\|q\|_\infty ,
\]
since $\int_0^1(1-y)B^{-3/2}\dd y<\infty$.
The observation as a function of $P(\tau,0)$ has derivative
strictly negative and bounded away from zero on its compact
range by \eqref{eq:steady} with $k=2P(\tau,0)$.
Thus $|P(\tau,0)-c_e|\le C(\|q\|_\infty+\|s-s_e\|_\infty)$.
Combining \eqref{eq:scontrol}, \eqref{eq:qsmallfixed} and
\eqref{eq:oscP} yields $D\le C(\eps+\eta)D$. This implies
$D=0$, and then $s=s_e$ and $E=E_e$ by \eqref{eq:repel}.
\end{proof}
It follows that for $S\ge\slo$ every solution converges to
an equilibrium. When $S<\slo$, every limit set other than the
equilibrium contains a complete alternating trajectory. It remains
to identify that trajectory and prove attraction.

%% file: manuscript/limits.tex
\section{The evolution over many passages}\label{sec:limits}
Assume henceforth $S<\slo$. The duration of one circuit in
diffusion time $\tau=\eps t$ is of order $\eps$. A periodic
solution with a growing number of circuits could therefore
have a nonstationary limit on this time scale. We derive the
equation for such limits and its linearization. The time spent
at each observation depends on the shape when $d\ne0$.

\subsection{A primitive of the inverse profile}
For a complete alternating trajectory put $P=p/B$ and use
$\xi=\operatorname{arctanh}y$ as in Section~\ref{sec:bounds}.
Define
\begin{equation}\label{eq:potential}
 W(t,y)=\frac2{B(y)}\int_y^1 X(t,u)\dd u,\qquad
 M_1=W-r,\qquad \mathcal L_0=\p_{\xi\xi}-2y\p_\xi .
\end{equation}
We use $y$ or $\xi$ as the argument, indicating evaluations at a
density level by $y$. From $(BW)_y=-2X$ we have in time $\tau=\eps t$
\begin{equation}\label{eq:potdyn}
 M_1(0)=0,\qquad u=M_1-\frac{\mathcal L_0 M_1}{2B},\qquad
 (M_1)_\tau=2\big(P(t,y)-P(t,0)\big).
\end{equation}
Here $M_1(0)$ is a spatial value. In fact $W_t=F+2\eps P$
by \eqref{eq:inverse}. The identity follows also by subtracting
the integral from zero to $y$ from $r/2$, so no derivative at the
infinite end is required. We have $|M_1|\le C(1+|\xi|)$ by
\eqref{eq:both}. All fixed spatial derivatives on compact intervals
are bounded and the time derivative in \eqref{eq:potdyn} has
bounded spatial derivatives, by \lem{lem:spatial}.

For a frozen $M_1$ let $r_s^0=r(u,s)$ and $z_s$ be the crossing
of $X(y)=\int_0^y(u+r_s^0)$ with $|d|$.
Use a prime on $r_s^0$ for differentiation in $s$.
Introduce the frozen values
\begin{equation}\label{eq:potentialobs}
 \begin{split}
 s-S&=\max_{0\le y<1}\{B(y)(M_1(y)+r_s^0)-2(1-y)|d|\},\\
 (r_s^0)'&=1/B(z_s),\qquad
 P_s(y)=\frac1{B(y)(u(y)+r_s^0)} .
 \end{split}
\end{equation}
The maximum represents $2\int_{z_s}^1(X-|d|)$ and is attained
uniquely at $z_s$. For $d=0$ we have $z_s=0$ and $r_s^0=s$.
For every $s\in[\slo,\shi]$, $u+r_s^0\asymp1/B$ by the
lower bound on $v_l$ in Section~\ref{sec:bounds} and the
monotonicity of $r_s^0$. Also $\xi_s=\operatorname{arctanh}z_s$
stays in a compact set. These estimates persist for limits and
linear interpolations of two potentials. Indeed $u$ depends
linearly on $M_1$, $r_s^0$ is concave in $u$ by the construction
of \prop{prop:exist}, and its upper bound follows from
$u\ge-C$ and the observation constraint. The moment passes
to limits by domination. All these bounds hold on a fixed small
extension of the observation interval.

Figure~\ref{fig:observation} illustrates the motion of $z_s$.
For example, let $\sigma=\slo/(2\log 10)$, $d=-\sigma\log 3$,
$X_{\rm l}(y)=\sigma\operatorname{arctanh}y$. Then
\eqref{eq:observe} gives $z_{\rm l}=4/5$ and observation
$4|d|+2\sigma\log(10/9)=\slo$. The profile
$X_s(y)=X_{\rm l}(y)+|d|y$ has the same $u$ and $z_s=1/2$.
Its observation lies in $(\slo,\shi)$ since the increase is
at most $|d|<\Delta s$. On a slow arc one must therefore
allow the observation speed $B(z_s)F(E_i(s))$ to vary even
at fixed shape.

\input{figures/observation}

Write $j(s)=(r_s^0)'$ and put
\begin{equation}\label{eq:averagedpotential}
 \begin{split}
 \mathcal T(M_1)&=\int_{\slo}^{\shi} w(s)(r_s^0)'\dd s,\qquad
 \overline P(M_1,y)
       =\frac1{\mathcal T(M_1)}\int_{\slo}^{\shi}w(s)(r_s^0)' P_s(y)\dd s .
 \end{split}
\end{equation}
The factor $(r_s^0)'$ accounts for displacement of the observation
point. In the next statement $\overline P(M_1,0)$ is subtracted
as a spatial constant.

\begin{lemma}\label{lem:averagedlimit}
For any sequence $\eps,\eta\to0$ on the complete alternating
trajectories, each sequence of time translates in $\tau$ has
a subsequence with $M_1$ converging locally uniformly in time
and space with every fixed spatial derivative to a complete
solution of
\begin{equation}\label{eq:avlim}
 \p_\tau M_1=2\big(\overline P(M_1,\cdot)-\overline P(M_1,0)\big).
\end{equation}
\end{lemma}
\begin{proof}
Compactness follows from \eqref{eq:potdyn}. On each turn, which
lasts $O(\eps)$ in $\tau$, replacing $M_1$ by its entry value
costs $O(\eps)$ on fixed spatial compact sets with all fixed
spatial derivatives. This also holds in the determination of
$r_s^0,z_s$ by \eqref{eq:potentialobs}. Indeed the crossing stays
in a compact interval with $X_y\ge c$, and the derivative of the
maximum in the shift stays positive. Therefore at observation $s$
the actual $P$ differs by $O(\eps)$ locally from $P_s$ for this
frozen shape.
Up to $a_i$, $\dot s$ has a fixed sign and is bounded in
magnitude above and away from zero by \eqref{eq:both} and
\eqref{eq:sep}. By \eqref{eq:badtime} it differs from
$B(z_s)F(E_i(s))$ by $o(1)$ in time integral of absolute value.
The remaining jump lasts $O(\eta)$.
Changing variables on these arcs gives the physical
turn length $\mathcal T(M_1)+o(1)$ and the integral of $P$ over it equal
to $\mathcal T(M_1)\overline P(M_1,\cdot)+o(1)$ locally in space. All
errors are uniform over turns. Integrate \eqref{eq:potdyn} in
$\tau$ on a bounded interval, using these estimates on each
whole turn. The two possible incomplete turns cost $O(\eps)$.
Since the frozen averages depend continuously on the shape in
the local topology just used, the sums converge to the integral
of the right side of \eqref{eq:avlim}.
\end{proof}
At least one stationary limit exists. Take the solutions of
\prop{prop:exist}. Their periods in $\tau$ tend to zero and
$(M_1)_\tau$ is bounded. In any stationary limit
$\overline P(y)=c$ is a positive spatial constant.

\subsection{Linearization at fixed observation}
In \eqref{eq:averagedpotential} both the integrand and the
probability measure vary. Denote the endpoint levels $\slo,\shi$
by subscripts $l,h$ and set
\begin{equation}\label{eq:averagenotation}
 \begin{gathered}
 T=\mathcal T(M_1),\qquad
 \mathbb E f=\frac1T\int_{\slo}^{\shi} w j f\dd s,\qquad
 q_s=B P_s,\qquad A_1=\mathbb E P_s^2,\qquad a=\mathbb E q_s^2,\\
 \dd\omega_1=w(\slo)\delta_{\slo}-w(\shi)\delta_{\shi}
                          +w'(s)\dd s .
 \end{gathered}
\end{equation}
Here and in the next two sections $T$ refers to the frozen travel
time. The function $w$ is absolutely continuous, with at most
inverse square root singularities in its derivative at the folds.

First vary $u$ by a smooth $g$ with zero $\omega$ moment
and bounded $Bg$. Write $h$ for the variation of $M_1$ and
$h_s=h(z_s)$. Then
\begin{equation}\label{eq:Kg}
 h(z)=\int_0^1 K_z(x)g(x)\dd x,\qquad
 K_z(x)=\frac{2\min(1-z,1-x)}{B(z)} .
\end{equation}
Each $K_z$ has integral one and $h(0)=0$ by the moment.
Differentiating at the maximum in \eqref{eq:potentialobs} gives
$\delta r_s^0=-h_s$. Consequently
\[
 \delta P_s=\tfrac12 P_s^2\mathcal L_0 h
                   -B P_s^2(h-h_s),\qquad
 \p_s P_s=-B P_s^2(r_s^0)'.
\]
In $\delta\overline P$ the two terms besides the local differential
term therefore have sum
\[
 \frac1{T}\int_{\slo}^{\shi}
   w(s)\p_s\big[(P_s-\overline P)(h-h_s)\big]\dd s .
\]
Integrating by parts we obtain, for $\mathcal B_{M_1}=2D\overline P(M_1)$,
\begin{equation}\label{eq:resetdisplaced}
 \begin{split}
 \mathcal B_{M_1}h={}&A_1\mathcal L_0h+
  \frac2{T}\bigg[
    w(\slo)(P_l-\overline P)(h_l-h)\\
 &\quad +w(\shi)(\overline P-P_h)(h_h-h)
    +\int_{\slo}^{\shi} w'(s)(P_s-\overline P)(h_s-h)\dd s
    \bigg].
 \end{split}
\end{equation}
Formula \eqref{eq:resetdisplaced} also defines the linear
expression for smooth $h$ obtained from \eqref{eq:Kg} whenever
$\omega g$ is integrable. Only the evaluations on a compact
subinterval enter the nonlocal terms. We use this extension for
variations with faster growth at $1$. The normalized linear
equation is
\begin{equation}\label{eq:pastdis}
 h_\tau=\mathcal B_{M_1}h-(\mathcal B_{M_1}h)(0),\qquad h(\tau,0)=0 .
\end{equation}
We need the following two assertions about limiting solutions.
\begin{proposition}\label{prop:limits}
For fixed $d$ with $S<\slo$, all limits in
\lem{lem:averagedlimit} coincide and are stationary. At this
stationary shape the only smooth even solution of
\eqref{eq:pastdis} on $-\infty<\tau\le0$ of the form
\eqref{eq:Kg}, with
\begin{equation}\label{eq:gclass}
        \int_0^1\omega g\dd y=0,\qquad |g(\tau,y)|\le C B(y)^{-5/4},
\end{equation}
is zero.
\end{proposition}
The first assertion will control differences without rescaling.
The second excludes differences small enough to disappear in
that limit. Sections~\ref{sec:comparison} and~\ref{sec:entropy}
prove the proposition on complementary mass ranges.

%% file: figures/observation.tex
\begin{figure}
\centering
% Parametric curves, q = arctanh(y)/log(3).
% The two abscissas are q and q+y, with y=(1-9^(-q))/(1+9^(-q)).
\begin{tikzpicture}[x=35mm,y=42mm,>=Stealth,
   guide/.style={black!60,densely dotted,line width=.55pt},
   declare function={level(\q)=(1-exp(-ln(9)*\q))/(1+exp(-ln(9)*\q));}]
 \draw[->] (0,0) -- (3.14,0) node[right] {$X/|d|$};
 \draw[->] (0,0) -- (0,1.105) node[above] {$y$};
 \draw[guide] (0,1) node[left,black] {$1$} -- (2.98,1);
 \draw[guide] (0,.8) node[left,black] {$z_{\rm l}$} -- (1,.8);
 \draw[guide] (0,.5) node[left,black] {$z_s$} -- (1,.5);
 \draw[black!55,line width=.55pt] (1,0) -- (1,1);
 \foreach \i in {1,2,3} {\draw (\i,0) -- +(0,-.022) node[below] {$\i$};}
 \begin{scope}
  \clip (0,0) rectangle (3,1);
  \draw[slowarc,line width=1.2pt,line cap=round]
   plot[domain=0:3,samples=121,variable=\q] (\q,{level(\q)});
  \draw[layer,line width=1.2pt,dash pattern=on 4pt off 2.5pt]
   plot[domain=0:2.1,samples=106,variable=\q] ({\q+level(\q)},{level(\q)});
 \end{scope}
 \node[slowarc] at (.414,.674) {$X_{\rm l}$};
 \node[layer] at (1.68,.556) {$X_s$};
 \fill (1,.8) circle[radius=1.9pt] (1,.5) circle[radius=1.9pt];
 \draw[-{Stealth[length=2.2mm,width=1.65mm]},line width=.8pt] (1,.772) -- (1,.56);
\end{tikzpicture}
\caption{A frozen shape. Adding $|d|y$ to the solid inverse profile
moves the crossing of $X=|d|$ from $z_{\rm l}=4/5$ to $z_s=1/2$.}
\label{fig:observation}
\end{figure}

%% file: manuscript/comparison.tex
\section{Comparison when the observation stays away from its minimum}
\label{sec:comparison}
Set $\delta=(\slo-S)/\Delta s$. In this section we prove
\prop{prop:limits} for $\delta\ge5/3$. We compare each complete
limit with a stationary one by studying distances between the
positions of density levels. The comparison depends on how much
the relative speeds of the two branches vary. We first record
the scalar estimates needed here and for $0<\delta\le5/3$.

\subsection{The speed on the cubic}\label{sub:avcubic}
Write $t=(s-\slo)/\Delta s$, $\widehat w(t)=w(s)$,
$w_l=\widehat w(0)$ and $w_h=\widehat w(1)$.
Put $a_0=0.06\sqrt{10}$ and let $q(t)\in[1,2]$ solve
$4t=q(t)^3-3q(t)+2$. Then
\[
 \widehat w(t)=\frac{\sqrt{10}}7
 \left(\frac1{q(t)+a_0}+\frac1{q(1-t)-a_0}\right).
\]
This is strictly convex since $q$ is increasing and concave.
Its minimum is at $t_*\in(0.387,0.388)$, and
$m_w=\widehat w(t_*)>0.525$, $0.629<w_l<0.630$, $0.763<w_h<0.764$. For the minimum, substitution brackets each of the following
values to within $10^{-6}$,
\[
 \begin{array}{c|rrrr}
 t&0.387&0.388&0.613&0.612\\
 q(t)&1.651136&1.651907&1.802969&1.802376
 \end{array}
\]
The formula $q'=4/(3(q^2-1))$ gives opposite signs of
$\widehat w'$ at the first two points. Bounding each denominator
from above on the resulting interval gives the stated lower bound.
Let $n_\pm=(\widehat w')_\pm$, $V_\pm=\int_0^1 n_\pm$ and
$p_\pm=n_\pm/m_w$. Since $m_w=w_l-V_-=w_h-V_+$,
\begin{equation}\label{eq:splitW}
 \widehat w(t)/m_w=1+\int_t^1 p_-(v)\dd v+\int_0^t p_+(v)\dd v .
\end{equation}
We use
\begin{equation}\label{eq:Wmom}
 \int_0^1 p_-\dd t\le0.20,\qquad
 \int_0^1 t p_-(t)\dd t\le0.014,\qquad
 \int_0^1(1-t)p_+(t)\dd t\le0.046 .
\end{equation}
By integration by parts the last two integrals in \eqref{eq:Wmom}
times $m_w$ equal the integrals of $\widehat w-m_w$ to the left and
right of $t_*$. They are bounded respectively by
\[
 \int_0^{0.388}(\widehat w-0.525)\dd t<0.0069,\qquad
 \int_{0.387}^1(\widehat w-0.525)\dd t<0.023 .
\]
Indeed on $[\alpha,\beta]$ the integral of $\widehat w$ equals
\[
 [J_{a_0}]_{q(\alpha)}^{q(\beta)}
 +[J_{-a_0}]_{q(1-\beta)}^{q(1-\alpha)},\qquad
 J_a(x)=\frac{3\sqrt{10}}{28}
       \left(\frac{x^2}2-a x+(a^2-1)\log(x+a)\right).
\]
It suffices to use $3.1622776<\sqrt{10}<3.1622777$ and
the first ten terms of $2\sum_{j\ge0} r^{2j+1}/(2j+1)$ for
$\log v$, $r=(v-1)/(v+1)$, with absolute error at most
$2|r|^{21}/(21(1-r^2))$. These bounds give all three integral
tests.
For later use, the unnormalized estimates with one extra
logarithmic moment are
\begin{equation}\label{eq:dissspeed}
 \begin{gathered}
 w_l\ge0.629,\quad w_h\ge0.763,\quad m_w\ge0.525,\quad
 V_-\le0.105,\quad V_+\le0.239,\\
 n_+(t)=0\quad(0<t<0.387),\qquad
 \int_0^1 (1-t)n_+(t)\dd t\le0.023,\\
 \int_0^1 \tfrac12\operatorname{arsinh}(0.90/t)n_-(t)\dd t
 \le0.255 .
 \end{gathered}
\end{equation}
For the last integral, on $0<t\le t_*<0.388$ its
weight is bounded by $\frac12\log(2/t)$. In the formula for
$\widehat w$ above use
$q(t)-1\le 2\sqrt{t/3}$ and the tangent at zero of the convex
second summand. We obtain
\[
 \widehat w(0)-\widehat w(t)
 \le 0.38\frac{0.972\sqrt t}{1+0.972\sqrt t}-0.061t .
\]
Indeed $\sqrt{10}/(7(1+a_0))<0.38$,
$2/(\sqrt 3(1+a_0))<0.972$ and the second summand has
derivative $4\sqrt{10}/(63(2-a_0)^2)>0.061$ at zero,
including the common factor. Integration by parts gives
\begin{align*}
 \int_0^1 \tfrac12\log(2/t)n_-(t)\dd t
 &=\tfrac12 V_-\log(2/t_*)+
   \tfrac12\int_0^{t_*}\frac{\widehat w(0)-\widehat w(t)}t\dd t\\
 &\le\frac{0.105}2\log(2/0.387)+0.38\log(1+0.972\cdot0.623)\\
 &\quad -0.061\cdot0.388/2<0.255 .
\end{align*}
Here we used $\sqrt{0.388}<0.623$ and integrated the positive
majorant of $(\widehat w(0)-\widehat w(t))/t$ up to $0.388$.
The logarithms can be bounded by the same series as for
\eqref{eq:Wmom}, using twenty terms.

\subsection{The evolution of inverse positions}
To compare trajectories after subtracting the common shift,
write
\begin{equation}\label{eq:Kpos}
 K(y)=\frac1y\int_0^y u(x)\dd x,\qquad
 M_1(y)=\frac2{B(y)}\int_y^1 x K(x)\dd x .
\end{equation}
We use the smooth even extension at zero. Corresponding
variations are denoted by $k,h$, so that
$k=h-h_\xi/(2y)$.
Since $X_y=u+r_s^0>0$ and $\p_s X(y)=yj(s)$ for the
frozen inverse, $z_s$ and $j(s)$ are nonincreasing.
Since $u=(yK)_y$, differentiation of $B M_1$ in \eqref{eq:avlim}
gives
\begin{equation}\label{eq:Kvel}
 K_\tau=-\frac1y\p_y(B\overline P)-2\overline P(0)
       =a\frac{u_y}y-2\overline P(0).
\end{equation}
To linearize, use $\delta r_s^0=-h_s$ and integrate by parts
as in \eqref{eq:resetdisplaced}. This gives
\[
 \delta a=-2\left(\frac1T\int_{\slo}^{\shi} w j q_s^3\dd s\right)
                       (k+y k_y)
        +\frac1T\int(q_s^2-a) h_s\dd\omega_1 .
\]
The coefficient of $k+y k_y$ times $u_y$ equals $a_y$.
Also $\int(q_s^2-a)\dd\omega_1=2\int w j q_s^3\dd s$.
Thus the derivative of \eqref{eq:Kvel}, up to addition of a
spatial constant, is
\begin{equation}\label{eq:KG}
 \begin{split}
 k_\tau&=\mathcal G k,\qquad
 h_s=2j(s)\int_{z_s}^1 x k(x)\dd x ,\\
 \mathcal G k
 &=\frac1{y^2}\p_y(y^2 a k_y)
     +\frac{u_y}{y T}\int(q_s^2-a)(h_s-k)\dd\omega_1 .
 \end{split}
\end{equation}
For \eqref{eq:pastdis} the same formula follows by applying
$h\mapsto h-h_\xi/(2y)$ directly to \eqref{eq:resetdisplaced}.
We will also use a finite comparison which avoids controlling
the observation motion on the entire segment between two shapes.

\subsection{Comparison with a stationary shape}
We prove the two assertions of \prop{prop:limits} in the range
$\delta\ge5/3$, which includes $S=0$. First suppose $d\ne0$.
We use a star for the stationary limit obtained after
\lem{lem:averagedlimit}. The next estimates concern this profile
alone. Then we compare the two averages at each $y$ and derive
a positive evolution modulo constants. We finish with the
linear equation and the case $d=0$.

\step{1}{Observation levels on the stationary profile}
Denote the shifts of the starred profile by $r_s^*$, and put
\[
 D=r_h^*-r_l^*,\qquad v_*=u_*+r_l^*,\qquad
 x(t)=(r_{\slo+t\Delta s}^*-r_l^*)/D .
\]
Here $t\in[0,1]$ is the normalized observation, and $x$ denotes
a normalized shift. In particular $x(t)$ is increasing and concave,
with $x(0)=0$, $x(1)=1$. Write $z(x)$ for the crossing at shift
$r_l^*+Dx$ and $g(x)=B(z(x))$. We use this notation also for
$x>1$. Put $Z=z(0)$, $c=\overline P_*$. The probability measure
of shifts has density proportional to $\widehat w(t(x))$ in $\dd x$ on
$[0,1]$, by \eqref{eq:averagedpotential}. Denote expectation
against it by $\mathbb E_*$. Thus
\begin{equation}\label{eq:starbounds}
 \mathbb E_*(v_*+Dx)^{-1}=cB,\qquad
 (cB)^{-1}-D\le v_*\le (cB)^{-1}.
\end{equation}
Using the upper bound on $v_*$ at the lower observation $Z$ gives
$\slo-S\le(2/c)\log(2/(1+Z))$. Since $D\le\Delta s/B(Z)$,
\begin{equation}\label{eq:starM}
 cD\le\frac{1.2\log(2/(1+Z))}{1-Z^2}
 \le M:=\frac{0.85}{(1+Z)^{3/2}} .
\end{equation}
We used $\log r\le(r-1)/\sqrt r$ for $r\ge1$.
The crossings at the two ends satisfy
$D z(1)=\int_{z(1)}^Z v_*\dd y$, hence
$\operatorname{arctanh} Z-\operatorname{arctanh}z(1)\le cDZ$.
Consequently
\begin{equation}\label{eq:gcontrol}
 \begin{gathered}
 g(1)/g(0)\le H:=e^{2Z^2 M},\qquad
 t\le x(t)\le H t,\\
 0\le\frac{g'(x)}{g(x)}
 =\frac{2D z(x)^2}{g(x)(v_*(z(x))+Dx)}
 \le\Lambda:=\frac{2Z^2 M}{1-M}\qquad(x\ge0).
 \end{gathered}
\end{equation}
For the bound on $x(t)$ use $x'(t)=\Delta s/(Dg(x(t)))$
and $\int_0^1 x'(t)\dd t=1$.

\step{2}{The centred square of the pressure}
By \eqref{eq:splitW}, \eqref{eq:Wmom} and $x'\le H$,
$\int_0^1 \widehat w(t(x))\dd x\le m_w J$ with $J=1+0.06 H$.
Thus the density defining $\mathbb E_*$ is at least $1/J$.
Fix $y$ and set $\gamma=D/v_*(y)>0$. By \eqref{eq:starbounds},
$\log(1+\gamma)\le J cD B(y)\le JM$.
We rescale the function $(v_*(y)+Dx)^{-2}$ affinely to have
values $1,0$ at the ends. Put
\[
 f(x)=\frac{(1+\gamma x)^{-2}-(1+\gamma)^{-2}}
              {1-(1+\gamma)^{-2}},\qquad
 A=\mathbb E_* f,\quad \phi=f-A .
\]
The sign of $\phi$ is that of $(v_*(y)+Dx)^{-2}-a_*(y)$
on $x>-1/\gamma$. Since $\int_0^1 f\dd x=1/(2+\gamma)$,
$P_\phi:=(1-A)/A\le J(1+e^{JM})-1$. We will use
\begin{equation}\label{eq:Wconstants}
 P_\phi<2.8,\qquad H P_\phi<3.2,\qquad e^\Lambda P_\phi<4.2,\qquad
 \Lambda e^\Lambda<2.1 .
\end{equation}
Here are details of the elementary bounds. Both $H$ and $\Lambda$
increase with $Z$. For the latter, $4(1+Z)(1-M)>3Z$ suffices.
On the five intervals with endpoints $0,1/4,1/2,3/4,9/10,1$,
use $M$ at the left end and $H,\Lambda$ at the right end.
Upper bounds in that order are
\[
 \begin{array}{c|ccccc}
 M &0.850&0.609&0.463&0.368&0.325\\
 H &1.080&1.261&1.512&1.692&1.825\\
 \Lambda &0.195&0.431&0.653&0.779&0.860
 \end{array}
\]
which give \eqref{eq:Wconstants} by substitution. For
$0\le r\le1$, the exponential through degree ten has error
at most $2/11!$.

\step{3}{Two extremal translations}
Let $K$ come from any complete limit, $k=K-K_*$ and
$h=M_1-M_{1,*}$. Take $y_b<1$ above all crossings on the
segments between these two shapes, uniformly in diffusion
time. Denote by $m_-,m_+$ the minimum and maximum of
\begin{equation}\label{eq:rangeK}
 \{k(y):0\le y\le y_b\}\ \cup\ \{h(y_b)\}.
\end{equation}
These bound $h(y)$ on $[0,y_b]$ by \eqref{eq:Kpos}. At each
time let $r_s$ be the shifts for $K$ and define
\[
 x_\pm(t)=\frac{r_{\slo+t\Delta s}+m_\pm-r_l^*}{D}.
\]
Since the variation of $r_s$ along the segment is $-h(z_s)$,
we have $x_-(t)\le x(t)\le x_+(t)$.

For $m=m_\pm$ define the observation at normalized shift $q$ by
\[
 \Sigma_m(q)=S+2\int_0^1
 \big[y(K(y)+r_l^*+Dq-m)-|d|\big]_+\dd y .
\]
Write $\Sigma_*$ for the version with $K_*$ and $m=0$.
Thus $\Sigma_{m_\pm}(x_\pm(t))=\Sigma_*(x(t))=\slo+t\Delta s$.
On $q\ge0$, $\Sigma_*'=Dg$. At $y=z(q)\le Z$ we have
$k(y)\le m_+$, so the crossing for $\Sigma_{m_+}$ lies at
or to the right of $z(q)$. Indeed the function of $y$ before
subtracting $|d|$ is convex, starts at zero and tends to infinity.
Hence $\Sigma_{m_+}'\le\Sigma_*'$. In the other order
$\Sigma_{m_-}'\ge\Sigma_*'$. These comparisons apply throughout
$q\ge0$, including shifts beyond the observed interval.

First write $x_+(t)=x(t)+d_t$, $d_1=b_1\ge0$.
Evaluating the nondecreasing $\Sigma_*-\Sigma_{m_+}$ at
$x_+(t)$ and $1+b_1$ gives, with $x=x(t)$,
\[
 \int_x^{x+d_t}g(q)\dd q\le\int_1^{1+b_1}g(q)\dd q,\qquad
 d_t\le b_1 e^{\Lambda(1-x)} .
\]
For the second inequality compare the first $b_1$ units of
the two integrals by \eqref{eq:gcontrol}. The rest, if any,
has integrand at least $g(x+b_1)$ by monotonicity.
In particular
\begin{equation}\label{eq:dplus}
 d_t\le b_1 e^\Lambda,\qquad
 (d_t-b_1)_+\le b_1\Lambda e^\Lambda(1-t).
\end{equation}
For the opposite comparison write $x_-(t)=x(t)-d_t$,
$d_1=b_1\ge0$, and put $e_t=\min(d_t,x(t))$.
If $b_1\le1$, monotonicity of $\Sigma_{m_-}-\Sigma_*$
between $\max(0,x_-(t))$ and $1-b_1$ gives
\[
 \int_{x-e_t}^x g(q)\dd q\le\int_{1-b_1}^1 g(q)\dd q .
\]
When $x_-(t)<0$, use $\Sigma_{m_-}(0)\ge\Sigma_*(x)$.
Thus
\begin{equation}\label{eq:dminus}
 e_t\le H\min(b_1,t),\qquad
 (e_t-b_1)_+\le b_1\Lambda e^\Lambda(1-t).
\end{equation}
Indeed for $e_t>b_1$ subtract the integral over $[x-b_1,x]$
and use $\sup_{[0,1]} g'\le\Lambda e^\Lambda g(0)$ and
$1-x\le1-t$.

\step{4}{The finite difference of averages}
We claim that the average of $\phi$ with density proportional
to $\widehat w(t)\dd x_+(t)$ at $x_+(t)$ is nonpositive, and the average
at $x_-(t)$ with the corresponding density is nonnegative
whenever $x_-(0)>-1/\gamma$. By \eqref{eq:splitW} and Fubini
the unnormalized integral for $v=x_\pm$, divided by $m_w$, is
\begin{equation}\label{eq:levelintegrals}
 \int_{v(0)}^{v(1)}\phi
 +\int_0^1 p_-(t)\int_{v(0)}^{v(t)}\phi\dd t
 +\int_0^1 p_+(t)\int_{v(t)}^{v(1)}\phi\dd t .
\end{equation}
Here $\int_a^b\phi$ denotes integration in the shift variable.
We compare \eqref{eq:levelintegrals} with its value zero at $v=x$.
Write $x_0$ for the unique zero of $\phi$.

Take $v=x_+$ first. We may suppose $v(0)<x_0$, since otherwise
the sign is immediate. The change of the first integral is at
most $-A b_1$. In each integral weighted by $p_-$ the increase
is at most $(1-A)d_t$. In an integral weighted by $p_+$ the
increase is at most $A(d_t-b_1)_+$. Indeed the change is
$\int_1^{1+b_1}\phi-\int_x^{x+d_t}\phi$. Cancel equal lengths
from the right ends by monotonicity, since $x+d_t\le1+b_1$.
Any remaining part of the first integral is nonpositive. Any
remaining part of the second lies in $[0,1]$ where $\phi\ge-A$.
Thus by
\eqref{eq:dplus} and \eqref{eq:Wconstants} the total adverse
contribution is at most
\[
 A b_1(0.20\cdot4.2+0.046\cdot2.1)< A b_1
\]
when $b_1>0$, and vanishes for $b_1=0$.

For $v=x_-$ we need only treat $v(1)>x_0$. The first
integral increases by at least $I=\int_{1-b_1}^1(-\phi)$.
The decrease in an integral weighted by $p_-$ is at most
$(1-A)e_t$, as the interval gained below zero has positive
integrand. The decrease in one weighted by $p_+$ is at most
$A(e_t-b_1)_+$, by comparing the last $b_1$ units up to $x$
with $[1-b_1,1]$ when $e_t\ge b_1$. If $e_t<b_1$, the removed
interval up to $x$ costs at most the integral of $-\phi$ over
$[1-e_t,1]$, which is at most $I$.
Thus for $b_1>0$ the total adverse contribution divided by
$A b_1$ is at most
\[
 3.2\min(0.20,0.014/b_1)+2.1\cdot0.046
\]
by \eqref{eq:dminus}. On $[x_0,1]$ the function $-\phi$
is concave with endpoint values $0,A$. Also
$1-x_0\ge A>1/4$ since $f$ lies below its chord and $P_\phi<2.8$.
Consequently $I/(A b_1)\ge 1-b_1/(2(1-x_0))$. This is at
least $3/4$ if $b_1\le1/8$ and at least $1/2$ otherwise.
Both bounds exceed the corresponding adverse contribution.
For $b_1=0$ the result follows directly from \eqref{eq:dminus}.

\step{5}{Contraction of the difference}
Let $\mathbb E$ denote averaging for $K$ with the probability
measure $w(s)r_s'\dd s/T$. For each $y$ choose $m(y)$ by
\begin{equation}\label{eq:effective}
 \mathbb E(u_*(y)+r_s+m(y))^{-2}=a_*(y),\qquad
 u_*(y)+r_l+m(y)>0 .
\end{equation}
The left side decreases continuously from infinity to zero,
since $w$ is bounded below in the shift variable. Step 4
gives $m_-\le m(y)\le m_+$, since $m_+$ is always admissible
and an inadmissible $m_-$ already gives the lower bound.
In particular $m(y)$ is a probability average of $k$ on
\eqref{eq:rangeK}, using the tail average for $h(y_b)$.
The measures can be taken measurable in time. For instance
choose the leftmost extremizers on $[0,y_b]$ when possible
and use $h(y_b)$ otherwise, interpolating the two values linearly.
Comparisons of maxima on closed subintervals with rational
endpoints give measurability of these choices.

Set $U_s=u+r_s$, $V_s=u_*+r_s+m(y)$, and put
\[
 C_2=\frac{(u_*)_y}{y}\,\mathbb E
            \frac{U_s+V_s}{U_s^2 V_s^2}.
\]
Both $U_s,V_s$ are comparable to $1/B$. For $V_s$ this
follows from \eqref{eq:effective} on compact sets by the
uniform divergence at its lower endpoint, and at infinity
from the bounded shifts. Subtraction in \eqref{eq:Kvel}
gives, up to a spatial constant,
\begin{equation}\label{eq:Ksecant}
 k_\tau=a(k_{yy}+2k_y/y)-y C_2 k_y+C_2(m(y)-k).
\end{equation}
Here $(u_*)_y/y=2c/a_*$ by stationarity, so $0<C_2\le CB$.
In radial coordinate $\xi$ the leading coefficient is $A_1$
and the first derivative coefficient is
\[
 2(y+B/y)A_1-y C_2/B=-2c/U+O(B)\qquad(\xi\to\infty),
 \qquad U=B(u+r_l).
\]
Indeed $A_1=U^{-2}+O(B)$, $B V_s=c^{-1}+O(B)$ by
\eqref{eq:starbounds}, and $C_2/B=2/U^2+2c/U+O(B)$.
Thus a weight $\cosh^\gamma\xi$ with sufficiently small
$\gamma>0$ satisfies the drift inequality \eqref{eq:minor}, since the jump rate is bounded and its
positive contribution on the weight is bounded. The probability measures have uniformly
bounded integrals of $\cosh^\gamma\xi$ for $\gamma<2$.
The radial drift after removing $2A_1/\xi$ is bounded, as
is the additional drift on writing the diffusion in divergence
form. Use spherical averaging for the integral term in $\R^3$.
The radial drift can be taken zero at the origin after subtracting
$2A_1/\xi$ from the radial derivative coefficient. Thus
\eqref{eq:harris} applies to the resulting positive evolution.
Since $|k|\le C(1+|\xi|)$, applying it to a difference of two point masses and letting the
initial time tend to $-\infty$ shows
that $k$ is spatially constant, hence zero by $h(0)=0$. The scalar term omitted from
\eqref{eq:Ksecant} contributes only constants, since the evolution
preserves them.

\step{6}{Linear variations at the stationary limit}
Here $u_y\ge0$. At fixed $y$
put $\phi_1(s)=q_s^2-a$. This is decreasing and has zero integral
against $w j\dd s$. In particular $\phi_1(\slo)>0>\phi_1(\shi)$.
The coefficient of $k(x)$ from $h_s$ in \eqref{eq:KG}
is $2x u_y/(yT)$ times
\begin{equation}\label{eq:suffix}
 \int_{\{s:\,z_s\le x\}}\phi_1(s) j(s)\dd\omega_1(s).
\end{equation}
We check that this integral is nonnegative.
After positive rescaling the integrand in \eqref{eq:suffix}
uses the function $\phi(x(t))$ from Step 2 and $j(s)/j(\shi)=g(1)/g(x(t))$.
The latter lies between one and $e^{\Lambda(1-t)}$ by
\eqref{eq:gcontrol}. On any nonempty upper interval the high
endpoint contributes $A(1+\int_0^1 p_+)$ in the normalization
of \eqref{eq:splitW}. The low endpoint, if present, helps.
The negative contributions are bounded above by
\[
 (1-A)e^\Lambda\int_0^1 p_-
 +A\int_0^1 p_+
 + A\Lambda e^\Lambda\int_0^1(1-t)p_+(t)\dd t .
\]
This is strictly smaller than the high endpoint contribution
by \eqref{eq:Wmom} and \eqref{eq:Wconstants}.
Consequently the integral part of $\mathcal G$ is of the form
$\int (k(x)-k(y))\,J_y(\dd x)$ with $J_y\ge0$. Its mass
is $-a_y/y$. Its density with respect to $\dd x$ is bounded
by $CB(y)$, since $|q_s^2-a|\le C B^3$, $u_y/y=O(B^{-2})$
and $j$ is bounded. In
particular the integral of $\cosh^\gamma(\operatorname{arctanh} x)$
against $J_y$ is bounded for each $0<\gamma<2$.
In the radial coordinate $\xi\ge0$ the differential part is
\begin{equation}\label{eq:Krad}
 \mathcal G_0 k=(A_1 k_\xi)_\xi+2(B/y-y) A_1 k_\xi .
\end{equation}
It is the radial restriction in $\R^3$ of the divergence
operator with coefficient $A_1$ and radial drift
$2(B/y-y-1/\xi)A_1$. The drift is smooth at zero and bounded.
We have uniform ellipticity and bounded spatial derivatives.
The jump term in \eqref{eq:KG} can be extended by taking
spherical averages. By the bound on $J_y$,
\[
 V(\xi)=1+\int_0^\xi\frac{\sinh x}{A_1(x)}\dd x\asymp\cosh\xi,
 \qquad \mathcal G_0 V=\cosh\xi+2(B/y-y)\sinh\xi ,
\]
satisfies $\mathcal G V\le-cV+C$. Apply \eqref{eq:harris}
again. In fact $|k|\le C B^{-1/4}$ by integration of
\eqref{eq:gclass}. Thus $k$ is spatially constant and vanishes
since $h(0)=0$. This proves the linear assertion.

\paragraph{Observation at the centre.}
When $d=0$, $r_s^0=s$, $z_s=0$ and $j=1$ at every shape.
In \eqref{eq:effective} we can take $m(y)=0=h(0)$, a probability
average of $k$ by \eqref{eq:Kpos}. Thus the proof from
\eqref{eq:Ksecant} applies directly. In \eqref{eq:suffix} the
integral over the full interval is $2T\mathbb E q_s^3>0$,
so the linear proof applies as well.

%% file: manuscript/entropy.tex
\section{Dissipation near the mass threshold}\label{sec:entropy}

We prove \prop{prop:limits} for $0<\delta\le5/3$. In this
range $d<0$ and $|d|/\Delta s<0.45$. The observation point in
inverse coordinates can approach $y=1$, where point evaluation
is costly in the natural energy. For stationary comparisons we
first exhibit a positive integral kernel. Its invariant density
also controls linear variations. For the nonlinear equation we
will integrate separately on the two sides of the moving point.

\subsection{An invariant density and the stationary comparison}
\label{sub:avdissipation}
Recall the definitions of $m_w,n_\pm,V_\pm,w_l,w_h$ in
Section~\ref{sub:avcubic}. Set $\overline q=B\overline P$.
For $|g|\le C B^{-5/4}$ as in \eqref{eq:gclass}, the derivative
\eqref{eq:resetdisplaced} has a useful form in terms of
\eqref{eq:Kg},
\begin{equation}\label{eq:Kgderivative}
 \begin{split}
 \mathcal B_{M_1} h(y)
    &=\frac{2a(y)}{B(y)}
        \left(\int_0^1 Q(y,x)g(x)\dd x-g(y)\right),\\
 Q(y,x)&=\frac1{Ta(y)}
        \int(q_s(y)-\overline q(y)) K_{z_s}(x)\dd\omega_1(s).
 \end{split}
\end{equation}
Indeed $g=h-\mathcal L_0 h/(2B)$, and the terms
multiplying $h$ in \eqref{eq:resetdisplaced} cancel after this
substitution. The rows of $Q$ have integral one, since
$\int(q_s-\overline q)\dd\omega_1=\int w j q_s^2\dd s=Ta$.

In fact $c(1-x)\le Q(y,x)\le C(1-x)$ uniformly. For the upper
bound use $|q_s-\overline q|\le CB^2$, $a\asymp B^2$ and
the compact range of $z_s$. To see positivity put $t=(s-\slo)/\Delta s$.
For $0<t\le1$ and $0\le x<1$,
\begin{equation}\label{eq:kernelratios}
 \frac{K_{z_s}(x)}{K_{z_l}(x)}
 \le\frac{1+z_l}{1+z_s}\le2,\qquad
 \frac{K_{z_s}(x)}{K_{z_h}(x)}
 \le\frac{B(z_h)}{B(z_s)}
 \le\frac{1+2|d|/\Delta s}{t}.
\end{equation}
Indeed $j(s)\le(r_h^0-r_l^0)/(s-\slo)$ by decrease of $j$,
and $r_h^0-r_l^0\le\Delta s+2|d|$. Since $q_s$ decreases,
the negative terms from $(\widehat w')_-$ are bounded in
magnitude by $2\int(\widehat w')_-$ times
$(q_l-\overline q)K_{z_l}$. The corresponding subtraction for $(\widehat w')_+$ is at most
\[
 (1+2|d|/\Delta s)\left(V_++0.023/0.387\right)
                  (\overline q-q_h)K_{z_h},
\]
using $1/t=1+(1-t)/t$ on the increasing part. By
\eqref{eq:dissspeed} the two coefficients are strictly smaller
than $w_l,w_h$, respectively.
The endpoint contributions therefore leave at least
$c(1-x)(q_l-q_h)$ before division by $Ta$. This suffices
since $q_l-q_h=(r_h^0-r_l^0)q_l q_h\ge c B^2$.
For two stationary shapes use $g$ equal to the difference
of their $u$ values, which has zero moment and is $O(B^{-1})$.
Integrating \eqref{eq:Kgderivative} along the segment retains
its form, with $a$ averaged and $Q$ averaged with weights
proportional to $a$. For two stationary limits the left side
after integration is a spatial constant. The same is true
for a stationary solution of \eqref{eq:pastdis} at one limit.
In either case
\[
 g(y)=\int_0^1 Q(y,x)g(x)\dd x+\lambda_0 B(y)/a(y)
\]
for a real constant $\lambda_0$. The integral is bounded by
$Q(y,x)\le C(1-x)$ and the growth bound on $g$. If $\lambda_0>0$, $g$ tends to infinity at $1$ and
attains a minimum, impossible by the equation. The maximum
excludes $\lambda_0<0$. With $\lambda_0=0$ the bounded $g$
is constant, since the common lower bound on $Q$ strictly
contracts oscillation. Its moment gives $g=0$. This also
applies separately to real and imaginary parts.

Next we treat time-dependent linear variations at this unique
stationary limit. We will use \eqref{eq:dissspeed}, including
the estimate $\int_0^t n_-\le0.37\sqrt t$ obtained from the
bound on $\widehat w(0)-\widehat w(t)$ up to the minimum in
Section~\ref{sub:avcubic} and constancy of the integral thereafter.

\begin{lemma}\label{lem:dissipation}
In the range $0<\delta\le5/3$ the second assertion of
\prop{prop:limits} holds.
\end{lemma}
\begin{proof}
We derive bounds on an invariant density, then estimate the
quadratic form of the generator in that density. Here and below
$t$ in $n_\pm(t)$ denotes the normalized observation. In expressions
involving $t$ we set $s=\slo+t\Delta s$.

\step{1}{The locations of the observations}
Since $j$ is decreasing, $r_s^0-r_l^0\ge t\Delta s/B(z_s)$.
Integrating the inverse derivative to $z_s$ gives
$|d|\ge z_s(r_s^0-r_l^0)$. Consequently
\begin{equation}\label{eq:crossdist}
 \begin{gathered}
 \frac{z_s}{B(z_s)}\le\frac{0.45}t,\qquad
 \xi_s\le\tfrac12\operatorname{arsinh}(0.90/t),\\
 0\le-\frac{\dd\xi_s}{\dd t}
   =\frac{\Delta s\,z_s}{B(z_s)^2(u(z_s)+r_s^0)}
   \le\frac{0.45}{t^2}.
 \end{gathered}
\end{equation}
In particular $z_s<0.66$, $j(s)<1.78$ for $t\ge0.387$.
In this range
\[
 \xi_s-\xi_h\le0.45(1-t)/t,\qquad
 j(s)/j(\shi)-1\le1.06(1-t)/t
\]
by $\dd j/\dd\xi_s=2z_s j$ and
$2\cdot0.66\cdot1.78\cdot0.45<1.06$.

\step{2}{A probability density}
Write
\[
 \dd\mu_y(s)=\frac{q_s(y)-\overline q(y)}{Ta(y)}
                    \dd\omega_1(s),\qquad
 L_y=\mu_y(\{\slo\}),\qquad H_y=\mu_y(\{\shi\}).
\]
This is a signed measure of mass one with two positive atoms.
Denote by $Q^+$ the integral of $K_{z_s}$ against its positive
part. The two possible negative contributions to $\mu_y$,
in the variable $t$, have magnitudes bounded respectively by
\begin{equation}\label{eq:adverse}
 n_-(t)\min\{L_y/w_l,1/m_w\},\qquad n_+(t)H_y/w_h .
\end{equation}
In fact $Ta\ge m_w\int j q_s^2\dd s=m_w(q_l-q_h)$.
By \eqref{eq:kernelratios} and the bound on
$j(s)/j(\shi)$ in Step 1,
the corresponding subtractions from $Q^+$ are at most
\[
 \frac{2V_-}{w_l}L_y K_{z_l},\qquad
 \frac{V_++1.06\cdot0.023/0.387}{w_h} H_y K_{z_h}.
\]
The second fraction is less than $0.4$, and the first is
less than $0.34$. Thus, pointwise in the integration variable,
\begin{equation}\label{eq:dompi}
 Q\ge0.6 Q^+,\qquad
 Q\ge(1-2V_-/w_l)L_y K_{z_l}+0.6 H_y K_{z_h}.
\end{equation}

Let $\pi$ be the invariant probability density of $Q$, so
$\pi(x)=\int_0^1\pi(y)Q(y,x)\dd y$. It exists and is unique
by the common lower bound on $Q$. Indeed the
iteration on probability densities contracts $L^1$ differences
by the factor remaining after subtracting the common density
$c(1-x)$. Moreover $\pi(x)\asymp1-x$ and
\begin{equation}\label{eq:pidrop}
 \pi(y)\le(5/3)\pi(x)\qquad (x\le y)
\end{equation}
since $Q^+$ has nonincreasing rows. Write $L,H$ for the
strictly positive means of $L_y,H_y$ against $\pi$, respectively.

\step{3}{Control of the negative terms}
For a smooth real $h$ set
\[
 \mathcal E=\int_0^1\pi(y)B(y)|h_y(y)|^2\dd y .
\]
It suffices to treat real variations. We claim that
\begin{equation}\label{eq:avform}
 \int_0^1\pi(y)\int |h_s-h(y)|^2\dd\mu_y(s)\dd y
 \ge -0.97\mathcal E .
\end{equation}
For the first bound in \eqref{eq:adverse} split at $y=z_s$.
When $y\le z_s$, Cauchy's inequality on $[y,z_s]$ gives
\[
 |h_s-h(y)|^2\le\mathcal E
 \int_y^{z_s}\frac{\dd x}{B(x)\pi(x)}
 \le\mathcal E\,\frac{\xi_s}{(1-2V_-/w_l)L},
\]
since $K_{z_l}\ge1$ up to $z_l$ and
$\pi$ is invariant in \eqref{eq:dompi}.
Integrating against $\pi(y)L_y n_-(t)/w_l$ costs at most
$0.255\mathcal E/(w_l-2V_-)$ by \eqref{eq:crossdist}.
When $y\ge z_s$, the same inequality on $[z_s,y]$ and
\eqref{eq:pidrop} give
\[
 \int_{z_s}^1 \pi(y)|h_s-h(y)|^2\dd y
 \le \tfrac53\mathcal E\int_{z_s}^1\frac{1-x}{B(x)}\dd x
 \le\tfrac53\mathcal E\log 2 .
\]
This costs at most $(5V_-/(3m_w))\mathcal E\log 2$.

For the second bound in \eqref{eq:adverse}, suppose $V_+>0$.
Use
\[
 |h_s-h(y)|^2\le\frac{w_h}{V_+}|h_h-h(y)|^2+
                  \frac{w_h}{m_w}|h_s-h_h|^2 .
\]
After integration the first term is covered by the positive
atom at $\shi$. For $z_h\le x\le z_s$ and $t\ge0.387$,
\[
 \frac1{K_{z_h}(x)}\le\frac{1+z_s}{2}\frac{j(s)}{j(\shi)}
 <1.48 .
\]
By \eqref{eq:dompi}, $\pi\ge0.6 H K_{z_h}$. Cauchy's
inequality therefore bounds the second cost by
\[
 \frac{H}{m_w}\int_0^1 n_+(t)|h_s-h_h|^2\dd t
 \le \mathcal E\frac{1.48\cdot0.45\cdot0.023}
                   {0.6\,m_w\cdot0.387}.
\]
The sum of the three coefficients is less than $0.97$, proving
\eqref{eq:avform}.

\step{4}{Decay on the past half-line}
Use the time-independent weight $\rho=\pi B/(2a)\asymp1$.
For $f=h,h^2$ we have
$\int_0^1\rho\mathcal B_{M_1} f\dd y=0$. Indeed
\eqref{eq:Kgderivative} holds without centring for
$g_f=-(B f)_{yy}/2$, by \eqref{eq:Kg} and
\eqref{eq:resetdisplaced}. We have $|h|+|h_\xi|=O(B^{-1/4})$
by the bound on $g$ and differentiation of \eqref{eq:Kg}.
Hence $B f\to0$, $(B f)_y(0)=0$ and $g_f=O(B^{-3/2})$,
so the integral formula and invariance apply by absolute
convergence. In particular
\[
 \frac B{2a}\big(\mathcal B_{M_1}(h^2)-2h\mathcal B_{M_1}h\big)
   =B|h_y|^2+\int|h_s-h(y)|^2\dd\mu_y(s).
\]
Let $m$ denote the $\rho$-mean of $h$. The scalar term in
\eqref{eq:pastdis} drops out of the derivative, giving
\[
 \frac{\dd}{\dd\tau}\int_0^1\rho|h-m|^2\dd y
   \le -0.03\mathcal E\le-c_1\int_0^1\rho|h-m|^2\dd y .
\]
Differentiation is justified by $|h_\tau|\le C B^{-1/4}$
from \eqref{eq:Kgderivative}. For the last inequality we used
\[
 \int_0^1|h-h(0)|^2\dd y\le4\int_0^1(1-y)^2|h_y|^2\dd y ,
\]
obtained by integration by parts with $-(1-y)$.
The variance is uniformly bounded on the past half-line, hence
vanishes. Since $h(0)=0$, this proves the lemma.
\end{proof}

\subsection{The low observation and the distribution of shifts}
\label{sub:allmasses}
For the nonlinear equation the density of
\lem{lem:dissipation} would depend on time. Instead we use the
two constraints on the inverse profile at the lower observation.
In the rest of this section and in Appendix~\ref{sec:shiftcheck},
lengths are measured in units of $\Delta s$ and the dot denotes
differentiation in $2\tau/(\Delta s)^2$. Put
\begin{equation}\label{eq:massrange}
 K=\frac{\slo}{\Delta s}=\frac{29\sqrt{10}}{40}-\frac12,\qquad
 \delta=\frac{\slo-S}{\Delta s},\qquad
 a=\frac{|d|}{\Delta s}=\frac{K-\delta}4,\qquad 0<\delta\le\frac53 .
\end{equation}
For the low inverse derivative and the shifts write
\[
 v=\frac{u+r_l^0}{\Delta s},\quad
 D_s=\frac{r_s^0-r_l^0}{\Delta s},\quad D=D_h,\quad
 \mathbf D=(D_s)_{\slo\le s\le\shi}.
\]
We set $z=z_l$. Four symbols now have different meanings.
\[
 \begin{array}{ll}
 \text{Earlier notation} & \text{Notation for the nonlinear estimates}\\
 r=r(u,s)\ \text{(shift)} & r=1-z\ \text{(exterior length in }y\text{)}\\
 h\ \text{(variation of }M_1\text{)} &
 h=\Delta s\,\overline P\ \text{(scaled pressure ratio)},\quad h_s=h(z_s)\\
 a=\mathbb E q_s^2 & a=|d|/\Delta s\ \text{(scaled distance from }0\text{ to }d\text{)}\\
 T=\mathcal T(M_1) &
 T=\int_{\slo}^{\shi} w(s)D'_s\dd s\ \text{(scaled travel time)}
 \end{array}
\]
In \eqref{eq:tailcoefficient}, $\mathcal T$ denotes the exterior
coefficient. Put $X=\operatorname{arctanh}z$, $Y=1-y$ and
$g_0(Y)=-2\log(1-Y/2)$. By \eqref{eq:potentialobs} and
\eqref{eq:avlim}, $\dot r_s^0/\Delta s=h(0)-h_s$.
Applying $-\p_{yy}(B\,\cdot\,)/2$ to \eqref{eq:avlim} and
differentiating the first constraint below gives
\begin{equation}\label{eq:lowevolution}
 \begin{gathered}
 \dot v=-\tfrac12(Bh)_{yy}-h_l,\qquad
 \dot D_s=h_l-h_s,\qquad \dot z=B(z)h_y(z)/(2v(z)),\\
 \int_0^z v\dd y=a,\qquad
 2\int_z^1\omega v\dd y=\delta .
 \end{gathered}
\end{equation}

We need bounds that hold simultaneously at all times along any
complete limit of \lem{lem:averagedlimit}. Define $C$ and
$\rho\in(0,1)$ by
\begin{equation}\label{eq:masscap}
 C=\tfrac43(\delta+1+2a),\qquad a\rho^2=\delta(1-\rho).
\end{equation}
We claim the following bounds,
\begin{equation}\label{eq:massceil}
 B(v+D)\le C,\quad h\ge1/C,\quad 0<r\le\rho,\qquad
 \delta\le Cg_0(r)-r^2 .
\end{equation}
In fact $a=\int_0^z v$ and $v$ is nondecreasing, so
$\delta\ge r^2v(z)\ge ar^2/z$. To prove the first bound let
$R_*=\delta+1+2a$ and write $b_s=r_s^0/\Delta s$ for the
scaled shifts before subtraction at $\slo$. Thus $0<b_s\le R_*$
by the observation constraint. We compare $v-b_l$ with
$C'/(l^2-y^2)-R_*$ on $0\le y<l<1$, where $C'>4R_*/3$.
While the comparison function dominates,
$q_s=1/(v+D_s)$ is at least $[C'/(l^2-y^2)-R_*+b_s]^{-1}$, with
equality at a contact point.
Consequently at contact
\[
 -\tfrac12 q_s''\le
 \frac{C'}{(C'-R_*+b_s)^2}
 \le\frac{C'}{4(C'-R_*)b_s}<\frac1{b_s}\le q_s(0).
\]
Here $b_s=2\int_0^1\omega(v+D_s)$.
By \eqref{eq:potdyn} and \eqref{eq:avlim} the time derivative
of $v-b_l$ is the average of $-q_s''/2-q_s(0)$.
A first contact as $C'$ is decreased is therefore impossible.
For this argument one may take a time translate and pass to
a limit attaining the supremum on $[0,l)$, by local compactness
and the divergence of the comparison function at $l$.
Even extension applies at zero. Letting $l\uparrow1$ and
$C'\downarrow C$ gives the bound. Since $D\ge1$,
$v\le C/B-1$, which also proves the last inequality in
\eqref{eq:massceil} by integration.

For trial pressures $p>0$, define $V=V(y,p,\mathbf D)$ on
$-1<y<1$ by
\begin{equation}\label{eq:Vtest}
 q_s=(V+D_s)^{-1},\qquad
 \mathbb E_{\mathbf D}q_s=p B(y),\qquad
 a_p=\mathbb E_{\mathbf D} q_s^2,
\end{equation}
where the probability is $w(s)D_s'\dd s/T$.
Write $V(y,p)$ when $\mathbf D$ is fixed. Then $V(y,h(y))=v(y)$.
In the shift variable the probability
density is bounded above and below on $[0,D_h]$. Consequently
$V$ exists uniquely by strict decrease from infinity to zero
of the averaged reciprocal.  We have
\begin{equation}\label{eq:Vbounds}
 \begin{gathered}
 (pB)^{-1}-D_h\le V\le(pB)^{-1},\qquad
 \log(1+D_h/V)\asymp pB,\\
 -\p_p V=B/a_p\le1/(B p^2).
 \end{gathered}
\end{equation}
When $Bp$ stays bounded, $V\asymp 1/(Bp)$ and
$-\p_p V\asymp1/(Bp^2)$ by the logarithmic estimate.
The response to a differentiable variation $J$ of $\mathbf D$
with $J_l=0$ is given by
\begin{equation}\label{eq:lowresponse}
 V_{\mathbf D}[J]=-\int J_s\dd\mu_{p,y}(s),\qquad
 \dd\mu_{p,y}=\frac{q_s-pB}{T a_p}\dd\omega_1(s) .
\end{equation}
Indeed differentiate \eqref{eq:Vtest} with $p,y$ fixed and
integrate $w\,\p_s((q_s-pB)J_s)$ by parts. The total variation
is bounded since $T a_p\ge m_w(q_l-q_h)$.

For each $p>0$ let $Z^*(p)$ solve
\[
 2\int_{Z^*(p)}^1 \omega(x)V(x,p)\dd x=\delta,\qquad
 \mathfrak d(p)=\int_0^{Z^*(p)} V(x,p)\dd x .
\]
Here and below $\omega(x)=1-x$, including negative $x$.
We extend $V$ evenly to allow $Z^*(p)$ to go below zero.
The defining integral increases to infinity at $-1$ by
\eqref{eq:Vbounds}. The value $Z^*(p)$ decreases strictly
with $p$. We choose the comparison pressure $c=c(\mathbf D)$ by
\begin{equation}\label{eq:levelc}
 \mathfrak d(c)=a .
\end{equation}
This value exists uniquely. Indeed $\mathfrak d$ decreases
strictly from infinity as long as $Z^*\ge0$ and $Z^*$ crosses
zero by \eqref{eq:Vbounds}. With $Z^*=Z^*(p)>0$, the variation
in any one of $p,\mathbf D$ satisfies
\begin{equation}\label{eq:levelchange}
 \delta_1\mathfrak d(p)=\int_0^1
     \min\{1,\omega(x)/\omega(Z^*)\}\,\delta_1 V(x,p)\dd x
\end{equation}
by differentiation of the constraint.
In particular the derivative with respect to $p$ at $c$ is
strictly negative, so $c$ depends differentiably on the shifts.

\subsection{An entropy for the moving observation}
The exterior integral will use the tail mass as a spatial
variable. This type of construction by characteristics is related
to Lyapunov functions for scalar parabolic equations
\cite[(2.5)--(2.11)]{fgr}. Here we also need the boundary
term at $z$ and the change of the entire shift distribution.
We cap the length of the trial interval by $\rho$ to control
its contribution for pressures far from $c$.

\begin{equation}\label{eq:trialmass}
 \mathcal M(p,Y)=2\int_0^Y U V(1-U,p)\dd U,\qquad
 \delta_Y=2\int_0^Y U v(1-U)\dd U,\qquad G=\delta-\delta_Y.
\end{equation}
For $z\le y<1$, let $W_{\rm raw}$ solve
$\mathcal M(p,W_{\rm raw})=\mathcal M(p,Y)+G$ and put
\begin{equation}\label{eq:capped}
 W=\min\{\rho,W_{\rm raw}\},\qquad
 W_*(p)=\min\{\rho,1-Z^*(p)\},\qquad \Pi(y,p)=Y/W .
\end{equation}
In the interior $y\le z$ put $\Pi=1$.
In particular $Y\le W\le\rho$, $W=r$ at $z$ and $W\to W_*(p)$
as $y\to1$. Since $V(\cdot,c)$ is increasing on $[0,1)$,
$1-Z^*(c)\le\rho$ by the argument for $r$ in \eqref{eq:massceil}.
Define
\begin{equation}\label{eq:movingenergy}
 e(y)=\int_c^{h(y)}\Pi(y,p)(V(y,p)-v(y))\dd p,\qquad
 \mathcal H=\int_0^1 e(y)\dd y .
\end{equation}
Since $V$ decreases strictly in $p$, $e\ge0$, with equality
exactly when $h=c$.
At fixed $\delta$ the pressures $h$ stay in a compact subinterval
of $(0,\infty)$ by \eqref{eq:both} and the bounds on the shifted
profiles. The same is true for $c$ by \eqref{eq:Vbounds} and the
two constraints. Uniformly on this pressure interval, $W$ stays
away from zero near $y=1$ because $G\to\delta>0$.
Thus $\Pi=O(Y)$ there and $e$ is bounded.

\paragraph{Separating the two gradient norms.}
Write $f=h-h_l$ and set
\begin{equation}\label{eq:splitgradient}
 N_i^2=\int_0^z(B f_y^2+f^2)\dd y,\qquad
 N_o^2=\int_z^1\Pi(y,h(y))B h_y^2\dd y .
\end{equation}
Write $e_{\mathbf D}[J]$ for variation at fixed $G,v,c$,
including the change of $W$ for $y>z$. There is no contribution
from the upper limit $h$ since $V(y,h(y))=v(y)$.

\begin{lemma}\label{lem:movingenergy}
The entropy satisfies
\begin{equation}\label{eq:movingsign}
 2\dot{\mathcal H}
 =-N_i^2-N_o^2-\int_z^1\Pi(y,h(y))Y f h_y\dd y
                  +2\int_0^1 e_{\mathbf D}[\dot{\mathbf D}]\dd y .
\end{equation}
\end{lemma}

\begin{proof}
We first eliminate the derivative of $c$ and then compute the
two contributions at the moving boundary.
The primitive of $\Pi(y,p)(V(y,p)-v(y))$ from $z$
to $y$ at fixed $p$ is
\begin{equation}\label{eq:capprimitive}
 \int_z^{1-W} V(x,p)\dd x+
 \frac{\mathcal M(p,W)-G-\mathcal M(p,Y)}{2W}.
\end{equation}
For $W<\rho$ the fraction vanishes and differentiating
$\mathcal M(p,W)=\mathcal M(p,Y)+G$ gives
$-W_y V(1-W,p)=Y(V(y,p)-v(y))/W$. Where $W=\rho$ the
formula follows by differentiation with $W$ fixed. The two
expressions agree to first order at the change of formula
since the derivative in $W$ of \eqref{eq:capprimitive} vanishes
there. At $p=c$, adding the interior integral and taking $y\to1$
gives zero, as required for the derivative of $c$ to cancel.
In the interior put $f_c=h-c$ and
$J(y)=\int_c^{h(y)} V(y,p)\dd p$, so $e=J-vf_c$.
The term $2e_v\dot v$ there equals
\[
 f_c(Bf_c)_{yy}+2f_c f_c(z)
 =\tfrac12(B f_c^2)_{yy}-B h_y^2-f^2+f_c(z)^2 .
\]
Since $h_y(0)=0$, the integral of the total derivative and
the last term is $B(z)f_c(z)h_y(z)$. Including the moving
endpoint gives $-N_i^2$ and the boundary term
\[
 B(z)f_c(z)h_y(z)+2\dot z\,e(z)=2\dot z\,J(z)
\]
by \eqref{eq:lowevolution}.

In the exterior $v=G_y/(2Y)$. Where $W<\rho$,
$W_G=1/(2W V(1-W,p))$ and the formula for $W_y$ above gives
\[
 \frac{\dd}{\dd y}\frac{\Pi(y,p)}{2Y}
       =-\Pi_G(y,p)(V(y,p)-v(y)).
\]
Both sides vanish where $W$ is constant. These are almost
everywhere identities by the Lipschitz chain rule. For each
$y>z$, at most one pressure lies on the separating surface,
since $W_{\rm raw}$ increases strictly with $p$ at fixed $G>0$.
As a function of $G,G_y$ the integrand thus satisfies
\[
 e_{G_y}=-\int_c^{h(y)}\frac{\Pi(y,p)}{2Y}\dd p,\qquad
 e_G-\p_y e_{G_y}=\frac{\Pi(y,h(y))}{2Y}\,h_y .
\]
In \eqref{eq:trialmass}, integration of \eqref{eq:lowevolution}
gives
\[
 \dot G=-Y B h_y-Y^2(h-h_l),\qquad
 \dot G(z)=-2\omega(z)v(z)\dot z .
\]
The first identity also follows by integrating from $z$
using the second one. Integration by parts in
$2\int_z^1(e_G\dot G+e_{G_y}\dot G_y)$ gives the exterior
integrals in \eqref{eq:movingsign}. Including the moving
endpoint, the boundary term is
\[
 -2 e_{G_y}(z)\dot G(z)-2\dot z\,e(z)=-2\dot z\,J(z).
\]
This proves cancellation. The term at $1$ vanishes since
$e_{G_y}=O(1)$ and $\dot G=O(Y)$ there. All differentiations
may first be carried out away from $1$. At fixed $\delta$ the
bounds on $\xi$ derivatives give $B h_y=O(1)$ and
$B\dot v=O(1)$. Also $\Pi_G,\Pi_{\mathbf D}[\dot{\mathbf D}]=O(Y)$ there by
\eqref{eq:trialmass}, \eqref{eq:lowresponse} and the compact
range of $1-W$. These estimates justify the limit and
\eqref{eq:movingsign}.
\end{proof}

\subsection{The cost of changing the distribution of shifts}
We estimate the two error terms in \eqref{eq:movingsign}
separately. The first uses only the exterior norm.
By Cauchy--Schwarz and $W\le\rho$,
\begin{equation}\label{eq:capterror}
 \begin{aligned}
 |f(1-Y)|&\le N_o\sqrt{\frac{\rho}{2-r}
                    \left(\frac1Y-\frac1r\right)},\\
 \left|\int_z^1\Pi(y,h(y))Y f h_y\dd y\right|
 &\le E_o N_o^2,\qquad E_o=\frac{\sqrt{\rho r/2}}{2-r}<1 .
 \end{aligned}
\end{equation}
For the second inequality use $\Pi\le1$ and
$\int_0^r Y(1/Y-1/r)\dd Y=r/2$.

The shifts change through values of $f$ in the interior.
Their contribution to $\dot{\mathcal H}$ also depends on $h$
in the exterior, where point evaluation becomes expensive.
We first integrate this contribution in space at fixed pressure.
Define the linear functional
\begin{equation}\label{eq:responsefunctional}
 \mathcal R_{p,y} f
   = V_{\mathbf D}(y,p)[\dot{\mathbf D}]
   = \int f(z_s)\dd\mu_{p,y}(s)
\end{equation}
using \eqref{eq:lowresponse} and $\dot D_s=-f(z_s)$.
For $y\ge z$ put
\begin{equation}\label{eq:responseprimitive}
 \mathcal L_{p,y}=
 \int_0^y\min\{1,(1-x)/W\}\mathcal R_{p,x}\dd x ,
\end{equation}
where $W=W(y,p)$, with $W_*(p)$ at $y=1$.
This is the derivative in $\mathbf D$ of the primitive from
zero, by \eqref{eq:capprimitive}. In particular
$\mathcal L_{p,z}=\int_0^z\mathcal R_{p,x}\dd x$.

Let $p_0$ be the nearest point to $c$ in the closed interval
$h([0,z])$, and choose $x_0\in[0,z]$ with $h(x_0)=p_0$.
The following identity will separate the part measured by $N_i$
alone from the part that also costs $N_o$.
\begin{lemma}\label{lem:projection}
For the entropy with \eqref{eq:capped},
\begin{equation}\label{eq:fourterms}
 \begin{aligned}
 \int_0^1 e_{\mathbf D}[\dot{\mathbf D}]\dd y
 ={}&\int_0^z\int_{p_0}^{h(y)}\mathcal R_{p,y} f\dd p\dd y\\
 &+\int_{p_0}^{h_l}(\mathcal L_{p,1}-\mathcal L_{p,z})f\dd p\\
 &+\int_c^{p_0}\mathcal L_{p,1} f\dd p\\
 &+\int_z^1(\mathcal L_{h(y),1}-\mathcal L_{h(y),y})f\,h_y\dd y .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
In the exterior differentiate
$\int_c^{h(y)}(\mathcal L_{p,y}-\mathcal L_{p,1})f\dd p$
in $y$ with $f$ held fixed as the input of the functional.
The term from the moving upper limit gives the last line of
\eqref{eq:fourterms} on integration by parts.
At fixed $\delta$ and for the compact range of trial pressures
on a complete trajectory,
$\mathcal L_{p,y}-\mathcal L_{p,1}=O(Y)$ in the dual norm of
$N_i$. Indeed $\delta_Y=O(Y)$, $W-W_*(p)=O(Y)$ by
\eqref{eq:trialmass}--\eqref{eq:capped}, and \eqref{eq:lowresponse}
bounds the functional on the fixed interior interval.
Thus the boundary term at $1$ vanishes even without a limit
of $h$ there. The boundary term at $z$ is the second line with
lower endpoint $c$. Adding $\int_0^z\int_c^{h(y)}\mathcal R_{p,y} f$
and splitting both pressure integrals at $p_0$ gives the result.
\end{proof}

\paragraph{A quadratic form for the change of shifts.}
We use the Hilbert space with norm $N_i$ and trace zero at $z$.
In the coordinate $\xi=\operatorname{arctanh}y$ its norm
squared is
\[
 \int_0^X (f_\xi^2+\sech^2\xi\, f^2)\dd\xi .
\]
We may extend $f$ by zero to $[0,X']$ for any $X'\ge X$,
keeping its norm. In that case all dual products and norms
below refer to the space with the integral up to $X'$ and
trace zero at $X'$. We omit the atom multiplying $f(z)=0$
in \eqref{eq:responsefunctional} before taking this extension.
Let $e_y$ denote evaluation at $y$, and use the dual inner
product and norm for functionals. In particular
$\mathcal R_{p,y}$ acts by the last expression in
\eqref{eq:responsefunctional} with this convention. For two
real functionals $U,V$
we use
\begin{equation}\label{eq:rankupper}
 2(Uf)(Vf)\le
  (\|U\|\|V\|+\langle U,V\rangle)N_i^2 .
\end{equation}
This follows by normalizing both functionals and bounding
the square of their sum.

We specify the scalar bounds that suffice for the proof.
Let $J_0$ bound $\|\mathcal R_{p,y}\|$ for $0<p<\infty$,
$0\le y<1$ and let $g_m$ bound $\|e_x\|$ for $0\le x\le z$.
For the first line of \eqref{eq:fourterms} take $\mathcal A$
to be an upper bound on
\begin{equation}\label{eq:rankaverage}
 \int_0^z\left(\|\overline{\mathcal R}_y\|\|e_y-e_{x_0}\|
      +\langle\overline{\mathcal R}_y,e_y-e_{x_0}\rangle\right)\dd y,
\end{equation}
where the bar denotes the average over pressures between $p_0$
and $h(y)$, with evaluation at a point for equal endpoints.
Indeed $h(y)-p_0=f(y)-f(x_0)$.

The second line of \eqref{eq:fourterms} has pressure increment
$-f(x_0)$. At pressure $p$ the weight multiplying
$\mathcal R_{p,1-Y}$ in $\mathcal L_{p,1}-\mathcal L_{p,z}$ is
$\min(1,Y/W_*)-\mathbf1_{Y\ge r}$. Denote the integrals of its
positive and negative parts by $m_+(p),m_-(p)$. Direct integration gives
\begin{equation}\label{eq:weightdifference}
 (m_+,m_-)=
 \begin{cases}
 (r-W_*/2,0), & W_*\le r,\\
 (r^2/(2W_*),(W_*-r)^2/(2W_*)),&W_*\ge r .
 \end{cases}
\end{equation}
Let $N_0$ bound $-\langle\mathcal R_{p,y},e_x\rangle$ from
above for the same ranges as $J_0,g_m$, with $0\le N_0\le J_0g_m$.
By \eqref{eq:rankupper} twice the second line is at most
$\mathcal B N_i^2$ if
\begin{equation}\label{eq:rankinterface}
 (g_m J_0+N_0)m_+(p)+2g_m J_0 m_-(p)\le\mathcal B
\end{equation}
for $p$ between $p_0$ and $h_l$.

For the third line we need
\begin{equation}\label{eq:alphabound}
 |p_0-c|\le\alpha N_o,\qquad
 \mathcal J\ge\operatorname{avg}_{[c,p_0]}
 \int_0^1\min(1,Y/W_*(p))\|\mathcal R_{p,y}\|\dd y .
\end{equation}
The average uses the interval with the two indicated endpoints
in either order. When $p_0=c$ take $\alpha=0$. Otherwise $p_0$
is a maximum or minimum of $h$ on $[0,z]$. In
Appendix~\ref{sec:shiftcheck} we use this one-sided information
to bound the cost of changing the pressure in the exterior.

Finally the integral of the absolute difference of the weights
in $\mathcal L_{p,1}$ and $\mathcal L_{p,y}$ is at most
\[
 \tfrac12\big(|W-W_*|+Y^2/W\big).
\]
Indeed on the full interval the weights with denominators
$W,W_*$ are ordered. Removing $[0,Y]$ in the tail variable
from the weight with denominator $W$ costs $Y^2/(2W)$.
Thus by Cauchy--Schwarz the last line of \eqref{eq:fourterms}
is bounded by $J_0\mathcal T N_i N_o$ in absolute value, where
\begin{equation}\label{eq:tailcoefficient}
 4\mathcal T^2=
 \int_0^r\frac{W\big(|W-W_*|+Y^2/W\big)^2}{(2-Y)Y^2}\dd Y,
 \qquad p=h(1-Y).
\end{equation}

Each line on the right of \eqref{eq:fourterms} enters
\eqref{eq:movingsign} with a factor of two. The respective
upper bounds for these four contributions are
\[
 \mathcal A N_i^2,\qquad \mathcal B N_i^2,\qquad
 2\alpha\mathcal J N_i N_o,\qquad 2J_0\mathcal T N_i N_o .
\]
To prove \eqref{eq:schurmass}, Appendix~\ref{sec:shiftcheck} uses the
cubic speed, the two mass constraints and \eqref{eq:massceil}.
The verification combines interval arithmetic on a compact mass
interval with uniform bounds down to the open end at $\delta=0$.

\begin{proposition}\label{prop:massform}
At each time on each complete limit in \eqref{eq:massrange}
for the cubic, the bounds in
\eqref{eq:rankaverage}--\eqref{eq:alphabound} can be chosen so that
\begin{equation}\label{eq:schurmass}
 \mathcal A+\mathcal B+
       \frac{(\alpha\mathcal J+J_0\mathcal T)^2}{1-E_o}
       \le\frac{31}{32}.
\end{equation}
\end{proposition}
\begin{proof}[Completion of the proof of \prop{prop:limits}]
For $0<\delta\le5/3$,
\eqref{eq:movingsign},
\eqref{eq:capterror} and \lem{lem:projection} give
\begin{equation}\label{eq:massstrict}
 2\dot{\mathcal H}\le
 -(1-\mathcal A-\mathcal B) N_i^2
 +2(\alpha\mathcal J+J_0\mathcal T) N_i N_o-(1-E_o)N_o^2 .
\end{equation}
By \prop{prop:massform} the negative of this quadratic form
has determinant at least $(1-E_o)/32$ and trace at most two.
Here $E_o\le1/\sqrt2$ and we use nonnegative upper bounds.
It follows that $\dot{\mathcal H}\le-c_1(N_i^2+N_o^2)$ for
an absolute $c_1>0$.

At fixed mass, $\mathcal H$ is bounded and nonnegative.
On a sequence tending to $-\infty$ both norms tend to zero.
By compactness and $\Pi\ge Y$, every local limit at such times
has constant pressure, necessarily $c$ for its shifts by the
two observation constraints.
The shifted profiles obey the uniform bounds at this fixed
$\delta$, so the two constraints and the comparison pressure
pass to the limit by dominated convergence. The densities in
\eqref{eq:movingenergy} are uniformly bounded up to $1$.
Thus $\mathcal H\to0$ along the subsequence. Since $\mathcal H$
is nonincreasing it is identically zero, and $h=c$ at every
time. The centred right side of \eqref{eq:avlim} therefore
vanishes. By the stationary comparison in
Section~\ref{sub:avdissipation} all these limits agree.
Lemma~\ref{lem:dissipation} supplies the linear assertion.
Section~\ref{sec:comparison} treated $\delta\ge5/3$.
\end{proof}

%% file: manuscript/return.tex
\section{Uniqueness for the full sequence of returns}\label{sec:return}
We return to the original positive parameters.
Two solutions can reach the same field value at different times,
especially near a jump. We match their passages using the
observation during landing and the field through the fold.
The shape difference at these matched times solves a forced
linear parabolic equation. Its decay for zero forcing will
ensure compactness even after division by the size of the
difference.

\subsection{A positive evolution with a trace term}
For $0<\alpha<1$ define
\[
 \|w\|_\alpha=N_\alpha(w)+
       \sup_{0\le y<1}\wgt^\alpha |B w|.
\]
In particular this norm bounds the uniform norm on $[0,1/2]$.
Consider the linear equation
\begin{equation}\label{eq:reset}
 w_\tau=(D w)_{yy}+2(Dw)(0)+j,\qquad (D w)_y(0)=0 .
\end{equation}
Assume $D=B^2 a(\tau,\xi)$ with $a$ even, uniformly positive and
bounded, with bounded first two spatial derivatives. Piecewise
continuous time dependence suffices. The constants in the following
estimate use just these bounds and $\alpha$.

\begin{lemma}\label{lem:mix}
On the space $\int_0^1\wgt w=0$ the evolution of \eqref{eq:reset}
satisfies, for sources of zero $\wgt$ moment,
\begin{equation}\label{eq:mix}
 \|w(\tau)\|_\alpha\le C e^{-\gamma(\tau-\sigma)}
       \|w(\sigma)\|_\alpha+
 C\int_\sigma^\tau e^{-\gamma(\tau-l)}\|j(l)\|_\alpha\dd l
\end{equation}
with some $\gamma>0$. The evolution is taken on the whole $\xi$ axis
by even reflection.
\end{lemma}

\begin{proof}
We first prove local bounds, then combine a weighted estimate
at infinity with cancellation on compact intervals.

\step{1}{Local bounds and conservation}
For $h=B w$ the homogeneous equation becomes
\begin{equation}\label{eq:hlin}
 h_\tau=\p_\xi\big[a h_\xi+(a_\xi-2ya)h\big]
              +2B a(\tau,0) h(\tau,0).
\end{equation}
Let $\Gamma(\tau,\xi,\sigma,\zeta)$ be the kernel of the divergence
part on the line and put $l=\tau-\sigma$. The Gaussian bounds used after
\eqref{eq:harris} apply with $j=1$, since $a$ is uniformly
elliptic and the divergence term has bounded drift.
On the half-line we add the reflected kernel.
The integral formula with the last term in \eqref{eq:hlin} gives a
scalar Volterra equation at zero. Its kernel is bounded on these time
intervals, since the Gaussian integral against $B$ is bounded.
Iteration defines a positive evolution dominating the local kernel.
Using
$\wgt(\tanh\xi)^{-1}\le C e^{2|\xi|}$ gives
\begin{equation}\label{eq:trace}
 |h(\sigma+l,0)|\le C l^{-1/2}N_1(w(\sigma)),\qquad 0<l\le2 .
\end{equation}
Indeed the local kernel gives this bound and convolution with the
bounded Volterra kernel preserves it. Since the ratios of the weights
at two points are bounded by exponentials of their distance, the same
formula gives
\begin{equation}\label{eq:smoothing}
 \begin{aligned}
 \|w(\sigma+l)\|_\alpha&\le C\|w(\sigma)\|_\alpha &&(0\le l\le2),\\
 \|w(\sigma+1)\|_\alpha&\le C N_\alpha(w(\sigma)).
 \end{aligned}
\end{equation}
Here $N_\alpha(w)=\int_0^\infty\wgt^\alpha|h|\dd\xi$.

The moment $\int\wgt w$ is conserved. For smooth data this follows
by testing the local term with $\wgt$, which gives $-(Dw)(0)$,
and using $2\int\wgt=1$. With general weighted data one can cut off
at $\xi=L$ with a smooth cutoff of width one. After integration by
parts the error is bounded by a constant times the integral of
$\wgt |h|$ over the cutoff strip. The claimed identity follows by
dominated convergence in time from the local bounds. Thus positivity
gives $N_1(w(\tau))\le N_1(w(\sigma))$ for signed data.

\step{2}{A weight for escape from the ends}
The same cutoff argument with $\wgt^\alpha$ gives, for nonnegative
solutions,
\[
 \frac{\dd}{\dd\tau}N_\alpha\le -kN_\alpha+C h(\tau,0),
 \qquad k=\alpha(1-\alpha)\inf a>0 .
\]
The negative term uses $B\ge\wgt$. Apply this to the evolution
of the absolute value of the initial data and use \eqref{eq:trace}.
For evolution $S$ over any unit interval,
\begin{equation}\label{eq:drift}
 N_\alpha(Sw)\le q N_\alpha(w)+C_1 N_1(w),\qquad q=e^{-k}<1 .
\end{equation}

\step{3}{Uniform cancellation}
Choose $K>2C_1/(1-q)+2$. If $N_\alpha(w)\le K N_1(w)$ and
$\int\wgt w=0$, a fixed compact interval in $\xi$ contains at least
$N_1(w)/4$ of each sign in the $\wgt$ measure. This follows from
$\wgt^{1-\alpha}\to0$ at infinity. The Gaussian lower bound on this
interval and on $0\le\xi\le1$ at terminal time gives
$N_1(Sw)\le(1-\theta)N_1(w)$ with $\theta>0$ independent of the
starting time. In this case \eqref{eq:drift} yields strict contraction
in $N_1+\lambda N_\alpha$ for $0<\lambda C_1<\theta/2$.
If $N_\alpha>K N_1$, \eqref{eq:drift} already decreases $N_\alpha$
by a fixed fraction and $N_1$ cannot increase. Both fractions are
uniform in the combined norm. Iteration and \eqref{eq:smoothing}
give the homogeneous bound in \eqref{eq:mix}. Variation of constants
gives the assertion with $j$.
\end{proof}

For an infinitesimal variation at fixed $d$, differentiate
$s-S=2\int_z^1(X-|d|)\dd y$ and $X(z)=|d|$ in \eqref{eq:observe}.
The lower limit contributes zero to $\delta s$.
Using $\int_0^1\omega\,\delta u=0$, we obtain
\begin{equation}\label{eq:obsvariation}
 \delta s=B(z)\delta r-2\int_0^z(z-y)\delta u(y)\dd y,\qquad
 \delta z=-p(z)\int_0^z(\delta u+\delta r)\dd y .
\end{equation}
From now on $\delta$ may also denote a finite difference
(second value minus first). On alternating trajectories both
types of variation satisfy
\begin{equation}\label{eq:obsbounds}
 |\delta r|+|\delta z|+|\delta(p(z))|
    \le C(|\delta s|+\|\delta u\|_{3/4}) .
\end{equation}
Indeed, for finite differences integrate \eqref{eq:obsvariation}
along $v_\sigma=v_1+\sigma(v_2-v_1)$, $0\le\sigma\le1$.
By \eqref{eq:both} the crossings satisfy $0\le z_\sigma\le z_*<1$
uniformly. Since $r$ is linear in $v$, the coefficient
of $\delta r$ in $\delta s$ is $\int_0^1 B(z_\sigma)\dd\sigma$,
bounded away from zero. On $[0,z_*]$ the integrals involving
$\delta u$ are bounded by $C\|\delta u\|_{3/4}$.
The bound on $\delta(p(z))$ now follows from \lem{lem:spatial}.

\subsection{Arrival sections and clocks}\label{sub:clock}
The local scales of passage through a quadratic fold are classical
\cite[Theorem~2.1 and \S2.8]{ks}. Here the comparison must control
the ratio of elapsed times for two different shape histories.
Use $i=-1,+1$ for the two branches, starting at $E=j_i$.
On one passage write
\begin{equation}\label{eq:charts}
 \begin{gathered}
 x=-iE,\qquad Z=i s,\qquad \mathcal R(x)=iR(-ix),\\
 \eta\dot x=\beta(Z-\mathcal R(x)),\qquad
 \dot Z=V=i[B(z)F+2\eps p(z)] .
 \end{gathered}
\end{equation}
The field coordinate $x$ at arrival is $x_j=-ij_i$, to the left
of the local maximum of $\mathcal R$ at $x_f=-ie_i$, where
$e_-=\eL$ and $e_+=\eR$.
Choose a fixed $x_a\in(x_j,x_f)$. On landing, from $x_j$ to the
first subsequent $x_a$, $V$ is positive and bounded away from zero
by \eqref{eq:both}. Write $Z_i^{\rm in}$ for the value of $Z$ at
arrival and $Z_i^{\rm out}$ for its value at this first hit of $x_a$.
The landing clock is
\begin{equation}\label{eq:landing}
 0\le\theta\le1,\qquad
 Z=Z_i^{\rm in}+L\theta,\qquad L=Z_i^{\rm out}-Z_i^{\rm in},
 \qquad \frac{\dd t}{\dd\theta}=\frac L V .
\end{equation}
After landing, use $x$ increasing from $x_a$ to $x_b=-ij_{-i}$, with
$\dd t/\dd x=\eta/(\beta(Z-\mathcal R(x)))$.
At the next entry $j_{-i}$ we reverse the sign convention for $Z$.
We need both clocks because $x$ first decreases on landing,
whereas $Z$ can decrease during the jump
(Figure~\ref{fig:clocks}). We prove below that each clock has
positive speed on its own part of the passage.

\input{figures/clocks}

\begin{lemma}\label{lem:clocks}
For the complete alternating trajectories under consideration, each passage
has duration bounded above and away from zero. Match two such passages
by \eqref{eq:landing} and then by $x$. Set
\[
 q=|\delta Z_i^{\rm in}|,\qquad
 W_*=\sup_{\rm passage}\|u_1(t)-u_2(\hat t(t))\|_{3/4} .
\]
For sufficiently small parameters the estimates are
\begin{align}
 |\delta Z_i^{\rm out}|&\le C\eta(q+W_*),\label{eq:exitclock}\\
 \sup_{\rm passage}(|\delta r|+|1-\dd\hat t/\dd t|)
    &\le C(q+W_*),\label{eq:relative}\\
 q_{\rm next}&\le C\eta^{2/3}(q+W_*) .\label{eq:disentry}
\end{align}
The constants are independent of the ratio of the parameters. The
estimates also hold for the linear variations of the clocks and paths.
\end{lemma}

\begin{proof}
We treat landing first. The second part of the proof controls the
relative error of a small denominator at the fold.

\step{1}{Landing}
The field stays in a fixed compact interval to the left of $x_f$
with $\mathcal R'\ge c>0$ until $x_a$. Indeed $Z$ increases,
the entry level is separated below $\mathcal R(x_j)$ and the vector
field points to the right at a fixed lower endpoint. For
$H=Z-\mathcal R(x)$ one has
$\dot H=V-\mathcal R'\beta H/\eta$.
Since $V\ge c>0$, after any fixed positive time in this region
$c\eta\le H\le C\eta$. Thus $x$ reaches $x_a$ in bounded time.
It reverses direction exactly once, since $H$ starts negative
and $\dot H=V>0$ at each zero. Before $x$ reaches $x_a$,
$Z$ must increase by at least $\mathcal R(x_a)-Z_i^{\rm in}>0$.
Hence $L$ is bounded
above and away from zero and $c\eta\le H(x_a)\le C\eta$.
These estimates also give
\begin{equation}\label{eq:layer}
 |H(\theta)|\le C(e^{-c\theta/\eta}+\eta).
\end{equation}

In the normalized clock $\eta x_\theta=B_1 H$ with
$B_1=L\beta/V$ bounded above and away from zero. To avoid subscripts
on $B_1$ write $b_1,b_2$ for its two values. Then
\begin{equation}\label{eq:landcomp}
 \eta(\delta x)_\theta=-b_1 a_1\delta x+
 b_1[(1-\theta)\delta Z_i^{\rm in}+\theta\delta Z_i^{\rm out}]
 +(b_2-b_1)H_2 ,
\end{equation}
where $a_1$ is the divided difference of $\mathcal R$ and is bounded
above and below by positive constants. With $q'=|\delta Z_i^{\rm out}|$,
\[
 |b_1-b_2|\le C(|\delta x|+q+q'+W_*)
\]
by \eqref{eq:obsbounds}. Since the term $C|H_2||\delta x|$ can be
included in the scalar growth bound, the comparison kernel is at most
$C e^{-c(\theta-\theta')/\eta}$ by \eqref{eq:layer}. With
$\delta x(0)=0$ this gives
$\sup|\delta x|\le C(q+q'+W_*)$.

At $\theta=1$, $\delta x=0$ as well. Integrate \eqref{eq:landcomp}
using just $-b_1 a_1$ as homogeneous coefficient. The coefficient
of $\delta Z_i^{\rm out}$ is at least a fixed positive constant by
integration over $[1-\eta,1]$. The coefficient of
$\delta Z_i^{\rm in}$ is $O(\eta)$, and the last term has size
$O(\eta)(q+q'+W_*)$ by \eqref{eq:layer}. Absorption yields
\eqref{eq:exitclock}. The formula $L/V$ and \eqref{eq:obsbounds}
now give \eqref{eq:relative} on landing.

\step{2}{The fold and the jump}
Until a fixed short distance beyond the fold we have $V\ge c>0$,
so $H$ stays positive and
\begin{equation}\label{eq:Hfold}
 H_x=\frac{\eta v_1}{H}-\mathcal R'(x),\qquad
 v_1=V/\beta\asymp1 .
\end{equation}
For some fixed small $l_0>0$ one has
\begin{equation}\label{eq:foldscales}
 H\asymp
 \begin{cases}
 \eta/(x_f-x+\eta^{1/3}) & x_a\le x\le x_f,\\
 \eta^{2/3}+(x-x_f)^2 & x_f\le x\le x_f+l_0.
 \end{cases}
\end{equation}
On the first interval compare with
$K\eta/(x_f-x+\eta^{1/3})$. Its derivative is
$K\eta/(x_f-x+\eta^{1/3})^2$ and the right side of \eqref{eq:Hfold}
at that value is $v_1(x_f-x+\eta^{1/3})/K-\mathcal R'(x)$.
Since $\mathcal R'(x)\asymp x_f-x$, small and large $K$ give lower
and upper solutions, separating $x_f-x\le\eta^{1/3}$ and its complement
for the upper bound. Beyond the fold integrate first the lower bound
$H_x\ge c(x-x_f)$, then the upper bound
$H_x\le C(\eta^{1/3}+x-x_f)$. On $[x_f+l_0,x_b]$ the gap
$\mathcal R(x_f)-\mathcal R(x)$ has a positive minimum. At $x_f+l_0$,
$Z=\mathcal R(x_f)+O(\eta^{2/3})$ by integrating $\eta v_1/H$
from the fold. Continuation therefore gives $H\ge c_{l_0}>0$ and
$Z=\mathcal R(x_f)+O(\eta^{2/3})$ on the last interval, including
the region where $V$ changes sign. These bounds prove the asserted
clock properties and the upper bound on time.

For the comparison write $v_{1,j}$ for $V/\beta$ on path $j$.
Up to $x_f+l_0$,
\[
 (\delta H)_x=-\frac{\eta v_{1,1}}{H_1 H_2}\delta H+
          \frac{\eta}{H_2}(v_{1,2}-v_{1,1}),\qquad
 |v_{1,1}-v_{1,2}|\le C(|\delta H|+W_*).
\]
On decreasing $l_0$, the first term absorbs the part proportional to
$|\delta H|$ in the second term. For any $x$ in this range,
$\sup_{x_a\le y\le x}H_1(y)\le C H_1(x)$ by \eqref{eq:foldscales}.
Variation of constants thus gives
\begin{equation}\label{eq:relh}
 |\delta H(x)|\le|\delta Z_i^{\rm out}|+
                C H_1(x)W_* .
\end{equation}
Indeed, the inhomogeneity is bounded by a constant times
$W_*\sup_{y\le x}H_1(y)$ times the damping coefficient.
On the remaining fixed interval the difference inequality has
coefficients $O_{l_0}(\eta)$ since the gap is positive. Using
$H_j\ge c\eta$, \eqref{eq:exitclock} and \eqref{eq:relh} in the ratio
of the two clocks proves \eqref{eq:relative}.
To obtain \eqref{eq:disentry}, \eqref{eq:relh} gives the
required order at $x_f$. From there to $x_f+l_0$ keep the
nonpositive homogeneous coefficient in the inequality for
$|\delta H|$. The remaining source $C\eta W_*/H_2$ integrates
to at most $C\eta^{2/3}W_*$ by \eqref{eq:foldscales}. The last
interval costs $O(\eta)(q+W_*)$.

The same differential inequalities hold upon differentiation, using
\eqref{eq:obsvariation}. Each event is transverse for fixed positive
parameters, by the bounds just obtained. Thus the endpoint constraints
used in \eqref{eq:landcomp} also hold for variations.
\end{proof}

\subsection{Compactness of normalized differences}
Compare the second trajectory at $\hat t(t)$ with the first
at $t$ and put $\lambda=\dd\hat t/\dd t-1$. For the linear equation
let $\lambda$ be the variation of clock speed at the identity.
At each arrival the field variation is zero.
By \eqref{eq:shape}, $w=\delta u$ satisfies \eqref{eq:reset}
in $\tau=\eps t$ with
\begin{equation}\label{eq:forcing}
 D=\frac1{v_1v_2},\qquad
 j=\delta r\,(D_{yy}+2D(0))+\lambda\cL_{r_2}(u_2).
\end{equation}
In a variation the two base profiles agree. The sources have
zero $\omega$ moment by integration by parts and \eqref{eq:shape}.
At this stage all comparisons are within the symmetric class.
A matched variation solves the linearizations of \eqref{eq:inverse}
and \eqref{eq:charts} in the specified clocks and satisfies
\eqref{eq:obsvariation}. It is continuous across clock changes, with
zero $\omega$ moment for $\delta u$. We require smoothness locally
in space and the integral evolution of \eqref{eq:reset} on each
finite interval. The latter is automatic in the growth class below
by the kernel formula and uniqueness by exponential barriers.

\begin{proposition}\label{prop:discomp}
For all sufficiently small $\eps,\eta>0$ at fixed $d$, any two
complete alternating trajectories agree up to time translation.
Along a periodic solution of one circuit there is no nonzero
matched variation on an infinite sequence of past passages ending
at an arrival with bounded $\|\delta u\|_{3/4}$ and bounded arrival
variations of $s$.
\end{proposition}

\begin{proof}
Suppose either assertion fails along a sequence tending to the
origin in parameter space. We give estimates for both cases
together. After normalization we will extract a nonzero solution
of \eqref{eq:pastdis}.

\step{1}{Estimates on each turn}
In the finite difference case match the passages in order after
choosing two left arrivals. In the linear case take the infinite
past ending at the specified arrival.
Denote by $D_*$ the supremum of $\|\delta u\|_{3/4}$ on all
matched passages, through a terminal arrival in the linear case.
This is finite at each fixed parameter pair. Iteration of \eqref{eq:disentry} from the
past gives $\sup q\le C\eta^{2/3}D_*$. Thus $D_*>0$ for any
counterexample and
\begin{equation}\label{eq:disnorm}
 |\delta r|+|\lambda|+|\delta s|+|\delta E|\le C D_* .
\end{equation}
In the finite case the two shapes approach the same stationary
limit by \lem{lem:averagedlimit} and \prop{prop:limits},
uniformly over all turns. Indeed any choice of translated times
has the same limit, and the bound $B|u|\le C$ gives uniform
smallness of the tail of the norm in $\|\cdot\|_{3/4}$.
Consequently $D_*\to0$ in that case.

On closed regular portions of the arcs, away from their initial
layers and terminal folds,
\begin{equation}\label{eq:dsweak}
 |\delta s|+|\delta E|=o(D_*).
\end{equation}
On landing this follows from the bound on $q$,
\eqref{eq:exitclock} and the convolution in \eqref{eq:landcomp}
using \eqref{eq:layer}. More explicitly the contribution of
the last term is bounded by $CD_*(e^{-c\theta/\eta}+\eta)$,
decreasing $c$ if necessary. In the field clock $\delta E=0$
and \eqref{eq:relh} gives $O(\eta)D_*$ on such portions.
As the omitted observation neighbourhoods at the ends shrink,
the upper limit of the omitted time per turn tends to zero by
the velocity bounds, \eqref{eq:layer} and \eqref{eq:foldscales}.

\step{2}{Compactness after normalization}
Put $g=\delta u/D_*$ and $h=\delta M_1/D_*$. In time
$\tau=\eps t$ the equation for $g$ is \eqref{eq:reset}
with the coefficient of \eqref{eq:forcing} and its source divided by
$D_*$. By \eqref{eq:disnorm} and \lem{lem:spatial}, $B$ times
this normalized source has bounded $\xi$ derivatives of all
fixed orders, uniformly also through a change of clocks with
one-sided values. In particular its $\|\cdot\|_{1/4}$ norm
is bounded. Integrating from the past by \lem{lem:mix} gives
\begin{equation}\label{eq:disstrong}
 \sup\|g\|_{1/4}\le C .
\end{equation}
To see this when the stronger norm was not assumed finite, first
let the homogeneous term tend to zero in $\|\cdot\|_{3/4}$.
The remaining integral converges in $\|\cdot\|_{1/4}$ by the
same estimate there, hence represents the same solution.
The source has zero moment by the shape equations. The evolution
in these two norms agrees on their intersection by the kernel
formula.

Apply the local energy estimate in \eqref{eq:cell} on preceding
unit intervals to $Bg$ in \eqref{eq:hlin}. Its weighted
$L^2$ norm with the local exponential cutoff in that proof is
bounded by \eqref{eq:disstrong} on each fixed compact set of
centres. The trace is bounded and so are the spatial derivatives
of the weighted source. This gives uniform bounds on all local
spatial derivatives and hence, by the equation, on their time
derivatives on open passages. The solutions are continuous across
clock changes. Thus locally convergent subsequences in all fixed
spatial orders also converge in $\|\cdot\|_{3/4}$, since in
that norm the tail on $y>l$ is bounded by $C(1-l)^{1/2}$ using
\eqref{eq:disstrong}. Choose a time with $\|g\|_{3/4}\ge1/2$
and translate it to $\tau=0$. Extract on the entire past. We
obtain a nonzero limit at zero. The potential
\[
 h(y)=\frac2{B(y)}\int_y^1\int_0^v g(l)\dd l\dd v
\]
converges locally with all fixed spatial derivatives as well.
It has $h(0)=0$ by the moment and
$|h|\le C B^{-1/4}$ by \eqref{eq:disstrong}. Its limit cannot
vanish identically by \eqref{eq:potdyn}.

\step{3}{Variation of the time distribution}
We show that the limiting $h$ satisfies \eqref{eq:pastdis}.
Only the variation of the clock needs a weak limit. In the
notation of \eqref{eq:potentialobs}, on each turn freeze the
first shape and $h$ at entry. For turns meeting the chosen
terminal time we may discard the final incomplete interval.
Write $D_M$ for differentiation in $M_1$ at fixed $s$. On
the regular portions in \eqref{eq:dsweak} the following
estimates hold for the instantaneous values, locally in space,
\begin{equation}\label{eq:freezed}
 \begin{gathered}
 \frac{\delta r}{D_*}=-h_s+o(1),\qquad
 \frac{\delta P}{D_*}=D_M P_s h+o(1),\\
 \frac{\delta\dot s}{D_*}
    = F(E_i(s))D_M B(z_s)h+o(1).
 \end{gathered}
\end{equation}
In the last expression $\delta\dot s$ means the difference
or variation of the physical velocities before multiplying
by the clock factor. For the first two estimates use
\eqref{eq:potentialobs}, \eqref{eq:dsweak} and local compactness.
For the last one use $\dot s=B(z)F+2\eps p(z)$ and the same
estimates. The errors in freezing the normalized shapes over one
turn tend to zero by Step 2 and the $O(\eps)$ duration in
diffusion time. Smooth differentiation of the crossing on a fixed
compact interval justifies the finite expansions because
$D_*\to0$ there.

Let $V_0(s)=B(z_s)F(E_i(s))$ on a closed regular portion.
It is separated from zero there. In first physical time we have
\[
 \frac{\dd}{\dd t}\frac{\delta s}{D_*}
  =\frac{\delta\dot s}{D_*}+\frac{\lambda}{D_*}(V_0(s)+o(1)).
\]
This identity follows by the chain rule, using the second
physical velocity for the multiplier in a finite difference.
Test it against a smooth function of $s$ divided by $V_0(s)$.
By \eqref{eq:dsweak} the integrated derivative contributes
$o(1)$, including the endpoint terms. The test and its first
derivative in $s$ may range over bounded sets on this portion
since $|\dot s|\le C$. Thus in integrals on one turn against
such tests we can replace
\begin{equation}\label{eq:clockdensity}
 \lambda/D_*\quad\text{by}\quad
 -\frac{D_M B(z_s)h}{B(z_s)}
            =\frac{D_M(r_s^0)'h}{(r_s^0)'}
\end{equation}
up to $o(1)$. The omitted times give a vanishing error upon
taking the limits in Step 1, by \eqref{eq:disnorm} and uniform
local bounds. This proves the substitution also for the tests
$P_s(y)-P_s(0)$.

Finally write $\mathcal C f=f-f(0)$ in space. Equation
\eqref{eq:potdyn} for the normalized difference reads
\[
 h_\tau=2\mathcal C\left(\frac{\delta P}{D_*}
                     +\frac{\lambda}{D_*}P_2\right),
\]
where $P_2$ is the second pressure ratio or the base one for a
variation. By \eqref{eq:freezed}--\eqref{eq:clockdensity} and
the argument of \lem{lem:averagedlimit}, its integrated limit per
unit diffusion time is
\[
 \frac{2}{\mathcal T(M_1)}\mathcal C D_M
       \left(\int_{\slo}^{\shi} w(s)(r_s^0)' P_s\dd s\right)h .
\]
The missing derivative of the denominator in
\eqref{eq:averagedpotential} would multiply
$\mathcal C\overline P=0$ since the limiting shape is stationary.
Thus this is exactly $\mathcal C\mathcal B_{M_1}h$. Integration
on compact time intervals gives \eqref{eq:pastdis}.
By \eqref{eq:disstrong}, $|g|\le C B^{-5/4}$, and
\eqref{eq:Kg} holds by Fubini's theorem. This contradicts
\prop{prop:limits}.
\end{proof}

In particular comparison with the orbit of \prop{prop:exist}
identifies every complete alternating trajectory with it after
translation in time. This excludes returns of any higher order.
Every periodic solution is its own limit set. A nonconstant one
therefore coincides with this orbit by \lem{lem:itinerary} and
\lem{lem:middlefixed}.

\paragraph{The limiting period.}
Write $M_1^d$ for the common stationary limit of
\prop{prop:limits}, and $z_s^d$ for its crossing in
\eqref{eq:potentialobs}. For the least period of the periodic
solution we have
\begin{equation}\label{eq:limitperiod}
 \lim_{\eps,\eta\to0} T_{\eps,\eta}
       =\mathcal T(M_1^d)
       =\int_{\slo}^{\shi}\frac{w(s)}{1-(z_s^d)^2}\dd s .
\end{equation}
Indeed the entry shapes converge locally with their spatial
derivatives by \lem{lem:averagedlimit} and uniqueness of the
limit. The crossing is continuous in this topology, uniformly
separated from $1$ at fixed mass. The one-turn estimate in
the proof of \lem{lem:averagedlimit} therefore gives
\eqref{eq:limitperiod}. For $d=0$ the integral is simply
$\int_{\slo}^{\shi}w(s)\dd s$.

%% file: figures/clocks.tex
\begin{figure}
\centering
% Oriented projection only. The fold marker denotes an abscissa.
% Vertical distances during the early turn and final jump are exaggerated.
\begin{tikzpicture}[x=10mm,y=10mm,>=Stealth,
   guide/.style={densely dotted,black!58,line width=.55pt},
   direction/.style={decoration={markings,
     mark=at position #1 with {\arrow{Stealth[length=2.4mm,width=1.9mm]}}},
     postaction={decorate}}]
  \draw[->] (.58,0) -- (11.9,0) node[right] {$x$};
  \draw[->] (0,.25) -- (0,3.9) node[above] {$Z$};
  \draw (9.28,0) -- +(0,-.085) node[below] {$0$};
  \coordinate (entry) at (3,.51);
  \coordinate (turn) at (1.05,.92);
  \coordinate (switch) at (5.15,2.48);
  \coordinate (fold) at (7.4,3.16);
  \coordinate (exit) at (11.1,3.29);
  \draw[guide] (0,.51) node[left,black] {$Z_i^{\rm in}$} -- (entry);
  \draw[guide] (0,2.48) node[left,black] {$Z_i^{\rm out}$} -- (switch);
  \foreach \point/\name in {entry/j,switch/a,fold/f,exit/b}{
    \draw[guide] (\point) -- (\point |- 0,0);
    \draw (\point |- 0,0) -- +(0,-.085) node[below] {$x_{\name}$};
  }
  \draw[slowarc,line width=1.2pt,direction=.45]
    (entry) .. controls (2.05,.54) and (1.05,.61) .. (turn);
  \draw[slowarc,line width=1.2pt,direction=.51]
    (turn) .. controls (1.05,1.36) and (3.19,1.75) .. (switch);
  \draw[layer,line width=1.2pt,dash pattern=on 5pt off 2pt,direction=.47]
    (switch) .. controls (6.07,2.82) and (6.9,3.08) .. (fold);
  \draw[layer,line width=1.2pt,dash pattern=on 5pt off 2pt,direction=.54]
    (fold) .. controls (8.42,3.32) and (9.65,3.55) .. (exit);
  \fill (entry) circle[radius=1.9pt] (switch) circle[radius=1.9pt]
        (exit) circle[radius=1.9pt];
  \node[anchor=west] at (entry) {$\theta=0$};
  \node[above left] at (switch) {$\theta=1$};
  \node[slowarc] at (2.22,2.02) {clock $\theta$};
  \node[layer] at (9.1,3.8) {clock $x$};
\end{tikzpicture}
\caption{The two clocks for $i=+1$ (schematic). We use $\theta$ (solid)
through the reversal of $x$, then $x$ (dashed) from $x_a$ to $x_b$.}
\label{fig:clocks}
\end{figure}

%% file: manuscript/stability.tex
\section{Nonlinear stability in physical variables}\label{sec:stability}
We first prove contraction of a power of the return on an
exponentially weighted space. We only invert the periodic front.
Perturbations may be nonsymmetric and nonmonotone. We then
follow the part of an integrable perturbation that remains
far from the front.

\subsection{The two ends of the periodic profile}
Start the periodic orbit at the left arrival. Let $T$ again
denote the actual period and set
\begin{equation}\label{eq:edge}
     A_p=-F(E_p),\qquad \chi=\av{A_p}/\eps=2\av{p(\cdot,0)},
     \qquad \nu=\chi/2.
\end{equation}
The identity follows by averaging $\dot r$ in \eqref{eq:inverse}.
By \eqref{eq:longaverage}, $\langle P\rangle=\nu$ at every
$\xi$, and $\nu$ is bounded above and away from zero by
\eqref{eq:both}. We need to relate decay in the density variable
to physical distance at each phase.

\begin{lemma}\label{lem:tailprofile}
Uniformly in \eqref{eq:box} and in phase, for $\xi,x\ge0$ we have
\[
 X(t,\tanh\xi)=\xi/\nu+O(1),\qquad
 1-n_p(t,d+x)\asymp(n_p)_x(t,d+x)\asymp e^{-\chi x}.
\]
The left tail satisfies the reflected estimate. Every fixed
positive-order spatial derivative of $n_p$, as well as $(n_p)_t$
and its spatial derivatives, is $O(e^{-\chi|x-d|})$.
\end{lemma}

\begin{proof}
Write $c=\nu$.
Put $V=1/P=Bv$, $J=P-c$ and
$\mathcal D J=J_{\xi\xi}-2yJ_\xi-2BJ$.
By \eqref{eq:inverse},
\[
 V_t=B(F-\av F)-\eps\mathcal D J .
\]
Choose a periodic primitive $D$ of $F-\av F$ bounded uniformly,
which is possible by the period bound. For $\xi\ge L_0$ with $L_0$
fixed large, $U=V-BD$ is bounded above and away from zero.
All fixed spatial derivatives of $P$ are uniformly bounded by
\lem{lem:spatial}. Thus
\[
 \av{(1/U-c)\mathcal D J}=0,\qquad
 |\av{J\mathcal D J}|\le C B .
\]
The first equality follows by integrating the derivative of
$\log U-cU$, and the inequality uses $1/U-P=O(B)$.

For $L>L_0$, use a weight $W=e^\xi$ up to $L$ and $W=e^{2L-\xi}$
afterwards. Write $I_0=\int_{L_0}^\infty W\av{J^2}\dd\xi$ and
$I_1=\int_{L_0}^\infty W\av{J_\xi^2}\dd\xi$.
Integration by parts in the preceding inequality gives
$I_1\le C(1+I_0)$ since $|W'|\le W$ and $\int W B$ is bounded
uniformly in $L$. The boundary at $L_0$ costs a constant.
Let $K$ be the periodic primitive of $J$ of zero time mean.
Then $\av{K^2}\le C\av{J^2}$ and
$\av{K_\xi^2}\le C\av{J_\xi^2}$ by the period bound.
We also have
\[
 -\av{U J}\ge c_1\av{J^2}-C B^2,\qquad
 \av{U J}=\eps\av{K\mathcal D J},
\]
using $(1/P-1/c)J=-J^2/(cP)$ for the inequality and integrating
in time for the equality. Integrate against $W$ and integrate by
parts once in the last term. We obtain
$I_0\le C+C\eps(I_0+I_1)$. Absorption and $L\to\infty$ yield
$\int_{L_0}^\infty e^\xi\av{J^2}\dd\xi\le C$.

Both $J_\xi$ and $J_t=-P^2 V_t$ are uniformly bounded, and periods
are bounded below. If $|J|=u>0$ at a point, its magnitude is at
least $u/2$ on a space-time rectangle of side $c_2u$ there.
Hence $|J|\le C e^{-\xi/4}$.
Integrate $X_\xi=1/c+O(e^{-\xi/4})$ on the right. Then
$1-\tanh\xi\asymp B\asymp e^{-2\xi}$, and $\p_x=P\p_\xi$.
The derivative bounds follow from \lem{lem:spatial} and
\eqref{eq:system}.
\end{proof}

\subsection{Contraction on a weighted section}
Let $\cY_\mu$ be the space of pairs $(h,e)$ of finite norm
\eqref{eq:norms} with $W(x)=e^{\mu|x-d|}$ and $\int h=0$.
It allows signed differences. When testing a differential equation
we use a smooth positive $W_\nu$ comparable to the weight and equal
to it for $|x-d|\ge1$. All subsequent constants may depend on
the fixed positive parameters.

Let $\cP$ denote the derivative of the local first return to the
arrival section $E=j_-$, on the subspace $e=0$. The word return
refers to the crossing near one full period with the given orientation.
Transversality and parabolic smoothing make this map well defined and
smooth on a neighbourhood in $\cY_\nu$, $\nu=\chi/2$.
More precisely, the heat integral argument of \secant{sub:evolution} applies
with the weight by the Gaussian bound and \lem{lem:tailprofile}.
For times bounded away from zero it gives spatial derivatives of all
orders in weighted $L^1$ and unweighted $H^2$, first for the solution
difference and then for its variations by the product rule.
The equations give the time derivatives there. The scalar section
equation can therefore be solved by the implicit function theorem.
In differentiating the time-$T$ map we use
\begin{equation}\label{eq:physicalvar}
 \begin{split}
 h_t&=\eps h_{xx}-(V_p h)_x+\delta F\,[n_p(1-n_p)]_x,\qquad
 V_p=A_p(1-2n_p),\\
 \eta\dot e&=\beta(R'(E_p)e-\delta s),\qquad
 \delta s=4\int_{-\infty}^0 h,\qquad \delta F=7e .
 \end{split}
\end{equation}
At $T$ subtract $\dot\Phi(0)e(T)/\dot E_p(0)$ to return to the
section. This removes the temporal tangent. The spatial tangent has
nonzero mass.

We will use a scalar estimate also for nonperiodic coefficients.
Let $A=-7E$ and let $c(t,x)$ be a bounded velocity such that
\begin{equation}\label{eq:mean}
 \int_l^t A(u)\dd u\ge(\eps\chi-\delta_1)(t-l)-C,\qquad
 |c(t,x)+\sgn(x-d)A(t)|\le\delta_1\quad(|x-d|\ge R)
\end{equation}
with $A$ bounded and $\delta_1<\eps\chi/8$. For a smooth
nonnegative absorption $k$ sufficiently large on $|x-d|\le R$
and compactly supported, the propagator $U_k$ of
$v_t=\eps v_{xx}-(c v)_x-k v$ is positive, contracts $L^1$
and satisfies
\begin{equation}\label{eq:absorption}
 \int W_\nu|U_k(t,l)h|\le C e^{-\gamma(t-l)}\int W_\nu|h|
\end{equation}
for some $\gamma>0$. In fact
$\eps W_\nu''+cW_\nu'-kW_\nu
 \le(\eps\nu^2-\nu A+\nu\delta_1)W_\nu$,
and the time integral of the coefficient on the right is bounded
above by $C-\gamma(t-l)$. Apply the estimate first to nonnegative
compactly supported data, using Gaussian bounds to justify
integration by parts, then by approximation and positivity.

\begin{proposition}\label{prop:spectrum}
The spectral radius of $\cP$ in the density space of $\cY_\nu$
on the section is strictly less than one.
\end{proposition}
\begin{proof}
We reduce the spectrum outside a smaller disk to eigenvalues.
The associated past variations would contradict
\prop{prop:discomp}.

\step{1}{A compact perturbation}
Extend $\cP$ to the full density space by precomposing with the
projection subtracting the integral times a smooth compactly
supported function of integral one. With $c=V_p$,
\eqref{eq:mean} holds by periodicity and \lem{lem:tailprofile}.
Let $\mathcal S=U_k(T,0)$ with this velocity. By
\eqref{eq:absorption}, $\|\mathcal S^j\|\le C e^{-\gamma jT}$,
using \eqref{eq:smooth} over a final fixed positive time for
the $H^2$ term.

The extended map differs from $\mathcal S$ by a norm limit of
finite-rank operators. The initial projection and the final
section correction have finite rank. In between, use variation of
constants with the absorbed propagator. The source proportional
to $[n_p(1-n_p)]_x$ gives a continuous family of terminal vectors
times bounded scalar functionals of the initial data and hence
such a limit. The other source is $k h$ for the unabsorbed coupled
solution. The contribution on a time interval of length $\delta$
next to zero has norm $O(\delta)$ by bounded-time dependence.
For times at least $\delta$ the possible $k h$ from the unit
ball have bounded derivatives through order three on a fixed
compact support by smoothing. They are uniformly approximable by
linear finite-rank operators in the density norm, for example by
Fourier truncation on a larger interval followed by a cutoff
equal to one on the support. Propagating the finitely many
profiles gives continuous families as before. This proves the
assertion.
To see the spectral consequence, write the extended operator as
$\mathcal S+K$. Outside a disk of radius $q$ with
$e^{-\gamma T}<q<1$ the resolvent of $\mathcal S$ is uniformly
bounded. Approximate $K$ in norm by a finite-rank $K_0$ so closely
that $\mathcal S_1=\mathcal S+K-K_0$ still has resolvent there.
Invertibility at $\lambda$ now reduces to that of
$I-K_0(\lambda-\mathcal S_1)^{-1}$ on $\operatorname{ran}K_0$.
Its determinant tends to one at infinity, so the spectrum outside
this disk consists of isolated eigenvalues of finite algebraic
multiplicity. Each eigenvector has integral zero by the range of
the extension.

\step{2}{Exclusion of nondecaying multipliers}
Suppose an eigenvalue has modulus at least one and take an
eigenvector. The even part about $d$
solves the homogeneous scalar equation since $V_p$ is odd,
the field input profile is odd, and the time correction is odd.
Its integral is zero. A nonzero even component is impossible by
strict $L^1$ decrease over a period. This holds for complex data
as well, since equality in the modulus inequality for a strictly
positive kernel requires one common complex argument almost
everywhere on the nonzero set. Thus the variation is odd.

Repeat the eigenvector over past turns using inverse powers
of the multiplier, and take a nonzero real or imaginary part.
This gives a bounded past variation in the physical norm at fixed
parameters.
On each turn match times as in Section~\ref{sub:clock}. For
fixed positive parameters these clocks are smooth under small
perturbations on one turn by the strict speeds and transversality
in \lem{lem:clocks}. The velocity in \eqref{eq:sphysical}
is continuous in $\cY_\nu$ even for signed perturbations. With
$\vartheta=\delta\hat t$ measured from the initial arrival of
each turn, the matched variation $(h,e)$ is the solution of
\eqref{eq:physicalvar} plus $\vartheta\dot\Phi$. It is continuous
at all changes of clock and at returns by the section correction.

The bounded past variation has bounded spatial derivatives of all
fixed orders in weighted $L^1$ by smoothing from the preceding
turn. The time correction has the same localization by
\lem{lem:tailprofile}. In particular $h$ and its first two
derivatives are bounded by $Ce^{-\nu|x-d|}$ pointwise, by integrating one additional
derivative on either tail. At $x=d+X(t,y)$ set
\begin{equation}\label{eq:displ}
 Q(t,y)=-2h(t,x)/p(t,y),\qquad
 \delta r=2\int_0^1 Q\dd y,\qquad
 \delta u=Q_y-\delta r .
\end{equation}
By \lem{lem:tailprofile} and $p\asymp B$ we have
$|Q|+|Q_\xi|\le C e^{|\xi|}$. Hence $\|\delta u\|_{3/4}$
is bounded, and $\int\omega\delta u=0$ since $Q(t,0)=0$
and $\omega Q\to0$ at the far end. For either sign of $d$,
oddness gives $\delta s=2\int_z^1 Q$, as in \eqref{eq:obsvariation}.
Substitution in \eqref{eq:physicalvar}, using \eqref{eq:inverse},
gives
\[
 Q_t=\eps(p^2 Q_y)_y+7ye+\dot\vartheta X_t .
\]
Since $p^2 Q_y\to0$ at $1$, integration gives the matched
variation of $\dot r$ in \eqref{eq:inverse}. Differentiation
in $y$ and subtraction give \eqref{eq:forcing} with
$\lambda=\dot\vartheta$. Thus we have the nonzero variation
excluded by \prop{prop:discomp}. This proves the spectral assertion.
\end{proof}

\subsection{From weighted attraction to integrable tails}
We first record the consequence of \prop{prop:spectrum} for the
unforced flow $S(t)$ on the fixed mass level, allowing signed data
in a neighbourhood of $\cO$. There are $C,\gamma_0>0$ such that,
for $\|H\|_{\cY_\nu}$ small, one can choose a single phase
$\theta_\infty$ with
\begin{equation}\label{eq:weighted}
 \|S(t)(\Phi(\theta_0)+H)-\Phi(t+\theta_\infty)\|_{\cY_\nu}
             \le C e^{-\gamma_0 t}\|H\|_{\cY_\nu}.
\end{equation}
Indeed some power of the section derivative has norm below $1/2$.
By continuity, the corresponding power of the return is a
contraction on a small ball about its fixed point. Intermediate
returns and the return time are locally Lipschitz. Starting on the
section, the errors of the successive states and of the successive
flight times from $T$ are therefore bounded by $Cq^j\|H\|_{\cY_\nu}$
for $q<1$. The accumulated time error tends to a limit with the
same remainder bound. Bounded-time dependence between arrivals then
gives \eqref{eq:weighted}, with the negative of this limit as
phase correction. From any initial phase take a crossing near a
reference time between $T$ and $2T$. Its time and section errors
are $O(\|H\|_{\cY_\nu})$ uniformly by transversality, smoothing
and compactness. This proves \eqref{eq:weighted}.

For integrable tails we use absorption only in an auxiliary
equation. To apply \eqref{eq:weighted} we compensate its changing
mass on a fixed compact interval.

\begin{proof}[Upper bounds in \thm{thm:stability}]
We first estimate the surviving exterior mass, then control the
forced equation on the original mass level and the phase of its
solution.

\step{1}{The exterior equation}
For $Y(0)=\Phi(\theta_0)+(h,e)$ solve, together with the given
solution,
\begin{equation}\label{eq:exterior}
 v_t=\eps v_{xx}-(c v)_x-k v,\qquad
 c=A(t)(1-2n+v),\qquad v(0)=h .
\end{equation}
Here $v$ denotes a density difference in physical space.
The local construction in Section~\ref{sub:evolution} applies.
As long as $Y$ is close to $\cO$ in $\cY_0$ for differences
and $v$ is small in $H^2\cap L^1$, \eqref{eq:mean} holds.
Indeed one can start at a nearby phase at the beginning of each
successive interval of length $T$. Bounded-time dependence gives
the first bound there with the chosen $\delta_1$ and one incomplete
period costs a constant. The second follows from Sobolev embedding
and uniform tails of the periodic family of profiles. Thus one
fixed $k$ works throughout the neighbourhood.

With the actual coefficients prescribed, combine positivity and
$L^1$ contraction with \eqref{eq:absorption}. The total surviving
mass at $t$ from a unit point source at $x$ is bounded by
$\min(1,C e^{\nu|x-d|-\gamma t})$. Integrating against $|h|$ gives
for $0<\lambda<\gamma$ in \eqref{eq:envelope},
\begin{equation}\label{eq:vbound}
           \|v(t)\|_1+\|v(t)\|_{H^2}\le C L(t;H).
\end{equation}
For the $H^2$ term use the mild estimate on $t\le2$ and
\eqref{eq:smooth} from $t-1$ for $t\ge2$. The spatial derivatives
of $c$ are then bounded on the last unit interval by smoothing
the polynomial system for $n,v$. We used
$L(t-a;H)\le e^{\lambda a}L(t;H)$ for $0\le a\le t$.

\step{2}{Compensation at fixed mass}
Fix a smooth nonnegative compactly supported $\zeta$ of integral
one. Put $I(t)=\int_\R v$, $m=n-v$, $b=m+I\zeta$, $Z=(b,E)$.
Then $\dot I=-\int k v$, $I(0)=0$ and $Z$ has the original
mass. Since $n(1-n)-m(1-m)=v(1-2n+v)$, the equation for $Z$
equals \eqref{eq:system} with the following additional terms in
$b_t,\dot E$, respectively,
\begin{equation}\label{eq:forced}
 \begin{aligned}
 f+\p_x g&=k v+\dot I\zeta-\eps I\zeta''
          +\p_x\!\left(F(E)[m(1-m)-b(1-b)]\right),\\
 f_E&=-\frac{4\beta}{\eta}\int_{-\infty}^0(v-I\zeta)\dd x .
 \end{aligned}
\end{equation}
The functions $f,g$ are supported in a fixed compact interval.
Their $H^2$ and weighted $L^1$ norms and $|f_E|$ are $O(L(t;H))$
by \eqref{eq:vbound}. In particular $Z$ starts in the weighted
space relative to $\Phi(\theta_0)$ with difference $(0,e)$.
While it stays in a small weighted neighbourhood, on any fixed
time interval of length at most $L_0$ the mild estimates give
\begin{equation}\label{eq:forcedflow}
 \sup_{0\le a\le L_0}\|Z(l+a)-S(a)Z(l)\|_{\cY_\nu}
             \le C_{L_0} L(l;H) .
\end{equation}
Indeed $L$ is nonincreasing, and the heat derivative acting on
$g$ costs an integrable factor $C(a-s)^{-1/2}$ as for the
difference of the two fluxes. The estimate also holds on any
available shorter interval. The local weighted construction
agrees with the unweighted one by uniqueness.

Let $D(t)$ be the distance of $Z(t)$ from $\cO$ in $\cY_\nu$.
Fix $L_0$ large and then decrease $\lambda>0$ so
$C e^{-\gamma_0 L_0}\le e^{-2\lambda L_0}$ in
\eqref{eq:weighted}. Applying that estimate from a minimizing
phase and using \eqref{eq:forcedflow} gives
\[
         D(l+L_0)\le e^{-2\lambda L_0}D(l)+C_{L_0}L(l;H).
\]
As $D(0)\le|e|$, summation using the time shift inequality for
$L$ and bounded-time dependence on the last interval give
\begin{equation}\label{eq:corebound}
                    D(t)\le C L(t;H).
\end{equation}
Together with \eqref{eq:vbound} this proves \eqref{eq:envelope}.
All neighbourhood assumptions improve strictly for small
$\|H\|_{[0]}$ since $L(t;H)\le\|H\|_{[0]}$, so the estimates
continue for all time. Decrease $\lambda$ further if necessary
in \eqref{eq:weighted}.

\step{3}{Convergence of phase}
The map $\theta\mapsto\Phi(\theta)$ on the time circle is an
injective immersion into $H^2\times\R$ for differences. Indeed
a repeated point would give a shorter period, and a zero tangent
would give an equilibrium. Compactness and a local linear functional
nonzero on the tangent give a Lipschitz inverse on the image for
circular distance. For each $j\ge0$ choose a minimizing phase
$\theta_j$ for $Z(jL_0)$. By \eqref{eq:corebound},
\eqref{eq:forcedflow} and finite-time dependence,
\[
 \sup_{0\le a\le L_0}
 \|Z(jL_0+a)-\Phi(\theta_j+a)\|_{\cY_\nu}\le C L(jL_0;H).
\]
Thus $\theta_{j+1}-\theta_j-L_0$ can be lifted with absolute
value at most $C L(jL_0;H)$. These bounds are summable for
$\|H\|_{[1]}<\infty$, since the integral in $t$ of the minimum
in \eqref{eq:envelope} is $(1+\nu|x-d|)/\lambda$.
This proves convergence to a fixed translate for $Z$ and then
for $Y$. Finally
\[
 \min(1,e^{\nu|x-d|-\lambda t})
       \le C_p (1+t)^{-p}(1+|x-d|)^p .
\]
Dominated convergence gives the asserted little-oh estimate for
each datum.
\end{proof}

\subsection{Lower bounds and loss of stability in the Sobolev norm}
A distant positive perturbation can be balanced by a deficit
near the front. As long as the outer mass has not returned, the
deficit is detectable on a fixed compact interval, even after
minimization over phase.

\begin{proof}[Lower bounds in \thm{thm:stability}]
Take a smooth probability density $\psi$ supported on $[-1,1]$
and let $\psi_X(x)=\psi(x-d+X)$. Use the same $\zeta$ as in
\eqref{eq:forced} and start from $\Phi(0)$ with zero field
perturbation and
\begin{equation}\label{eq:packet}
             h=m(\psi_X-\zeta),\qquad m>0 .
\end{equation}
For large $X$ and small $m$ the data are physical by strict
positivity on the support of $\zeta$ and decay of the left tail.
Fix $K$ large enough to include the supports of $k,\zeta$ in
$J_K=[d-K,d+K]$. In the actual evolution of \eqref{eq:exterior},
$u=U_k(t,0)\psi_X$ has
\[
 \int e^{x-d}u(t,x)\dd x\le e^{1-X+C_0t},\qquad
 C_0=\eps+\sup|c|+1 .
\]
This follows by testing with $e^{x-d}$. Consequently both
$\int_{J_K}u$ and $1-\int u=\int_0^t\int k u$ are bounded by
$C_K e^{-X+C_0 t}$. The $L^1$ norm of
$U_k(t,0)\zeta$ is $O(e^{-\gamma t})$ by \eqref{eq:absorption}.
Here and below the constants are uniform over the small
neighbourhood fixed in the proof of \eqref{eq:vbound}.

Choose $X=C_1(1+t)$ for the time $t$ under consideration, with
$C_1>C_0$ fixed. Thus $I(t)=m(1+o(1))$ and
$\int_{J_K}|v|=o(m)$ for fixed $K$ as $t\to\infty$.
Let $\theta$ minimize the $\mathcal H$ distance of $Y(t)$ to
the orbit and $\varphi$ minimize the weighted distance of $Z(t)$.
By \eqref{eq:envelope} and \eqref{eq:corebound},
$\|\Phi(\theta)-\Phi(\varphi)\|_{\mathcal H}\le C m$.
Here $\|v(t)\|_{H^2}+|I(t)|\le C m$ by \eqref{eq:vbound}.
The Lipschitz inverse on the orbit and smoothness in $\cY_\nu$
then imply $\|Z(t)-\Phi(\theta)\|_{\cY_\nu}\le C m$.
Since their masses agree,
\begin{equation}\label{eq:compactdeficit}
 \left|\int_{J_K}(n(t)-n_p(\theta))\dd x+I(t)\right|
 \le\int_{J_K}|v|+C e^{-\nu K}m .
\end{equation}
Choose $K$ once so the last coefficient is below $1/4$, and
then take $t$ large. By Cauchy--Schwarz the $\mathcal H$
distance is at least $m/(2\sqrt{2K})$. Since
$\|(h,0)\|_{[p]}\le C_p m(1+X)^p$, choosing
$m=c_p'\delta(1+X)^{-p}$ proves \eqref{eq:sharp}.

For any positive function $\sigma(t)\to0$ we can take a single
datum with arbitrarily small $[0]$ norm for which the distance
is not $O(\sigma(t))$. Sum \eqref{eq:packet} with
$m_j=m_*2^{-j}$ and $X_j=C_1(1+t_j)$, $j\ge1$.
Choose increasing $t_j\to\infty$ so the distant supports are
disjoint, $\sigma(t_j)\le m_j^2$
and the contributions of all earlier packets to $L(t_j;H)$
are at most $m_j^2$. This is possible by their compact supports. The sum is
physical and small in $\|\cdot\|_{[0]}$ for small $m_*$.
With the actual velocity fixed, linearity of $U_k$ and the
survival estimate used for \eqref{eq:vbound} give the same
$O(m_j^2)$ bound in $L^1$ for their surviving parts.
All packets with index at least $j$ obey the preceding
exponential moment estimate uniformly at $t_j$. Hence
\eqref{eq:compactdeficit} applies with $m=\sum_{l\ge j}m_l$,
up to $O(m_j^2)$. This proves the assertion.

Finally take time zero at a minimum of $E_p$ and keep its field
value. For fixed small $a>0$ use the initial densities
\[
 n_L=(1-a/L)n_p(0)+(a/L) N((x-d)/L) .
\]
They are smooth, strictly increasing, complement symmetric about
$d$ and have the same mass. The $H^2$ difference is
$O(a L^{-1/2})$ and the $L^1$ difference is $O(a)$. But their
observations tend to $s_p(0)+4a\int_{-\infty}^0 N$.
Evolve $s$ as an additional scalar by \eqref{eq:sphysical}.
The extended system is locally continuous in $H^2\times\R^2$
for differences, by the heat integral construction and continuity
of both traces. For each $L$ it agrees with the original solution.
In the limit the initial field derivative is strictly negative,
whereas $\dot E_p(0)=0$. At a fixed short positive time the
limiting field is strictly below the minimum on the orbit.
This gives Lyapunov instability in $\mathcal H$.
\end{proof}

At $d=0$ these last data meet the symmetry and monotonicity
conditions of \cite[Assumption~2.3]{bbh}. They meet any fixed
slope cap admitting $n_p(0)$ at the field minimum, for $L$ large,
since $\|n_L'\|_\infty\le(1-a/L)\|(n_p)_x(0)\|_\infty+a/(2L^2)$.
Thus even minimization over the final phase cannot give a uniform
bound by the initial Sobolev and field errors on such a class.

%% file: manuscript/basin.tex
\section{The basin of the periodic front}\label{sec:basin}
We finish the proof of \thm{thm:classification}. For $S<\slo$,
Sections~\ref{sec:passages}--\ref{sec:bounds} and
\prop{prop:discomp} show that every limit set either consists
of the equilibrium or contains $\cO$. In the latter case
\thm{thm:stability} gives convergence in distance once the
trajectory enters a sufficiently small neighbourhood. The periodic
basin is open in both topologies by continuity into $\cX_d$ at
positive time. For density we must rule out an open set of data
converging to the equilibrium.

\subsection{Unstable directions at the equilibrium}
At the equilibrium $Y_e=(n_e,E_e)$ of \eqref{eq:stroots} the
primitive of a zero-mass density variation can be reduced to a
heat equation. This gives an explicit scalar response to the field.

\begin{proposition}\label{prop:eqspace}
The linear time-one map at $Y_e$ in $\cY_0$ has exactly two
multipliers of modulus greater than one, both real and simple.
All trajectories remaining sufficiently close to $Y_e$ at
every nonnegative integer time start on a Lipschitz graph over
a closed subspace of codimension two.
\end{proposition}

\begin{proof}
We compute the scalar response, count the growing modes and
construct the graph.

\step{1}{The scalar response}
Put $k=k(s_e)$, $c_e=k/2$, $\alpha_e=\beta R'(E_e)>0$.
These quantities are bounded above and away from zero for the
fixed mass. The linearized equations are
\[
 \begin{aligned}
 h_t&=\eps L h+7e\phi,&
 \phi&=[n_e(1-n_e)]_x,\qquad C h=4\int_{-\infty}^0 h,\\
 L h&=h_{xx}-k[(1-2n_e)h]_x,&
 \eta\dot e&=\alpha_e e-\beta C h .
 \end{aligned}
\]
The scalar semigroup $e^{\tau L}$ is bounded on the density
part of $\cY_0$ by $L^1$ contraction and smoothing after one unit.
To evaluate it on $\phi$, for $h_\tau=L h$ put
$Q=\cosh(c_e(x-d))\int_{-\infty}^x h$. Direct differentiation
gives $Q_\tau=Q_{xx}-c_e^2 Q$. For $h(0)=\phi$ the initial
$Q$ is $\frac14\sech(c_e(x-d))$. Conversely the heat evolution
gives the required density by differentiating $Q/\cosh(c_e(x-d))$.
With $G_\tau^{\rm h}$ the heat kernel of diffusivity one, put
\[
 b(\tau)=C e^{\tau L}\phi
 =\frac{e^{-c_e^2\tau}}{\cosh(c_e d)}
     \big[G_\tau^{\rm h}*\sech(c_e\,\cdot)\big](d) .
\]
Then $b(0)=\sech^2(c_e d)=:B_e$ and $b'(\tau)<0$, since
$(\p_{xx}-c_e^2)\sech(c_e x)=-2c_e^2\sech^3(c_e x)$.
All fixed derivatives of $b$ satisfy uniform exponential bounds.
The transform $J(z)=\int_0^\infty e^{-z\tau} b(\tau)\dd\tau$
does not vanish for $\Re z\ge0$. Indeed
$zJ(z)=B_e+\int e^{-z\tau}b'(\tau)\dd\tau$ and the integral has
modulus strictly smaller than $B_e$ for $z\ne0$ in this half-plane.
At zero $J(0)>0$. By two integrations by parts
$J(z)=B_e/z+O(|z|^{-2})$ at infinity in a slightly larger half-plane.
Uniformly for $\Re\lambda>0$, compactness of the range of
$c_e$ and continuity therefore give
\begin{equation}\label{eq:trans}
 J_\eps(\lambda)=\eps^{-1}J(\lambda/\eps)\ne0,\qquad
 1/J_\eps(\lambda)=\lambda/B_e+O(\eps).
\end{equation}

\step{2}{Counting the growing modes}
In $\Re\lambda>0$,
$C(\lambda-\eps L)^{-1}\phi=J_\eps(\lambda)$.
Consequently the eigenvalue equation reduces to
\begin{equation}\label{eq:eqdet}
       (\alpha_e-\eta\lambda)/J_\eps(\lambda)-7\beta=0 .
\end{equation}
Every root gives a one-dimensional eigenspace since
$h=7e(\lambda-\eps L)^{-1}\phi$. The inhomogeneous
resolvent is obtained by the same substitution with an added
right side, so a simple root gives a simple pole. After
multiplication by $B_e$ the left side of \eqref{eq:eqdet} is
\[
  \lambda(\alpha_e-\eta\lambda)-7\beta B_e
                       +O(\eps)|\alpha_e-\eta\lambda|
\]
in the sense of an analytic error bounded by the last term.
The quadratic has simple positive roots
$7\beta B_e/\alpha_e+O(\eta)$ and $\alpha_e/\eta+O(1)$.
Choose disjoint circles of a fixed
small radius about them in the right half-plane. On their boundaries
the quadratic is bounded away from zero uniformly and the error
is small, giving one root inside each by Rouché's theorem.
There are no other zeros. In fact the quadratic divided by
$\alpha_e-\eta\lambda$ is bounded away from zero off the two disks.
To see this, factor the quadratic and divide the product of the
distances to the roots by $|\lambda-\alpha_e/\eta|$. The latter
is at most the distance to the larger root plus a fixed constant.
At the pole the determinant itself is nonzero. The two roots are
real by conjugation, simple also as operator eigenvalues since the
resolvent has simple poles and each eigenspace is one-dimensional.
The time-one map differs by a norm limit of finite-rank
operators from the diagonal map with blocks $e^{\eps L}$ and
zero. Indeed in the density use variation of constants with
the continuous family $e^{(1-l)\eps L}\phi$, $0\le l\le1$, and
bounded scalar inputs. The resolvent argument in the proof of
\prop{prop:spectrum} applies outside every disk of radius
greater than one. The finite-dimensional spectral subspace at
any such eigenvalue is invariant under the continuous semigroup
by commutation. On that subspace the semigroup is a matrix
exponential whose exponents satisfy \eqref{eq:eqdet}. This
proves the count and simplicity for the time-one map.

\step{3}{The graph}
Write the local time-one map on $\cY_0$ as
$P u=L_1 u+N_1(u)$ with $N_1(0)=DN_1(0)=0$. Denote by $L_-$
and $L_+$ the restrictions to the complementary and unstable spectral
subspaces, with projections $\pi_-,\pi_+$. Choose numbers
$r_-<r_+$ strictly between the complementary spectral radius and
the smaller unstable multiplier, with $r_+>1$.
For $n\ge0$ the spectral radius formula gives
$\|L_-^n\|\le C r_-^n$, $\|L_+^{-n}\|\le C r_+^{-n}$.
For any $r_-<r_0<r_+$ the equations
\begin{equation}\label{eq:graph}
 \begin{split}
 u_n={}&L_-^n v+\sum_{l<n}L_-^{n-1-l}\pi_- N_1(u_l)
          -\sum_{l\ge n}L_+^{n-1-l}\pi_+ N_1(u_l),
 \qquad v=\pi_-u_0
 \end{split}
\end{equation}
are contractive in the norm $\sup_{n\ge0}r_0^{-n}\|u_n\|$ if the
nonlinear term has sufficiently small Lipschitz constant, by the
two geometric sums. Take $r_0>1$ and multiply $N_1$ by
a scalar cutoff of $\|u\|$ equal to one on a small ball and zero
outside twice that ball. Its Lipschitz constant tends to zero with
the radius. Every sequence remaining in the small ball satisfies
\eqref{eq:graph} by iteration in the two directions. The unique
solution for given $v$ depends Lipschitz continuously on $v$, so
$u_0$ lies on the claimed graph.
\end{proof}

\subsection{Density of the periodic basin}
The graph in \prop{prop:eqspace} constrains trajectories after
entry. Pulling this constraint back to initial data needs care
because parabolic solution operators need not have a bounded inverse.
We use a dense-range property only at a dense class of smooth
physical data.

\begin{lemma}\label{lem:dense}
Suppose a physical datum is strictly between zero and one and is
smooth with exponential tails, including all spatial derivatives.
At any fixed positive time of existence the differential of the flow
on smooth compactly supported density variations of integral zero and
arbitrary field variations has dense range in $\cY_0$.
\end{lemma}

\begin{proof}
Fix the time $L>0$. The forward variational equation is
\eqref{eq:physicalvar} with the solution in place of the periodic
front. Write $V=A(1-2n)$, $\phi=[n(1-n)]_x$. The coefficients have
bounded spatial derivatives, and $\phi$ with all fixed spatial
derivatives is uniformly exponentially localized on this finite
interval by \secant{sub:evolution} and the initial bounds.
A functional annihilating the range extends to the unconstrained
space and is represented by $p_0\in H^{-2}+L^\infty$ and a field
coefficient $q_0$. This representation follows by extension from
the diagonal of $H^2\times L^1$. In increasing reversed time $l$
the adjoint evolution is
\begin{equation}\label{eq:adj}
 \begin{split}
 p_l&=\eps p_{xx}+V p_x-
  (4\beta q/\eta)\mathbf 1_{x\le0},\\
 q_l&=7\langle p,\phi\rangle+\beta R'(E) q/\eta ,
 \end{split}
\end{equation}
where the coefficients are evaluated at $L-l$. Here the brackets
denote distributional pairing. Annihilation means $p(L)$ is constant
and $q(L)=0$. A constant density functional paired with zero field is itself
a solution because $\int\phi=0$. Subtract it, so the terminal pair
vanishes.

For completeness put $W=e^{-\sigma\sqrt{1+x^2}}$ with $\sigma>0$
smaller than the localization exponent of $\phi$.
The pair $U=(Wp,q)$ satisfies $U_l=-\mathcal A U+\mathcal B(l)U$
in the scale $H^j\times\R$ with
$\mathcal A=\operatorname{diag}(-\eps\p_{xx},0)$.
The remaining terms map $H^j\times\R$ boundedly into
$H^{j-1}\times\R$ for $-2\le j\le1$. This follows from bounded
logarithmic derivatives of $W$, from $\phi/W$ in $H^2$ and from
$W\mathbf 1_{x\le0}\in L^2$. Thus the heat integral defines the
adjoint starting in $H^{-2}\times\R$ and gives $H^1\times\R$ on
every interior time interval. One can gain half a derivative at a
time by convolution with $C(l-s)^{-3/4}$, starting each step at a
positive time. The adjoint identity follows by differentiating the
pairing away from the initial reversed time and using continuity
there in $H^{-2}\times\R$. The forward variations from the indicated
tests divided by $W$ are continuous in $H^2$ by the same heat
estimates, so this limiting pairing is valid.

We use the logarithmic convexity method of Agmon and Nirenberg
\cite{agmon}, giving the estimates for this coupled problem in the
Hilbert norm of $L^2\times\R$. We have
$\|\mathcal B U\|\le C(\|U\|+\|\mathcal A^{1/2}U\|)$.
Away from zero in time, $U_l,\mathcal A U$ are square-integrable
in time in that Hilbert space. This follows by testing the heat
equation against $\mathcal A U$, first with spectral cutoffs and
then passing to the limit using the $L^2$ source bound. Where
$\|U\|\ne0$ set $D=\langle\mathcal A U,U\rangle/\|U\|^2$.
Differentiating the quadratic forms, justified by the same cutoffs,
gives almost everywhere
\[
 \begin{split}
 D'&=\frac{-2\|(\mathcal A-D)U\|^2+
      2\langle(\mathcal A-D)U,\mathcal B U\rangle}{\|U\|^2}
          \le C(D+1),\\
 (\log\|U\|^2)'&\ge-C(D+1).
 \end{split}
\]
Thus a nonzero value at a positive time cannot be followed by a
zero in finite time. Since $U(L)=0$, continuity gives $U(0)=0$
after subtraction of the constant. The original functional vanishes
on the zero-mass space. This proves density by Hahn--Banach.
\end{proof}
\begin{proof}[Completion of the proof of \thm{thm:classification}]
Consider the sets of physical data
\[
 \mathcal F_N=\{Y(0)\mid\|Y(j)-Y_e\|_{[0]}\le\delta
                   \text{ for every integer }j\ge N\},
 \qquad N\ge1,
\]
where $\delta$ is smaller than the radius in \prop{prop:eqspace}.
They are closed in either topology since the flow at each positive
time is continuous into $\cX_d$, by
Section~\ref{sub:evolution}.
Every datum with equilibrium limit belongs to one of these sets.

If one set contained a relative open subset, we could take there
a smooth datum as in \lem{lem:dense}. Such data are dense in both
topologies. Indeed first mix in a small fraction of the initial sigmoid
$\tfrac12(1+\tanh(x-d))$, cut off the difference from that sigmoid
far out, smooth on the compact
part by convolution and restore the mass with a small fixed interior
bump. The mixture gives a positive margin on that bump and on
each compact interval before smoothing. Smooth compactly supported
zero-mass variations of both signs are now allowed for small
amplitudes. After $N$ time units the perturbed and unperturbed states
are on the graph in \prop{prop:eqspace}. Thus for their difference
$w$ we have $\|\pi_+w\|\le C\|\pi_-w\|$. Differentiating in any
allowed direction gives the same inequality for the derivative.
This contradicts \lem{lem:dense}, since the closed cone omits nonzero
vectors of the unstable space. Each $\mathcal F_N$ therefore has
empty interior. Both physical spaces are complete in their stated
metrics, so the Baire category theorem proves density of the periodic
basin.
\end{proof}

%% file: manuscript/shiftcheck.tex
\section{Dissipation for the cubic at displaced mass}\label{sec:shiftcheck}

We prove \prop{prop:massform}. The difficulty in
\eqref{eq:schurmass} is that the pressures at which we must
estimate the change of shifts range over the entire profile.
Also, the pressure $c$ defined by the two integrals need not
occur in the interior $[0,z]$. We estimate the interior response
as a function of $pB(y)D$. In the exterior the same dependence
gives a comparison of the two tail lengths $W,W_*$. We then
estimate $|p_0-c|$ by the exterior gradient, separately on the
two sides of the interior range. The resulting scalar estimates
can be verified uniformly in \eqref{eq:massrange}.

\subsection{Observation positions and trial profiles}
We retain the scaled variables of \secant{sub:allmasses}.
At $s=\slo+t\Delta s$ write $x_t=D_s/D$,
$\xi_s=\operatorname{arctanh} z_s$. First we give bounds
on $x_t,\xi_s$ which use only $a,z$ and $t$. Define
\begin{equation}\label{eq:massshiftbounds}
 \begin{aligned}
 L(t)&=\tfrac12\left(A_t+\sqrt{A_t^2+4ta/z}\right),
     & A_t&=t+a(z-1/z),\\
 U(t)&=\tfrac12\left(t+2a+\sqrt{t^2+4at}\right),
     & D_0&=L(1),\quad D_1=U(1).
 \end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:masspositions}
 \begin{gathered}
 L(t)\le D_s\le U(t),\qquad D_0\le D\le D_1<1.79,\\
 \max\{t,L(t)/D_1\}\le x_t\le
 \min\left\{1-\frac{1-t}{D_1},\frac{t}{B(z)D_0},\frac{U(t)}{D_0}\right\},\\
 \frac{a}{a/z+Dx_t}\le z_s,\qquad
 \xi_s\le\min\left\{X,\tfrac12\operatorname{arsinh}(2a/t),
                    \operatorname{arcosh}\sqrt{Dx_t/t}\right\}.
 \end{gathered}
\end{equation}
At $t=0$ use just $X$ on the right of the last bound.
Indeed for an upward shift $q$ denote the crossing by $\zeta(q)$.
Since $\int_0^y v\le ay/z$ for $y\le z$, we have
\[
 \frac{a}{a/z+q}\le\zeta(q)\le\min\{z,a/q\},\qquad
 t=D_s-\int_0^{D_s}\zeta(q)^2\dd q .
\]
The last equality follows from \eqref{eq:potentialobs}.
Integration of the lower bound on $\zeta^2$ gives $L$, increasing
in $a,z,t$. For $D_s\ge a$ use the integral of $\min(1,a/q)^2$
to get $D_s\le t+2a-a^2/D_s$. For $D_s<a$ we already have
$D_s<U(t)$ at $t>0$. The function $t\mapsto D_s$ is concave,
with derivative decreasing from $1/B(z)$ to $1/B(z_h)\ge1$.
This proves the bounds on $x_t$ and gives $t\le D_s B(z_s)$.
The remaining bound follows as in \eqref{eq:crossdist}, with
$a$ in place of $0.45$. In particular
\begin{equation}\label{eq:atomdist}
 0\le \xi_s-\xi_h\le a(1-t)/t=:d_t\le0.72
             \qquad(t\ge0.387).
\end{equation}

\paragraph{Dependence on pressure.}
The expectation in \eqref{eq:Vtest} is with respect to the
probability having density proportional to $\widehat w(t)$
in $x=x_t$. With $v_0=V(y,p)/D$, put
\begin{equation}\label{eq:dimensionless}
 \begin{aligned}
 \ell&=\log(1+1/v_0),&
 g&=pB(y)D=\mathbb E_{\mathbf D}\frac1{v_0+x},\\
 \phi(x)&=\frac{v_0(1-x)}{v_0+x},&
 A&=\mathbb E_{\mathbf D}\phi=v_0(1+v_0)g-v_0 .
 \end{aligned}
\end{equation}
Thus $\phi(x_t)=(q_s-q_h)/(q_l-q_h)$ in \eqref{eq:Vtest}.
For a uniform distribution in $x$, the expectations are $\ell$
and $A_0=v_0(1+v_0)\ell-v_0$ respectively.

We use $m_w,n_\pm,V_\pm$ of \secant{sub:avdissipation}.
By \eqref{eq:splitW} the unnormalized density in $x$ is the sum
of the constant $m_w$, contributions $n_-(t)\dd t$ on
$[0,x_t]$ and contributions $n_+(t)\dd t$ on $[x_t,1]$.
The first two give means of decreasing functions at least as
large as their uniform means. The last has total mass at most
$\int n_+(1-t)\le0.023$ by \eqref{eq:dissspeed}.
In particular, writing $a_0=0.525/(0.525+0.023)>0.958$, we have
\begin{equation}\label{eq:pressurerange}
 \begin{gathered}
 \mathbb E_{\mathbf D}D_s\le
   D\left(\tfrac12+\frac{0.023}{2m_w}\right)\le0.525D=:M_D,
 \qquad M_D<0.95,\\
 A\ge a_0 A_0,\qquad a_0\ell\le g\le
  \ell+0.2\max_{0\le x\le1}\{\log(1+x/v_0)-x\ell\}=:g_H(\ell).
 \end{gathered}
\end{equation}
For the upper bound on $g$, integrate the excess of
$(v_0+x)^{-1}$ over $\ell$ from zero to $x_t$ and use
$V_-/m_w\le0.2$. The maximum is attained at $x=1/\ell-v_0$.
At fixed $x$ the excess integral increases with $\ell$. Its
value and first derivative vanish at $\ell=0$ and its second
derivative is $u(1-u)$ with $u=xe^\ell/(1-x+xe^\ell)$.
Consequently a second increasing upper bound for $g$ is
\begin{equation}\label{eq:pressurealternative}
 \widetilde g_H(\ell)=\ell+0.2\min\{\ell,\ell^2/8\}.
\end{equation}

For a fixed shift distribution, $b(g)=pB(y)V(y,p)$ is
nonincreasing. Indeed
\begin{equation}\label{eq:responsederivatives}
 \frac{V}p\le -V_p=\frac{B}{\mathbb E_{\mathbf D}q_s^2}
        \le\frac1{Bp^2},
\end{equation}
where the first inequality follows from $Vq_s^2\le q_s$.
By Jensen's inequality and \eqref{eq:pressurerange}--%
\eqref{eq:pressurealternative},
\begin{equation}\label{eq:productbounds}
 \begin{gathered}
 \max\left\{1-0.525g,\frac{g}{e^{g/a_0}-1}\right\}
 \le b(g)\le \min\left\{1,\frac{g}{e^{u(g)}-1}\right\},\\
 u(g)=\max\left\{g/1.2,\frac{2g}{1+\sqrt{1+0.1g}}\right\}.
 \end{gathered}
\end{equation}
We set $b(0)=1$. In particular
\begin{equation}\label{eq:massproduct}
 \begin{aligned}
 \frac{g_0(Y)}p-M_DY^2\le\mathcal M(p,Y)&\le\frac{g_0(Y)}p,\\
 p\big(\mathcal M(p,Y)-Y^2 V(1-Y,p)\big)&\le
 g_0(Y)-\frac{Y}{2-Y}\le\frac Y2
 \qquad(0\le Y\le1).
 \end{aligned}
\end{equation}
For the second line, integrate the difference
$V(1-U,p)-V(1-Y,p)$ using \eqref{eq:responsederivatives}
in the variable $pB$. The derivative of
$g_0(Y)-Y/(2-Y)-Y/2$ is $-Y^2/(2(2-Y)^2)$.

\subsection{The norm and sign of the interior response}
We need one-sided bounds in \eqref{eq:rankaverage} and
\eqref{eq:rankinterface}. The two atoms in \eqref{eq:lowresponse}
play different roles. The low atom multiplies $f(z)=0$,
and the high atom has positive sign. Separating the part
of the continuous measure close to the high atom gives
an estimate involving the small distance \eqref{eq:atomdist}.

Write $m_D=\int_0^1\widehat w(t)(-\dd\phi(x_t))$, where the
minus sign refers to the decrease of $\phi(x_t)$. Then
\begin{equation}\label{eq:denresponse}
 m_D=m_w+\int_0^1 n_-(t)(1-\phi(x_t))\dd t
            +\int_0^1 n_+(t)\phi(x_t)\dd t .
\end{equation}
At a fixed $p,y$ abbreviate $\mathcal R=\mathcal R_{p,y}$.
Write $e_s$ for evaluation at $z_s$ in integrals over $t$, and
$e_h$ for evaluation at $z_h$. In \eqref{eq:lowresponse},
$T a_p=(q_l-q_h)m_D$ in scaled units. Thus
\[
 m_D\mathcal R=w_h A e_h+
        \int_0^1(n_+-n_-)(\phi(x_t)-A)e_s\dd t .
\]
Separating $w_h=m_w+V_+$ gives
\begin{equation}\label{eq:massresponse}
 \begin{aligned}
 \mathcal R&=\int e_s\dd P-\int e_s\dd N+
             \frac A{m_D}\int_0^1 n_+(t)(e_h-e_s)\dd t,\\
 P&=\beta_0\delta_1+
     \big(n_+\phi(x_t)+n_-(A-\phi(x_t))_+\big)\dd t/m_D,\qquad
 \beta_0=m_w A/m_D,\\
 N&=n_-(\phi(x_t)-A)_+\dd t/m_D .
 \end{aligned}
\end{equation}
The measures $P,N$ here are positive measures on $[0,1]$.

\paragraph{Green function.}
Let $\mathcal G$ be the Green function for
$-\p_\xi^2+\sech^2\xi$ on $[0,X']$ with Neumann condition at zero
and Dirichlet condition at $X'$, using the extension
specified before \eqref{eq:rankupper}.
With $P_0,Q_0$ solving $u''=\sech^2\xi\,u$,
\begin{equation}\label{eq:greenmass}
 \begin{gathered}
 P_0(0)=1,\quad P_0'(0)=0,\qquad
 Q_0(X')=0,\quad Q_0'(X')=-1/P_0(X'),\\
 \mathcal G(x,y)=P_0(\min(x,y))Q_0(\max(x,y)).
 \end{gathered}
\end{equation}
We allow $X'=X$. The kernel in \eqref{eq:greenmass} is the
dual pairing of evaluations in the $\xi$ coordinate. It is
nonnegative, and $P_0$ increases while $Q_0$ decreases.
Since $P_0'Q_0-P_0 Q_0'=1$, the diagonal is Lipschitz with
constant one. So are $s\mapsto\mathcal G(s,y)$ and
$s\mapsto\mathcal G(s,y)-\mathcal G(s,x)$. Indeed each
one-sided derivative of a single column at $s$ lies in
$[P_0(s)Q_0'(s),P_0'(s)Q_0(s)]$.
For evaluations $e,e'$ at $x,y$ in this coordinate,
\begin{equation}\label{eq:greendistance}
 \|e-e'\|^2=\mathcal G(x,x)+\mathcal G(y,y)-2\mathcal G(x,y)
 \le |x-y|
\end{equation}
by integrating the derivative of the test function.

Put $G_s=\mathcal G(\xi_s,\xi_s)$ and
$G_{hs}=\mathcal G(\xi_h,\xi_s)$. For a measure $P$ in
\eqref{eq:massresponse} write
\[
 P_m=\int\dd P,\qquad P_g=\int\sqrt{G_s}\dd P,\qquad
 P_r=\int P_0(\xi_s)\dd P ,
\]
and similarly for $N$. The last term of \eqref{eq:massresponse}
has norm at most $B_1$ and pairing with any evaluation or
difference of evaluations of absolute value at most $B_2$, for
\[
 B_1=\frac A{m_D}\int n_+\sqrt{d_t}\dd t,\qquad
 B_2=\frac A{m_D}\int n_+d_t\dd t .
\]
The integrals are over the support of $n_+$. Two upper bounds
for the norm $J=\|\mathcal R\|$ are
\begin{equation}\label{eq:greenupper}
 \begin{aligned}
 J&\le\sqrt{P_g^2+N_g^2}+B_1,\\
 J^2&\le P_g^2+B_1^2+2(P_m+N_m)B_2+
     \int(N_m G_s-2\beta_0 G_{hs})_+\dd N .
 \end{aligned}
\end{equation}
Indeed the cross term between the measures is nonpositive
in the square. For the second inequality retain the high atom
in this cross term and use
$\|\int e_s\dd N\|^2\le N_m\int G_s\dd N$.

To control the possible negative pairing put
$u=N_r/P_0(\xi_h)-\beta_0$. Then for any $x\in[0,z]$,
\begin{equation}\label{eq:greensign}
 -\langle \mathcal R,e_x\rangle\le
 \min\{u_+G_h+B_2,(u+1.5B_2)_+ G_h\}.
\end{equation}
In fact $\mathcal G(\xi_s,\cdot)\le
 P_0(\xi_s)\mathcal G(\xi_h,\cdot)/P_0(\xi_h)$ since
$\xi_s\ge\xi_h$. The second bound in \eqref{eq:greensign}
uses $P_0'/P_0\le1$ and $e^{d_t}-1\le1.5d_t$ on the support
of $n_+$. For $\xi=\operatorname{arctanh}y$ in the interior,
$G_\xi=\mathcal G(\xi,\xi)$, we have
\begin{equation}\label{eq:greenpositive}
 \langle\mathcal R_{p,y},e_y\rangle\le
 \min\{J\sqrt{G_\xi}, P_mG_\xi+B_2,P_r Q_0(\xi)+B_2\}.
\end{equation}
Here each kernel column has its maximum on the diagonal.
The estimates with $P_r,N_r$ use only upper bounds on the
values of $P_0$ at observation positions and a lower bound at
$\xi_h$.

\subsection{Comparison of the two exterior lengths}
We estimate \eqref{eq:tailcoefficient} with $p=h(1-Y)$ varying
in the integral. A bound using $W,W_*\le\rho$ alone would
give a divergent integral at zero. The comparison below involves
only integrals of the trial pressure at a single fixed value
of $p$.

Let $P_c$ solve $\mathcal M(P_c,\rho)=\delta$. Choose $k>0$
with $\mathcal M(k/\rho,\rho)\le\delta$, so $P_c\le k/\rho$.
Let $Q$ be a positive nonincreasing minorant on $[0,1]$ of
\begin{equation}\label{eq:minorant}
 \frac{k}{\rho}\,2\rho t V(1-\rho t,k/\rho)
     =\frac{b(kDt(2-\rho t))}{1-\rho t/2}.
\end{equation}
Write $t=Y/\rho$ temporarily. For $0\le e\le1$ put
$L(e)=\int_{1-e}^1 Q$. For each $t$ take $e_-(t),e_+(t)$ to
be the largest $e$ satisfying the respective inequalities
\begin{equation}\label{eq:twoexcesses}
 \begin{aligned}
 L(e)&\le
 \left[k\min\left\{\frac{C g_0(\rho t)}{\rho^2}-t^2,
                              \frac a{1-\rho}\right\}
              -\int_0^t Q\right]_+,\\
 L(e)&\le t/2 .
 \end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:exteriordistance}
 -e_-(t)\le (W-W_*)/\rho\le e_+(t).
\end{equation}

\begin{proof}
If $W<W_*$, replace $p$ by $\min(p,P_c)$ in both lengths
with $G$ fixed. For $p>P_c$ this keeps $W_*=\rho$ and can
only decrease $W$. Denote the new pressure by $p'$ and the
corresponding lengths by $W',W_*'$. Then
\[
 \mathcal M(p',W_*')-\mathcal M(p',W')
 \le \delta_Y-\mathcal M(p',Y).
\]
We have $\delta_Y\le\min\{\delta,Cg_0(Y)-Y^2\}$ by
\eqref{eq:massceil}. Multiplying by $k/\rho^2$, we can
bound the integrals from below by those of $Q$ in the scaled
variable since $p'\le k/\rho$. Among intervals of a given
length the rightmost has least integral. This proves the
first bound in \eqref{eq:exteriordistance}.

If $W>W_*$ then $p<P_c$ and $\mathcal M(p,W_*)=\delta$.
Since $pV(y,p)$ is nonincreasing, we now have
\[
 \begin{aligned}
 L((W-W_*)/\rho)
 &\le (p/\rho)(\mathcal M(p,W)-\mathcal M(p,W_*))\\
 &\le (p/\rho)(\mathcal M(p,Y)-\delta_Y)\le t/2 .
 \end{aligned}
\]
Indeed $\delta_Y\ge Y^2 v(1-Y)=Y^2 V(1-Y,p)$ and
\eqref{eq:massproduct} applies.
\end{proof}

When $W\le W_*$ the maximum of
$\sqrt W(W_*-W)$ subject to the bounds just obtained is
at most $\rho^{3/2}e\sqrt{1-e}$ with
$e=\min\{e_-(t),2/3\}$. For $W\ge W_*$ the corresponding
upper bound is $\rho^{3/2} e_+(t)$. Using $Y^2/\sqrt W\le Y^{3/2}$
gives
\begin{equation}\label{eq:tailboundT}
 4\mathcal T^2\le\rho^2\int_0^{r/\rho}
 \frac{(\max\{e\sqrt{1-e},e_+(t)\}+t^{3/2})^2}
      {(2-\rho t)t^2}\dd t .
\end{equation}
Both functions in \eqref{eq:twoexcesses} are $O(t)$ at zero
at each fixed mass.

\subsection{Pressure outside the interior range}
We next prove the estimates for $\alpha$ in \eqref{eq:alphabound}.
The actual exterior length is $r=1-z$. We vary the pressure $p$ at
fixed shifts $\mathbf D$ and choose $r(p)$ to keep the interior
integral equal to $a$. We list its constraint alongside the two
exterior constraints from \eqref{eq:trialmass}--\eqref{eq:capped}.
\begin{equation}\label{eq:trialradius}
 \begin{gathered}
 \begin{array}{lcl}
 \text{Trial length }u & \text{Defining constraint} & \text{Cap}\\ \midrule
 1-Z^*(p) & \mathcal M(p,u)=\delta & W_*(p)=\min\{\rho,u\}\\
 W_{\rm raw} & \mathcal M(p,u)-\mathcal M(p,Y)=\delta-\delta_Y
     & W=\min\{\rho,u\}\\
 r(p) & \int_0^{1-u} V(y,p)\dd y=a & \text{none}
 \end{array}\\
 \mathfrak m(p)=\mathcal M(p,r(p)),\qquad
 r_c=r(c)=1-Z^*(c),\qquad \mathfrak m(c)=\delta .
 \end{gathered}
\end{equation}
The positive function $r(p)$ is well defined
in $(0,1)$ by \eqref{eq:Vbounds}. By \eqref{eq:responsederivatives},
\[
 -r'(p)V(1-r(p),p)\ge a/p,\quad
 -r'(p)\ge a r(p)(2-r(p)),\quad
 -p \mathfrak m'(p)\ge \mathfrak m(p)+2ar(p).
\]
In the case $p_0<c$ we have $h\le p_0$ in the interior and thus
$r\ge r(p_0)\ge r_c$. If $p_0>c$ we have $h\ge p_0$ and
$r\le r(p_0)\le r_c$. Hence $r(p)\le\rho$ between $p_0$ and $c$.
Since $p \mathfrak m(p)\le r(p)/(1-r(p)/2)$ by \eqref{eq:massproduct},
on this interval
\begin{equation}\label{eq:pressuregrowth}
 -(\log r(p))'\ge\gamma,\qquad
 -(\log \mathfrak m(p))'\ge 1/p+\gamma,\qquad \gamma=a(2-\rho).
\end{equation}

We use the following local notation in both cases,
\begin{equation}\label{eq:pressuregap}
 \begin{gathered}
 p=p_0,\quad t=\frac{|p-c|}{p},\quad \sigma=\frac{N_o}p,\quad
 j=1-r/2,\quad b_1=\gamma p,\quad q=\frac{\delta p j}r,\\
 F_1=\mathcal M(p,r)\frac{p j}r,\quad U_1=\frac{j g_0(r)}r,\qquad
 U_1-M_D p j r\le F_1\le U_1\le1 .
 \end{gathered}
\end{equation}
There are also bounds on $h_l$, from $a/z\le v(z)\le\delta/r^2$
and \eqref{eq:productbounds},
\begin{equation}\label{eq:edgepressure}
 p_-:=\max\left\{\frac1C,\frac{r}{(2-r)(\delta+M_Dr^2)}\right\}
 \le h_l\le\frac{z}{ar(2-r)} .
\end{equation}
In both cases
$W_*(p')\ge\min(\rho,2(1-\exp(-p'\delta/2)))$
for any $p'>0$ by \eqref{eq:massproduct}.

\paragraph{A local bound for $W$.}
For $P>0$ we need an upper bound $W_m(P)$ for the lengths
$W(y,h(y))$ wherever $h(y)\le P$. Put
\[
 m=M_D P-1/4,\qquad d_1=P\delta+r/2 .
\]
We may always take $\rho$. If $4m d_1<1$ and $2mr<1$, use
\begin{equation}\label{eq:Wmaximum}
 W_m(P)=\min\{\rho,2d_1/(1+\sqrt{1-4m d_1})\},\qquad
 k_P^2=\frac{W_m(P)}{r(2-r)} .
\end{equation}
We use the same definition of $k_P$ when $W_m(P)=\rho$.
Indeed for $Y\le u\le W$, $p'=h(1-Y)\le P$,
\[
 \begin{aligned}
 u-mu^2&\le p'\mathcal M(p',u)
 \le p'\big(\delta-\delta_Y+\mathcal M(p',Y)\big)\le d_1 .
 \end{aligned}
\]
Here $g_0(u)\ge u+u^2/4$ and the last bound follows from
\eqref{eq:massproduct}. If $m>0$ then $Y\le r<1/(2m)$ under
the additional conditions, so the whole interval is on the
side of the smaller root.

\paragraph{Case 1. The maximum is below $c$.}
Suppose $p=p_0<c$. By \eqref{eq:pressuregrowth},
\begin{equation}\label{eq:lowergap}
 r\ge r_c e^{b_1t},\qquad
 H:=F_1-q\ge q\big((1+t)e^{b_1t}-1\big)>0 .
\end{equation}
For $s=Y/r$ write $w(s)=(h(1-rs)/p-1)_+$, so $w(1)=0$.
By integrating \eqref{eq:responsederivatives} from $p$ to
$h(1-rs)$ on the positive set of $w$,
\[
 H\le\int_0^1\frac{w}{1+w}\dd s .
\]
In fact the factor $j/(1-rs/2)$ before the integrand is at
most one. With $k_\rho^*=\sqrt{\rho/(r(2-r))}$, integration by
parts and \eqref{eq:splitgradient} give
\[
 \int_0^1 w=-\int_0^1 s w'\le k_\rho^*\sigma,\qquad
 \int_0^1\min(w,1)\le k_{2p}\sigma .
\]
For the second inequality the derivative is supported where
$h\le2p$, and there
$\int s^2(w')^2\le k_{2p}^2\sigma^2$ with the same restriction
on the integral. Jensen's inequality and the bound by $\min(w,1)$
give
\begin{equation}\label{eq:alphalow}
 H<1,\qquad \frac{t}{\sigma}\le
       \min\{k_\rho^*(1-H),k_{2p}\}\,\frac tH .
\end{equation}

\paragraph{Case 2. The minimum is above $c$.}
Suppose $p=p_0>c$. We have $pa\le X$ by integrating the
upper bound on $V(y,p)$ in the interior. Now
\begin{equation}\label{eq:uppergap}
 r\le r_c e^{-b_1t},\qquad
 H:=q-F_1\ge q\big(1-(1-t)e^{-b_1t}\big)>0,\quad 0<t<1 .
\end{equation}
Let $w(s)=(1-h(1-rs)/p)_+$ and $g_*=Cp-1$. Then
\begin{equation}\label{eq:costcap}
 H\le\int_0^1 Q_*(w(s))\dd s,\qquad
 Q_*(w)=\min\{g_*,w/(1-w)\}.
\end{equation}
The rational bound follows as in Case~1. For the constant bound
use $v\le C/B-1$ and $V(y,p)\ge1/(pB)-M_D$ with $M_D<1$.
On $w>0$ put $W=W(1-rs,h(1-rs))$. We have
\begin{equation}\label{eq:gradientcost}
 \int_{\{w>0\}}\frac{r(2-r)}{W}\,s^2(w')^2\dd s
   \le\sigma^2 .
\end{equation}
Since $\int w^2=-2\int s w w'\le2\|w\|_2\|s w'\|_2$
and $Q_*(w)\le w+(1+g_*)w^2$, this gives
\begin{equation}\label{eq:highhardy}
 H\le k_p\sigma+4Cp\, k_p^2\sigma^2 .
\end{equation}

For a sharper inequality choose $\lambda>0$ and a continuous
piecewise affine function $Z(w)$ on $[0,1]$ such that
\begin{equation}\label{eq:affinecost}
 Z(w)-\frac{Z'(w)^2}{4\lambda}\,k_{p(1-w)}^2\ge Q_*(w)
\end{equation}
on each open piece. At the right endpoint take $Q_*(1)=g_*$.
Completing the square in $(sZ(w(s)))'$ using
\eqref{eq:gradientcost} proves
\begin{equation}\label{eq:highpolygon}
 H\le Z(0)+\lambda\sigma^2 .
\end{equation}
Indeed $w(1)=0$, and
$Z+s Z'w'+\lambda s^2(w')^2 r(2-r)/W\ge Q_*(w)$ on $w>0$.
The integrated inequality also holds on $w=0$.

Here is a finite test for \eqref{eq:affinecost}. Take
$\bar w\in[g_*/(1+g_*),1)$ and set $Z=\bar w/(1-\bar w)$
on $[\bar w,1]$. From right to left on a mesh of $[0,\bar w]$,
choose the height $Z(x)$ for each adjacent pair $x<y$
with $Z(y)$ already fixed. For $L=\lambda(y-x)^2/k_{p(1-x)}^2$
it suffices to have
\begin{equation}\label{eq:polygoncheck}
 (Z(y)-Z(x))^2\le4L\min\{Z(x)-x/(1-x),Z(y)-y/(1-y)\}.
\end{equation}
Here \eqref{eq:Wmaximum} at $p(1-x)$ bounds the length on
the entire piece. The rational function is convex, so
\eqref{eq:polygoncheck} suffices between the endpoints.
Writing $a'=Z(y)-x/(1-x)$, $b'=Z(y)-y/(1-y)$, one can decrease
the height by up to
$\min\{2\sqrt{Lb'},2a'/(1+\sqrt{1+a'/L})\}$.
This construction will be used to test $t\le\alpha\sigma$
on intervals of $t$.

\subsection{Nonincreasing bounds in the pressure variable}
We describe the common one-dimensional computation used at
both ends of the mass range. For each interval of $a,z$,
\eqref{eq:masspositions} gives intervals for $D,x_t,\xi_s$.
In particular the location of each observation is bounded
independently of $p$. For fixed shifts both $\phi$ and $A$
decrease as $\ell$ increases, by \eqref{eq:dimensionless}.

Take an increasing mesh $\ell_i$ from zero to $\ell_n$, followed
by $+\infty$. On $[\ell_i,\ell_{i+1}]$ use the upper bound on
$A$ at $\ell_i$ from \eqref{eq:dimensionless} with $g_H$ or
$\widetilde g_H$ in place of $g$, and the lower bound
$a_0 A_0$ at $\ell_{i+1}$. At zero these bounds are $0.525$
and $a_0/2$, by \eqref{eq:pressurealternative} and $A_0(0)=1/2$
by continuity. At infinity the
lower bound is zero. For $\phi$ use the same endpoints and
the monotonicity in $x$. On each side of the minimum of
$\widehat w$ we divide $t$ into intervals. The mass of $n_\pm$
on an interval on its side is the absolute difference of the
values of $\widehat w$ at the endpoints. If the location of the
minimum is enclosed in a small interval we include that whole
interval in the last cell on each side, and bound the final
mass using the minimum as endpoint. Thus all integrals in
\eqref{eq:denresponse}--\eqref{eq:greenpositive} are bounded
by weighted sums of enclosures. For example, with superscripts
$-,+$ denoting lower and upper endpoints, we can use
\begin{equation}\label{eq:mdinterval}
 \begin{aligned}
 m_D&\ge 0.525+\int n_-(1-\phi^+)+\int n_+\phi^-,\\
 m_D&\le 0.526+0.105+\int n_+\phi^+ .
 \end{aligned}
\end{equation}
A lower bound on $\beta_0$ in \eqref{eq:greenupper} and
\eqref{eq:greensign} uses the upper bound on $m_D$.

To obtain an upper bound nonincreasing in $g$, let $G_i$ be
increasing upper endpoints of $g_H(\ell_i)$, or of
$\widetilde g_H(\ell_i)$, with $G_0=0$. Let $U_i$ be the bound
on $[\ell_i,\ell_{i+1}]$, where $\ell_{n+1}=+\infty$.
For $G_i<g\le G_{i+1}$ we know $\ell\ge\ell_i$, so we include
row $i$ in the maximum. The height on this interval and the
area up to $G_n$ are respectively
\[
 M_i=\max_{i\le j\le n}U_j,\qquad
 \sum_{i=0}^{n-1}(G_{i+1}-G_i)M_i .
\]
Use $M_0$ at zero and $M_n$ beyond $G_n$. This procedure
also applies to sums of the upper bounds for the separate
terms of \eqref{eq:rankaverage}.

\paragraph{A bound independent of $X$.}
For the smallest $\delta$ we use nonincreasing functions
$J_*(g),H_*(g)$ bounding $\|\mathcal R_{p,y}\|$ and
$\langle\mathcal R_{p,y},e_y-e_x\rangle$, respectively.
The second bound is required only for $0\le x,y\le z$.
For $\delta\le e^{-32}$, $a\in[0.448,0.45]$, $z\ge0.999$
and $D\ge1.33$ we can take
\begin{equation}\label{eq:halfenvelope}
 \begin{aligned}
 \sup J_*&\le0.8, &\quad \int_0^\infty J_*&\le1.8,\\
 \sup H_*&\le1.1, &\quad \int_0^\infty H_*&\le3.2 .
 \end{aligned}
\end{equation}
We give the bounds at zero and infinity needed for this
calculation.

Extend a test function by zero on the half-line. Subtracting
its average for $\sech^2\xi\dd\xi$ from its value at $x$ gives
the integral of $f'$ against $\tanh \xi$ below $x$ and
$\tanh \xi-1$ above it. By Cauchy--Schwarz,
\begin{equation}\label{eq:diagonalhalf}
 \mathcal G(x,x)\le
 1+\int_0^x\tanh^2\xi\dd\xi+\int_x^\infty(1-\tanh\xi)^2\dd\xi
 =x+2\log(1+e^{-2x}).
\end{equation}
The right side is convex. For $G_s$ use its values at zero
and $\operatorname{arsinh}(0.9/t)/2$, and for $G_h$ use
$1.387$. We take the first bound in \eqref{eq:greenupper}
for $J$ and $\int G_s\dd(P+N)+B_2$ for the pairing, using
nonnegativity of the kernel. On the first $t$ interval $[0,u]$
we have $G_s\le1.4+\tfrac12\log(2/t)$ and
$\int_0^t n_-\le0.37\sqrt t$ by the estimate preceding
\lem{lem:dissipation}. Integration by parts gives
\[
 \int_0^u G_s n_-(t)\dd t\le
     0.37\sqrt u\big(2.4+\tfrac12\log(2/u)\big).
\]
For the integral of $\sqrt{G_s}$ use Cauchy--Schwarz.

For the dyadic calculation we enclose $\delta$ in $[0,2^{-46}]$,
take $a=(K-\delta)/4$ and enclose $r$ in $[0,2^{-10}]$.
These intervals suffice by \eqref{eq:openrange}, which follows
from the geometric estimates alone. Both meshes in
Section~\ref{sub:masscover} use $\ell_n=48$ and give $56<G_n<58$.
Both yield the following bounds on $[0,G_n]$ before extension.
The dyadic sums in the last column use upward rounding at each step.
\begin{equation}\label{eq:finiteenvelope}
 \begin{array}{cccc}
    & \text{maximum} & \text{integral} & \text{dyadic upper sum}\\ \midrule
 J_* & <0.75 & <1.75 & 3909535562932583\cdot 2^{-51}\\
 H_* & <1 & <3.125 & 1712200414635555\cdot 2^{-49}
 \end{array}
\end{equation}
For $g\ge G_n$, $v_0\le2e^{-g/1.2}$, whence
\[
 A\le4g e^{-g/1.2}\le e^{-g/4.8},\qquad
 \phi(x_t)\le(v_0/t)^{1/4}\le2t^{-1/4}e^{-g/4.8}.
\]
Both $\sqrt{G_s}$ and $G_s$ are at most $2+\tfrac12\log(2/t)$
by \eqref{eq:diagonalhalf}. The integral of
$t^{-1/4}(2+\tfrac12\log(2/t))$ against $n_-+n_+$ is less
than five. Indeed the contribution of $n_-$ is at most the
integral against $0.37\dd\sqrt t$, and for $n_+$ use $t\ge0.387$
and $V_+\le0.239$. By the signed expression preceding
\eqref{eq:massresponse} and $w_h<0.77$, both bounds can thus
be taken to be $40e^{-g/5}$ for $g>G_n$.
Taking the maximum with $40e^{-56/5}$ on $[0,G_n]$ costs,
including the new tail, at most
$63\cdot40e^{-56/5}<0.035$ in either integral.
This proves \eqref{eq:halfenvelope}.

\subsection{The open end of the mass interval}
We verify \eqref{eq:schurmass} first for $L=\log(1/\delta)\ge32$.
The following estimates use only \eqref{eq:massrange}--%
\eqref{eq:massceil} and \eqref{eq:masspositions},
\begin{equation}\label{eq:openrange}
 \begin{gathered}
 0.448<a<0.449,\quad C<2.54,\quad D>1.33,\quad
 \delta/(C+\delta/2)\le r\le\rho<1.7\cdot10^{-7},\\
 X\le (L+1.65)/2,\qquad \gamma>0.89 .
 \end{gathered}
\end{equation}
Here $g_0(r)\le r/(1-r/2)$ gives the lower bound on $r$.

\paragraph{The reference pressure.}
We claim
\begin{equation}\label{eq:openreference}
 p_l:=\frac{L-2\log L-2.1}{0.9}<c<p_h:=1.12L,\qquad
 0.99c\delta\le r_c\le1.01c\delta .
\end{equation}
For $p_l\le p\le p_h$, \eqref{eq:massproduct} at the two
lengths $0.99p\delta,1.01p\delta$ gives
$0.99p\delta\le 1-Z^*(p)\le1.01p\delta$. Indeed
$1.01p_h\delta<5\cdot10^{-13}$ and
$1.01p_h^2\delta<2\cdot10^{-11}$.
The upper integral estimate gives
\[
 2p_h\mathfrak d(p_h)\le L+\log(2/(0.99p_h))<2p_h a .
\]
For $p=p_l\ge25.5$ integrate $1/(pB)-0.95$ from
$y_0=\sqrt{1-1/(0.95p)}$ to $Z^*(p)$. We obtain
\[
 2p\mathfrak d(p)\ge L-2\log p+
 \log\frac{1.99}{1.01\cdot3.8}-\frac2{1+y_0}
 >L-2\log L-2.1>2pa .
\]
This proves \eqref{eq:openreference}.

\paragraph{Cost of the pressure difference.}
We can use $\alpha=4$ in \eqref{eq:alphabound} and
$\min(c,p_0)D\ge L$. In fact $(p_l-1)1.33\ge L$ for $L\ge32$.
For $p=p_0<c$, \eqref{eq:edgepressure} gives
$\delta\ge r/(2p)-0.95r^2$, hence $r\le2.01p\delta$
by \eqref{eq:openrange} and $p\le p_h$. By \eqref{eq:lowergap},
\[
 0.99c\delta e^{\gamma(c-p)}\le r\le2.01p\delta ,
 \qquad c-p<1 .
\]
The inequality used for \eqref{eq:Wmaximum}, with $W\le\rho$,
gives $W_m(2p)\le2.1p\delta+0.51r$, so $k_{2p}<1.16$.
Now $q>0.49$ in \eqref{eq:pressuregap} and
\eqref{eq:alphalow} gives $t/\sigma\le1.16/(q(1+\gamma p))<1$.

For $p=p_0>c$ set $u=p-c$ and $v_1=r/(p\delta)$.
By \eqref{eq:uppergap} and \eqref{eq:openrange}--%
\eqref{eq:openreference},
\[
 v_1\le1.01,\quad u\le\log(2.6c)/0.89,\quad p\le1.3L .
\]
Thus $W_m(p)\le1.01p\delta+0.51r$ and $v_1k_p^2<0.77$.
If $N_o\le u/4$, multiplying \eqref{eq:highhardy} by $v_1$
gives
\begin{equation}\label{eq:openhardy}
 j(1-e^{-0.89u})\le (0.23u+0.49u^2)/p .
\end{equation}
For $0<u\le1$ the left side exceeds $0.58u$.
For $u\ge1$ the right side is less than $0.48$, as follows
by replacing $u$ by its upper bound and $p$ by $c\ge25.5$.
The resulting expression decreases with $c$. Both cases
contradict \eqref{eq:openhardy}.

\paragraph{Cost of the two lengths.}
In \eqref{eq:minorant} we may take $k=1.5$. Indeed the integral
on $[0,1]$ of the right side of \eqref{eq:minorant} is at most
\[
 \frac{1.44\pi^2}{6(1-\rho/2) kD(2-\rho)}
 <0.6<\frac{k a}{1-\rho} .
\]
Use $b(g)\le g/(e^{g/1.2}-1)$, $g\ge kD(2-\rho)t$,
and $\int_0^\infty x/(e^x-1)\dd x=\pi^2/6$ by termwise
integration. Since $g\le5.37$, the lower bound in
\eqref{eq:productbounds} gives $Q=1/64$.
Hence $e_\pm\le\min(1,245t/\rho)$ by \eqref{eq:twoexcesses}.
Squaring the two summands in \eqref{eq:tailboundT} separately
with a factor two and splitting at $t=\rho/245$ gives
$4\mathcal T^2\le \rho^2(980/\rho+1)$, so $\mathcal T\le0.01$.

\paragraph{The quadratic form.}
For a nonincreasing majorant in \eqref{eq:halfenvelope}
with supremum $j_0$ and integral $M$ bounded as there,
its average in \eqref{eq:rankaverage} is at most
$\min\{j_0,M/(LB)\}$. Indeed averaging from zero to $p_0$
is an upper bound since $h(y)>0$ and $p_0 D\ge L$.
The integral of this bound over $0\le y<1$ is at most
\[
 I(j_0,M)=\frac M L\left(\frac12\log(4Lj_0/M)+0.52\right).
\]
To see this, split at $z_1=\sqrt{1-M/(Lj_0)}$ and use
$1/(1+z_1)\le0.52$. With $X'=X$, \eqref{eq:greendistance}
and \eqref{eq:halfenvelope} give
\[
 \mathcal A\le\sqrt X I(0.8,1.8)+I(1.1,3.2)<0.83 .
\]
After substituting $X\le(L+1.65)/2$, the bound decreases for
$L\ge32$. We can take $J_0=0.8$, $g_m=\sqrt X$ and
$\mathcal B\le2g_m J_0\rho<10^{-5}$ by
$\rho\le e^{-L/2}/\sqrt{0.448}$.
Also $\mathcal J\le1.8/L$ since $B\ge1-y$ and every $p$
between $p_0$ and $c$ satisfies $pD\ge L$.
As $E_o<10^{-6}$, these bounds give \eqref{eq:schurmass}.

\subsection{Enclosure over the bounded mass interval}\label{sub:masscover}
We finish the proof of \prop{prop:massform} on
$2^{-47}\le\delta\le5/3$. Since $47\log2>32$, this overlaps
the preceding range. We give the reductions to interval tests,
the meshes and the arithmetic conventions for two computations.
Each computation covers the entire stated interval.

\paragraph{The two constraints.}
For each $\delta$ interval take upper and lower endpoints for
$a,C,\rho$ from \eqref{eq:massrange} and \eqref{eq:masscap}.
The admissible interval for $r$ is contained in
$[\delta/(C+\delta/2),\rho]$ by \eqref{eq:massceil}. The
lower endpoint can be increased to any value $r_1$ for which
$C g_0(r_1)-r_1^2<\delta$, since this left side is increasing.
We compute enclosures $[c_-,c_+]$ and $[r_c^-,r_c^+]$
before subdivision in $r$. The trial integrals at $p>0$,
$0<Y\le1$, are
\begin{equation}\label{eq:trialaverages}
 \begin{aligned}
 p\int_0^{1-Y} V(y,p)\dd y
   &=\int_0^{\operatorname{arctanh}(1-Y)}
             b(pD\sech^2\xi)\dd\xi,\\
 \frac pY\mathcal M(p,Y)
   &=\int_0^1\frac{b(pYD t(2-Yt))}{1-Yt/2}\dd t .
 \end{aligned}
\end{equation}
If the two right sides are at least $pa,p\delta/Y$, respectively,
then $p\le c$. If both are at most these targets, then $p\ge c$.
Indeed in the first case $r(p)\ge Y$ in \eqref{eq:trialradius},
so $\mathfrak m(p)\ge\delta$, and the second case is reversed.
The second integral alone at $c_-,c_+$ bounds $r_c$ using
monotonicity of $\mathcal M$ in both arguments.

We take rectangle sums, bounding separately the numerator
and denominator in the second integral. For $b$ we use
\eqref{eq:productbounds} at mesh points, with the values for
the left and right endpoints giving upper and lower bounds
on the cell by monotonicity of $b$. Beyond the last point we
retain its upper bound and use zero below. In the binary
calculation we first bound $Y$ from the second integral and
then use the first. If $\mathcal M(p,1)\le\delta$ then $p\ge c$
already. In the dyadic calculation we first bound the interior
mass on a mesh in $\xi$ and then test the exterior integral.
Only a successful pair of inequalities is used in tightening
a pressure interval.

\paragraph{The exterior gradient.}
The test for $k$ in \eqref{eq:minorant} is that the second
integral of \eqref{eq:trialaverages} at $Y=\rho$, $p=k/\rho$
is at most $ka/(1-\rho)$. We subdivide $[D_0,D_1]$ and choose
$k$ separately on each subinterval. A nonincreasing $Q$ is
obtained by taking on each cell the minimum of the lower
bounds for \eqref{eq:minorant} up through that cell. We use
lower sums from both ends, with linear interpolation inside
each cell, to invert \eqref{eq:twoexcesses}. For an upper bound
on $e_\pm$ we need a lower bound on $L(e)$ and an upper bound
on the right side. In the latter, both arguments of the
minimum are nondecreasing in $t$ and we subtract the integral
up to the left endpoint. One may also use
$g_0(\rho t)\le\rho t/(1-\rho t/2)$.

On the first interval $[0,t_0]$,
\[
 e_\pm(t)\le \frac t{Q(1)}
   \max\left\{\tfrac12,\frac{k C}{\rho(1-\rho t_0/2)}\right\}.
\]
On each subsequent interval we integrate $1/t^2$ exactly
in \eqref{eq:tailboundT}, taking an upper bound for the
other factors. The dyadic calculation retains $t^{3/2}$ in
the numerator and integrates the resulting three powers.
The maximum over shift intervals is taken only after summation
to an upper endpoint for $r/\rho$.

\paragraph{The interior gradient.}
We round the upper bound on $X$ up to a mesh point $X'$
and use \eqref{eq:greenmass}. For a step of size $h$ from
either end, take the derivative positive in the direction of
the step. If $k$ bounds $\sech^2\xi$ from above on the step,
positive initial data for $u,u'$ give componentwise upper
bounds at its end by multiplication by
\[
 \begin{pmatrix}
 \cosh(h\sqrt k)&\sinh(h\sqrt k)/\sqrt k\\
 \sqrt k\sinh(h\sqrt k)&\cosh(h\sqrt k)
 \end{pmatrix}.
\]
This follows by iteration of the integral equation and applies
also to lower bounds. With $t=h^2 k\le 1/512$ the remainders
after $1+t/2$ and $1+t/6$ in $\cosh\sqrt t$ and
$\sinh(\sqrt t)/\sqrt t$ are in $[0,t^2/16]$, $[0,t^2/64]$,
respectively. The alternative calculation uses convexity.
For $k_-\le\sech^2\xi\le k_+$, write $u_0,u_1$ for the two
endpoint values and $v_0,v_1$ for the directed derivatives.
The integral equation gives
\[
 \begin{aligned}
 u_0+h v_0+\tfrac12 h^2 k_-u_0&\le u_1
       \le (u_0+h v_0)/(1-h^2 k_+/2),\\
 h k_-(u_0+h v_0/2)&\le v_1-v_0\le h k_+(u_0+u_1)/2 .
 \end{aligned}
\]
Here the initial tangent and the chord bound the integral
of $u$.

On an interval $I_i$ of the resulting mesh or a union of
successive intervals let $G_i^*$ bound the diagonal. We may
use the maximum at mesh points plus $h/2$ by the Lipschitz
bound, or the product of the maxima of $P_0,Q_0$ on each step.
For each $I_i$ we use an upper bound $d_i$ on
$\|e_y-e_x\|$ for $\operatorname{arctanh}y\in I_i$ and
$0\le x\le z$. By \eqref{eq:greendistance} it suffices to take
\[
 d_i^2\ge\max_j\min\left\{
   \sup_{u\in I_i,v\in I_j}|u-v|,\,
   G_i^*+G_j^*-2\inf_{u\in I_i,v\in I_j}\mathcal G(u,v)
 \right\}.
\]
The partition indexed by $j$ may be different from that indexed
by $i$. To bound the infimum below, use the smaller of the two
left endpoints for $P_0$ and the larger of the two right
endpoints for $Q_0$.

Let $N$ here denote the nonnegative upper bound in
\eqref{eq:greensign}, using either estimate or their minimum.
For $\xi=\operatorname{arctanh} y\in I_i$ the integrand of
\eqref{eq:rankaverage} is at most the pressure average of
\begin{equation}\label{eq:rankcell}
 d_i J+N+
 \min\{J\sqrt{G_i^*},\,P_m G_i^*+B_2,\,
                          P_r\sup_{I_i} Q_0+B_2\}.
\end{equation}
This follows by the triangle inequality for the averaged
functional and \eqref{eq:greenpositive}. We use nonincreasing
majorants in $g$ as above, with $B$ replaced by its lower
endpoint in $g=pDB$. The binary calculation bounds each
term separately and takes the minimum after averaging.
For the first two terms together it can also use
$d_i$ times a majorant of $J+N/d_*$ where
$0<d_*\le\min_i d_i$. The dyadic calculation uses a majorant
of the whole expression \eqref{eq:rankcell}.

The average of a nonincreasing function over an interval
decreases with either endpoint. For $p_0\le c$ the two sorted
endpoints in the variable $pD$ are bounded below by $D/C$
and $p_0D$, since $h\ge1/C$. This includes $p_0=c$ when
$h(y)$ can be on either side. For $p_0>c$ both endpoints
are at least $p_0D$. We thus obtain a common interval or point
of evaluation for the upper bounds over the whole interior.
We use upper lengths in $y$ and may include the extension to
$X'$, since \eqref{eq:rankcell} is nonnegative. The binary
calculation integrates the step functions in pressure. The
dyadic one first sums in $y$, then uses left sums in $pD$.
On a mesh of $pD$ we may always round a lower bound down
for these evaluations.

\paragraph{The two remaining terms.}
In \eqref{eq:rankinterface} we use global maxima for $J_0$,
$N_0$ and $g_m$, reducing $N_0$ to $g_m J_0$ if smaller.
If $p_0<c$ then $h_l\le p_0<c$ and $W_*\le r_c\le r$
throughout the pressure integral. We use the lower bound on
$W_*$ following \eqref{eq:edgepressure}, at $p_-$.
If $p_0>c$ then $W_*\ge r_c\ge r$. The expression on the
left of \eqref{eq:rankinterface} is convex in $W_*$ on
$[r,\rho]$ by \eqref{eq:weightdifference}. We test the two
endpoints. If $p_0=c$ we use the maximum of both bounds, with
$\min(c_-,p_-)$ in place of $p_-$.

For $\mathcal J$ in \eqref{eq:alphabound} we use a nonincreasing
majorant of $J$ and the same lower bound for $W_*(p)$, denoted
by $W_0(p)$. The resulting upper bound on the integral decreases
in $p$. We use the smaller endpoint $p_0$ for $p_0<c$, and a
left sum on $[c,p_0]$ for $p_0>c$. In the binary calculation
we bound the weight by one up to a mesh point near $1-W_0$,
and by $Y/W_0$ afterwards. The dyadic calculation bounds the
unweighted integral first and multiplies by $1-W_0/2$. This
is valid because the weight and the majorant of $J(pDB)$
are oppositely ordered in $y$.

\paragraph{Pressure tests.}
First we test \eqref{eq:schurmass} directly for $p_0=c$.
For $p=p_0<c$ we need only $p_-\le p\le c_+$ and $r\ge r_c^-$.
For $p=p_0>c$ it suffices to take
$c_-\le p\le\min\{X/a,z/(ar(2-r))\}$ and $r\le r_c^+$.
These restrictions follow from \eqref{eq:edgepressure}
and the ordering of $p,h_l$. On each resulting pressure
interval we bound $t=|p-c|/p$ using the intervals for $c,p$
and the bounds for $r$ in \eqref{eq:lowergap} or
\eqref{eq:uppergap}. Ranges that contradict these bounds or
the bounds on $F_1$ in \eqref{eq:pressuregap} are discarded.

In Case~1 let $[l,u]$ enclose $t$. Let $Q,b'$ be positive
lower bounds on $q,b_1$, and let $L$ be a nonnegative lower
bound on $(U_1-M_D p j r-q)_+$. Then
\[
 H\ge\max\{L,F(t)\},\qquad
 F(t)=Q\big((1+t)e^{b't}-1\big).
\]
The function $F(t)/t$ increases for $t>0$. The maximum of
$t/\max\{L,F(t)\}$ is at $F(t)=L$ or at the nearest endpoint
of $[l,u]$. We can use both $u/L$ for $L>0$ and
\[
 \frac1{Q(1+b'(1+x)(1+b'x/2))},\qquad
 x=\max\{l,\log(1+L/Q)/(1+b')\}
\]
as upper bounds on $t/H$. In fact $F(t)\le Q(e^{(1+b')t}-1)$,
and at and above the crossing we may bound $e^{b't}$ below
by its quadratic Taylor polynomial. The dyadic calculation
instead replaces $e^{b't}$ in $F$ by the cubic lower polynomial
throughout and bisects for a lower bound on the crossing.
With $H\ge\max\{L,F(l)\}$, \eqref{eq:alphalow} now gives
$\alpha$ for the direct test of \eqref{eq:schurmass}.

In Case~2 we choose a positive $\alpha$ satisfying
\eqref{eq:schurmass} with the computed upper bounds. Failure
to find one on a possible interval would leave that interval
unverified. Suppose $\sigma\le t/\alpha$. With $Q,b'$ as
above let $L$ now bound $(q-U_1)_+$ from below. Then
\begin{equation}\label{eq:contradictupper}
 H\ge\max\{L,F(t)\},\qquad
 F(t)=Q\big(1-(1-t)e^{-b't}\big),\qquad 0<t\le1 .
\end{equation}
If at one positive $t$ the right side of \eqref{eq:contradictupper}
exceeds the upper bound \eqref{eq:highhardy} with $\sigma=t/\alpha$,
the contradiction holds for all smaller positive $t$.
Indeed the lower bound divided by $t$ is nonincreasing by
concavity of $F$, whereas the corresponding upper bound is
increasing. For an interval $[u,v]$ left over after this test,
we use \eqref{eq:highpolygon} and check
\[
 F(t)>Z(0)+\lambda(t/\alpha)^2
 \quad\text{at }t=u,v,\qquad\text{or}\qquad
 L>Z(0)+\lambda(v/\alpha)^2 .
\]
Either test suffices on the whole interval by concavity.
For endpoint tests one may bound $e^{-b't}$ above by the
reciprocal of any lower Taylor polynomial for $e^{b't}$.
We use the concavity of the exact $F$. Different intervals
can use different $\lambda,Z$. A valid endpoint at the
lower end of a tested interval is reused as upper endpoint
for the next test. Thus bisection to find such endpoints
requires no assumption on the variation of $Z(0)$ with $\lambda$.

\paragraph{Mesh sizes and arithmetic.}
Table~\ref{tab:shiftcover} gives the counts for the two
enclosures. The first two columns of numbers count mass intervals
and pairs of intervals in $\delta,r$. The test with $p_0=c$
is performed on every such pair. The next two count the pressure
intervals in Cases~1 and~2, including any subsequently excluded.
The last column counts the Case~2 intervals requiring
\eqref{eq:polygoncheck}. Each computation gives
\eqref{eq:schurmass} with no undecided interval.
\begin{table}
\caption{Interval counts for the displaced cubic.}
\label{tab:shiftcover}
\centering
\begin{tabular}{lrrrrr}
\toprule
Arithmetic & $\delta$ & $(\delta,r)$ & $p_0<c$ & $p_0>c$ & Polygon \\
\midrule
Binary & 381 & 30678 & 140295 & 429393 & 160195 \\
Dyadic & 392 & 33237 & 115584 & 381511 & 168428 \\
\bottomrule
\end{tabular}
\end{table}

Here are details for reproducing the bounds. We use the eight
mass intervals determined by
\[
 2^{-47},\,2^{-29},\,2^{-17},\,2^{-10},\,2^{-6},\,
               1/8,\,1/2,\,1,\,5/3.
\]
Each coordinate is subdivided geometrically, upwards in
the binary calculation and downwards in the dyadic one,
reusing each represented endpoint and including both ends.
In each row below the triples are the nominal ratios for
$\delta,r,p$ on intervals 1--2, 3, 4 and 5--8 respectively,
\[
 \begin{array}{c|cc}
 &1\text{--}2&3\\ \hline
 \text{Binary}&(1.24,1.16,1.19)&(1.12,1.12,1.12)\\
 \text{Dyadic}&(1.1875,1.125,1.15625)&(1.09375,1.09375,1.09375)\\
 \hline
 &4&5\text{--}8\\ \hline
 \text{Binary}&(1.06,1.055,1.08)&(1.025,1.025,1.035)\\
 \text{Dyadic}&(1.046875,1.046875,1.0625)&(1.03125,1.03125,1.03125)
 \end{array}
\]
When the current $r$ exceeds $0.65$, halve the excess of its
ratio over one. For the Green functions one can group intervals
by rounding $X$ up in steps of $1/16,1/8,1/4,1/2$ with
transitions at $3,5,9$ or $3.5,6,10$, and using the range of
two such steps below the rounded value. We verify inclusion
before using an estimate over a group.

The following pairs specify the binary and dyadic choices
in that order. The steps for the Green function are $2^{-11}$
and $2^{-10}$. We group adjacent steps in blocks of
$\max(1,\lfloor n/m\rfloor)$ steps, for $n$ steps in all
and $m=200,168$ for $y$ and $448,384$ for $x$. The mesh for
$\ell$ has $32,36$ steps per unit up to $20,18$, with a
last interval to infinity. For the two sides of the minimum
of $\widehat w$ we use $96,112$ cells per side, with fourth
or third powers of a uniform mesh from zero and squares from
one. We enclose the minimum by bisection of the derivative,
using the cubic equation in \secant{sub:avcubic}. For
\eqref{eq:finiteenvelope} we use $96,224$ cells per side
and $32,48$ steps per unit up to $\ell=48$. We use $g_H$
in the binary calculation and $\widetilde g_H$ in the dyadic
one, which also permits replacing $a_0$ by $0.957$ in lower
bounds.

The steps for $b$ are $2^{-11},2^{-12}$ up to $24,20$.
For \eqref{eq:trialaverages} we take $192,256$ exterior
intervals, with $192$ interior intervals or a step $2^{-8}$
in $\xi$. For $Q$ we use $512$ cells and $6,7$ shift intervals.
In \eqref{eq:tailboundT} we start at the lower endpoint of
$\rho$ divided by $8192,2048$, and use geometric ratios
$1.025,1.03125$. For \eqref{eq:rankcell} we include zero
and take $pD$ from $1/8$ in ratios $1.025,1.026$, retaining
the last bound beyond the last point. For $\mathcal J$ we
use $256,128$ equal intervals in $y$ and $4,6$ pressure
intervals in Case~2. In \eqref{eq:polygoncheck} the cutoff
$\bar w$ is rounded up to a multiple of $2^{-32},2^{-20}$.
The $64$ intervals are uniform or have endpoints
$\bar w(1-(i/64)^2)$. We try $\lambda$ equal to an upper
bound on $k_p^2$ times successive terms of a geometric progression
from $1/8,0.32$ with ratios $1.35,1.55$ up to $2^{26},10^6$.
We check \eqref{eq:polygoncheck} directly at the chosen heights,
keeping a constant piece if the proposed decrease fails.

The binary bounds use binary64 arithmetic with rounding to
nearest, no contraction of operations and outward expansion
of basic results $x$ by $2^{-50}|x|+2^{-200}$. The relative error of
a normal result is at most $2^{-53}$, so the first term
covers rounding in the operation and the expansion. The
second also covers subnormal results.
We reduce the argument of $e^x-1$ by halving to $|x|\le1/2$,
use the polynomial through degree 18 and undo each reduction
by $u\mapsto u(2+u)$. The omitted series divided by $x$ is
bounded in absolute value by $2^{-65}$. For the logarithm
we extract powers of two, writing the rest as
$2r\sum_{j\ge0}r^{2j}/(2j+1)$ with $|r|<0.34$. The tail
of the sum after twenty terms is below $2^{-64}$.

The dyadic computation rounds integer significands outwards
to 53 bits after each operation using products and shifted
dividends of at most 128 bits. It verifies square roots by
integer squaring. For $n=2^{34}$ and $|x/n|\le1/2$ it uses
\[
 (1+x/n)^n\le e^x\le(1-x/n)^{-n}
\]
by repeated squaring, and for the small fixed spatial steps
the alternating series through degrees 11 and 12.
After reduction to $1\le x\le2$ it uses
$\log x=\sum_{j\ge1} u^j/j$ with $u=1-1/x$, bounding the
tail by $u^{43}/16$ after 42 terms. Both computations
also use the positive series for $g_0(r)/r$ near zero,
bounding the remainder by a geometric series.
All comparisons deciding \eqref{eq:schurmass} are inequalities
on intervals. This completes the proof of \prop{prop:massform}.

%% file: manuscript/references.tex
\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.